%% file: main.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype}
\DeclareHookRule{begindocument}{microtype}{before}{amsart}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{21,76,136}
\definecolor{citegreen}{RGB}{0,103,91}
\usepackage[unicode,colorlinks,linkcolor=linkblue,citecolor=citegreen,urlcolor=linkblue,
  pdftitle={Discrete Lyapunov functionals for cyclic feedback with several variable delays},
  pdfauthor={Haibo Lu},pdfsubject={Delay differential equations and dynamical systems}]{hyperref}
\usepackage{bookmark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\setlist[enumerate,1]{label=\textup{(\arabic*)},ref=\textup{(\arabic*)},leftmargin=*}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\X}{\mathcal X}

\newcommand{\Pset}{\mathcal P}

\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dif}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\partpf}[1]{\par\noindent\textup{(#1)}\enspace}
\newcommand{\step}[2]{\par\noindent\textbf{Step #1. #2.}\enspace}
\newcommand{\casepf}[2]{\par\noindent\textbf{Case #1. #2.}\enspace}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sgn}{sgn}

\title[Discrete Lyapunov functionals for cyclic feedback]{Discrete Lyapunov functionals for cyclic feedback with several variable delays}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}
\begin{document}
\begin{abstract}
Consider cyclic feedback with \(m\ge2\) components.
We seek a functional \(V\) with values in \(\{0,1,\ldots\}\cup\{\infty\}\), nonincreasing along every solution and finite on entire solutions bounded in the past.
For some \(D>0\) fixed per equation, we require \(V(t-D)>V(t)\) whenever the equation holds on \([t-D,t]\), the terminal history is nonzero, \(V(t)<\infty\) and a component and its delayed input vanish at \(t\).
We construct linear counterexamples with one instantaneous reverse link for either feedback sign and any prescribed continuous strictly increasing delayed times with bounded, uniformly positive lags.
Assume uniform bounds on coefficients and reciprocal forward gains, a common continuity modulus for delayed times and their inverses, and a uniformly positive circuit delay.
For fixed delayed times and envelopes with sufficiently small integrals over the corresponding memory intervals, one such functional works for all nonnegative reverse gains these envelopes dominate.
Under two-solution comparison bounds we obtain a Poincar\'e--Bendixson alternative for bounded autonomous trajectories.
\end{abstract}
\maketitle
\input{introduction}
\input{obstructions}
\input{cuts}
\input{regularity}
\input{estimates}
\input{perturbations}
\input{splitting}

\input{morse}

\input{applications}
\input{planar}
\input{boundary}
\input{closing}

\input{references}
\end{document}

%% file: introduction.tex
\section{Introduction}\label{sec:intro}

A sign change in a delayed signal remains relevant until the receiving equation has used it.
For a cyclic chain with one delay, Mallet-Paret and Sell
\cite{MPS1,MPS2} count sign changes along the stored signal and the current components in succession.
Bal\'azs and Garab \cite{BG} developed this theory for a unidirectional chain with a variable delay. They conjectured an extension to
\begin{equation}\label{eq:source}
\begin{aligned}
 \dot x^0(t)&= f^0(t,x^0(t),x^1(t-\tau_1(t))),\\
 \dot x^i(t)&= f^i(t,x^{i-1}(t),x^i(t),x^{i+1}(t-\tau_{i+1}(t))),
                    &&1\le i\le N ,
\end{aligned}
\end{equation}
possibly under additional delay hypotheses \cite[\S5, (5.1)]{BG}.
We set \(x^{N+1}=x^0\) as functions, applying the delay in the last row once. In \cite[(2.2)]{BG} the endpoint notation already includes that delay.
The essential difficulty is that row \(1\) reads \(x^0(t)\) even when row \(0\) reads a past value of \(x^1\).
We show that this two-way interaction alone can prevent strict drops for \emph{any} continuous strictly increasing delayed times with delays bounded above and away from zero.
We also prove a recovery theorem allowing every link in \eqref{eq:source} to be present at all times.

\subsection{The question about strict drops}

Write \(m=N+1\ge2\), let \(\delta\in\{1,-1\}\), and set \(\delta_i=1\) for \(i<N\) and \(\delta_N=\delta\).
For a delay \(d_j=\tau_j\) put \(\eta_j(t)=t-d_j(t)\), \(1\le j\le m\).
We call \(\eta_j\) a clock. We first consider linear equations
\begin{equation}\label{eq:lin}
 \dot x^i(t)=a_i(t)x^i(t)+c_i(t)x^{i-1}(t)
           +\delta_i b_i(t)x^{i+1}(\eta_{i+1}(t)),\qquad 0\le i\le N .
\end{equation}
The term with \(c_0\) is absent. All clocks are continuous and strictly increasing with \(0\le d_j\le r\), \(r>0\).
The coefficients are measurable and, for some \(M\ge1\) and \(0<\beta\le M\), satisfy
\begin{equation}\label{eq:coeff}
 |a_i|\le M,\qquad 0<\beta\le b_i\le M,\qquad 0\le c_i\le M .
\end{equation}
Thus \(b_{j-1}\) measures the influence of component \(j\) on component \(j-1\), and \(c_j\) measures the reverse influence.
We will also apply \eqref{eq:lin} and its perturbations to differences of nonlinear solutions.

For \(d_1=\cdots=d_N=0\), \(d_m>0\) and \(c_i=0\), the count in \cite[\S2.2]{BG} uses \(x^0|_{[\eta_m(t),t]}\) followed by \(x^1(t),\ldots,x^N(t)\).
One omits zeros and rounds the number of changes up to even parity for \(\delta=1\) and odd parity for \(\delta=-1\).
In the nonlinear version, \cite[(H1)--(H3)]{BG} require continuity in time, \(C^1\) dependence on the two state arguments, and
\[
  \delta_i v f^i(t,0,v)>0\ (v\ne0),\qquad
  \delta_i D_3 f^i(t,0,0)>0
\]
with a continuous strictly increasing delayed time \(\eta_m\) and \(0<d_m\le r\).
Suppose the final segment is nonzero and the indicated times belong to the solution interval. Their Theorems 3.3--3.5 give nonincrease and, for finite final count, a strict drop from \(\eta_m^2(t)\) to \(t\) at an adjacent pair of zeros.
Equality of finite counts at \(\eta_m^3(t)\) and \(t\) implies regularity of the final segment, in particular simplicity of the zeros on its active interval.
For finiteness on backwards-bounded entire solutions, their Theorem 3.9 also assumes a uniform linear growth estimate on bounded sets and a common Lipschitz bound for all iterates of \(\eta_m\).

The normalized bidirectional system of Mallet-Paret and Sell has simultaneous internal neighbours and a single unit delay in the last equation.
Since the full text of \cite{MPS1} was unavailable, we use the authors' restatement in \cite[\S4, (4.1)--(4.5), Theorems 4.1 and 4.2]{MPS2}.
Let \(x\) be a nontrivial solution whose interval contains both \(t-3\) and \(t\).
By their Theorem~4.2 the count \(v\) satisfies \(v(t-3)>v(t)\) or \(v(t)=\infty\) in either of two cases at \(t\).
In part~(a) two adjacent entries vanish. In part~(b) \(x^i(t)=0\) for some \(i\ge1\) and its two signed neighbours have the same strict sign.
In both cases the last row uses the delayed successor.

Time shifts can collect constant delays in a one-way cycle \cite[\S2.1]{G20}.
In \eqref{eq:source} an increasing homeomorphism of time in each component conjugates the composition of argument maps around each loop. On the loop between \(j-1\) and \(j\) this composition is \(\eta_j\), so both inputs can be simultaneous only if \(d_j\equiv0\).
For translations this is the delay-sum invariant of \cite[Lemma 2]{LPK}.

We specify the part of the conjecture that the counterexamples address.
Write \(x_t(\theta)=x(t+\theta)\) for \(-r\le\theta\le0\), and let
\(\X=C([-r,0],\R^m)\) with the supremum norm induced by the maximum norm on \(\R^m\).
Let \(\N_0=\{0,1,\ldots\}\), \(\Pset=\{p\in\N_0:(-1)^p=\delta\}\) and \(p_0=\min\Pset\).
For clocks \(\eta\) set
\begin{equation}\label{eq:proj}
 \pi_i^\eta(t)\phi=(\phi^i(0),\phi^{i+1}(-d_{i+1}(t)))\qquad(0\le i\le N).
\end{equation}
An adjacent zero at \(t\) means \(\pi_i^\eta(t)x_t=0\) for some \(i\).
We ask for a function \(V:\R\times\X\to\N_0\cup\{\infty\}\) satisfying the following conditions, writing \(V(t)=V(t,x_t)\) along a solution.
\begin{enumerate}[label=\textup{(V\arabic*)},ref=\textup{(V\arabic*)}]
\item\label{v:mono} \(V\) is nonincreasing along every solution.
\item\label{v:finite} \(V\) is finite on every backwards-bounded entire solution.
\item\label{v:drop} For some \(D>0\), if \(x_t\ne0\), \(V(t)<\infty\) and there is an adjacent zero at \(t\), then \(V(t-D)>V(t)\) whenever the equation holds on \([t-D,t]\).
\end{enumerate}
The lookback \(D\) may depend on the system. The source conjecture does not specify a drop criterion for \eqref{eq:source}. Condition \ref{v:drop} uses exactly the delayed input in the row where the output vanishes.

Our first result concerns uniformity over all strengths of a prescribed set of links.
Fix the clocks and a set \(J\subset\{1,\ldots,N\}\) of allowed reverse links. Require \(c_j=0\) off \(J\).
The bounds in \eqref{eq:coeff} may depend on the equation.
Call the delay vector \(d\) recurrent if \(d(\cdot+s_n)\to d\) locally uniformly for some \(s_n\to+\infty\).
This includes periodic and Bohr almost periodic delays.

\begin{mainthm}\label{thm:graph}
Every equation of this pattern admits a functional satisfying \ref{v:mono}--\ref{v:drop} if
\begin{equation}\label{eq:pattern}
 \begin{cases}
 d_j\equiv0\quad(j\in J),&m\ge3\ \text{or}\ \delta=-1,\\
 d_1d_2\equiv0\quad\text{if }1\in J,&m=2,\ \delta=1 .
 \end{cases}
\end{equation}
The condition is also necessary for this universal assertion in either of the following classes of prescribed delays.
\begin{enumerate}
\item Each delay is either identically zero or bounded away from zero.
\item The delay vector is recurrent.
\end{enumerate}
If \eqref{eq:pattern} fails in either class, there are continuous coefficients with all \(c_j\), \(j\in J\), bounded away from zero, and a bounded entire solution with \(x_t\ne0\) and an adjacent zero at arbitrarily large times \(t\).
\end{mainthm}

Thus for delays bounded away from zero, restrictions on the clocks alone cannot give the three properties over all feedback strengths if even one reverse link is allowed.
In the positive two-component cycle, the two inputs in row \(1\) coincide when \(d_2=0\), which explains the exception in \eqref{eq:pattern}.
For prescribed constant delays violating \eqref{eq:pattern}, one can take constant coefficients except when \(m=2,\ \delta=-1,\ d_2=0\) (Corollary~\ref{cor:constantgraph}).
In Theorem~\ref{thm:fixed} we construct two imaginary characteristic roots. A rational frequency ratio gives repeated zeros of any three fixed linear observations on some nonzero solution. An irrational ratio gives an invariant minimal two-torus.
With several disjoint delayed pairs the dimension of the torus can grow with the number of pairs.

\subsection{Recovery with all reverse links present}

The values of component \(j\) on \([\eta_j(t),t]\) are still needed at time \(t\). We measure the reverse coupling by its integral over this interval.
Take fixed measurable envelopes \(0\le C_j,E\le M\) and require
\begin{equation}\label{eq:small}
 \sup_t\int_{\eta_j(t)}^t C_j(s)\dif s\le\nu\quad(1\le j\le N),\qquad
 \sup_t\int_{t-r}^t E(s)\dif s\le\nu .
\end{equation}
For \(c_j\le C_j\), consider all solutions of
\begin{equation}\label{eq:incl}
 \dot x^i(t)=a_i(t)x^i(t)+c_i(t)x^{i-1}(t)
        +\delta_i b_i(t)x^{i+1}(\xi_{i+1}(t))+e_i(t),
\end{equation}
where \eqref{eq:coeff} holds and the measurable arguments and errors satisfy
\begin{equation}\label{eq:errors}
 t-r\le\xi_j(t)\le t,\qquad |\xi_j(t)-\eta_j(t)|\le\nu,\qquad
 |e_i(t)|\le E(t)\norm{x_t}.
\end{equation}
We refer to \(\eta\) as the nominal clocks and \(\xi\) as the actual arguments.
The map \(\pi_i^\xi(t)\) is given by \eqref{eq:proj} with lag \(t-\xi_{i+1}(t)\).

For uniform constants fix a common modulus of continuity for the nominal clocks and their inverses. Assume either
\begin{equation}\label{eq:gap}
 H=\eta_m\circ\cdots\circ\eta_1,\qquad
 t-H(t)\ge a>0\quad(t\in\R),
\end{equation}
or \(\eta_j=\mathrm{id}\) for all \(j\).
The latter choice allows arbitrary measurable delays in \([0,\nu]\).

\begin{mainthm}\label{thm:robust}
Fix \(m,\delta,r,M,\beta,a\), the modulus, \(\lambda>0\) and a desired finite level \(p_*\in\N_0\).
There are \(\nu_0>0,\ D>0,\ P\in\Pset\) with \(P\ge p_*\), and \(\gamma>0\) with the following property.
Given the nominal clocks, \(0<\nu\le\nu_0\) and envelopes satisfying \eqref{eq:small}, there is one functional \(V\) for the entire class \eqref{eq:incl}--\eqref{eq:errors}.
Its finite values belong to \(\Pset\cap[0,P]\). Each sublevel is closed in \(\R\times\X\) and contains \((t,\alpha\phi)\) whenever it contains \((t,\phi)\), for every \(\alpha\in\R\).
\begin{enumerate}
\item \(V\) is nonincreasing and finite along every entire solution satisfying
\(\sup_{s\le0}\ee^{\lambda s}|x(s)|<\infty\). Nonincrease holds for arbitrary initial histories.
\item For each \(B>0\) there is \(\gamma_B>0\), uniform over this class, such that \(V(s)<\infty\) implies
\(\norm{x_{s+h}}\ge\gamma_B\norm{x_s}\) for \(0\le h\le B\) in the solution interval.
\item If the solution evolves on \([t-D,t]\), \(x_t\ne0\) and \(V(t-D)=V(t)<\infty\), then \(V\) is constant on a neighbourhood of \((t,x_t)\) and
\begin{equation}\label{eq:separation}
 \min_{0\le i\le N}\min\big\{
    |\pi_i^\eta(t)x_t|,\ |\pi_i^\xi(t)x_t|
 \big\}\ \ge\ \gamma\norm{x_t}.
\end{equation}
\end{enumerate}
The functional is time independent for constant nominal delays and constant envelopes. It is periodic for periodic data with a common period, using the delays \(d_j\) as data.
\end{mainthm}

Thus \ref{v:drop} holds for both the nominal and the actual arguments.
At fixed coefficient bounds, sufficiently short delays work for all reverse terms in \eqref{eq:coeff}.
Long independent delays allow weak reverse terms and even large ones on short intervals.

The constants \(\nu_0,D,P,\gamma\) are uniform over the admissible nominal clocks and envelopes.
We choose \(V\) after fixing \(\eta,\nu,(C_j),E\) and use it for every admissible continuation.
Under stronger bi-Lipschitz and pointwise bounds, Proposition~\ref{prop:common} gives a single function of the current delays and the history for all admissible paths.

We first treat zero integrals in \eqref{eq:small} with \(\xi=\eta\).
The reverse coefficients then satisfy \(c_jd_j=0\) almost everywhere, condition \eqref{eq:gate}.
We vary the times at which the components are read and count sign changes on the resulting ordered histories. A triangular factorization reduces the oscillation estimates to successive signed integrations.
Under \eqref{eq:coeff} this explicit count satisfies \ref{v:mono}--\ref{v:drop} without bounds on iterated clocks, even if all delays vanish at some instants.
Positive integrals, however small, can lead to increases of the count.
We construct new sublevels by taking closures of sets reachable from histories with controlled oscillation under all admissible continuations.

For nonlinear rows a uniform Lipschitz bound and a sign condition at zero self value suffice for the explicit count when reverse terms are absent on delayed links.
For the one-way system with only the growth bound of \cite[(H4)]{BG} in addition to (H1)--(H3), we obtain a sharp alternative (Theorem~\ref{thm:growth}).
Suppose \(\Lip(\eta_m^n)\le L_n\), where \(L_n\ge1\) is nondecreasing and submultiplicative.
Finiteness on backwards-bounded entire solutions holds universally exactly when \(\sum_n 1/L_n=\infty\).
For a convergent series the counterexamples have smooth rows and clocks.

\subsection{Spectral and dynamical consequences}

Under \eqref{eq:gap}, the sublevel at each \(p\in\Pset\) through \(P\) has rank \(p+1\). It contains a linear space of this dimension and meets a closed complement only at zero.
For linear equations we prove exponential separation at each such rank in Theorem~\ref{thm:splitting}.
For periodic data this gives a gap after the first \(p+1\) Floquet multipliers counted with multiplicity. Under \eqref{eq:gap} and \eqref{eq:gate}, without perturbations, every \(p\in\Pset\) is available.

For a fixed \(T\)-periodic linear equation, consider the Floquet multipliers of modulus at least one.
For each such modulus take the real span of the real and imaginary parts of the corresponding eigenvectors.
By Theorem~\ref{thm:individual}, a \(T\)-periodic lower semicontinuous index invariant under nonzero scaling and satisfying \ref{v:mono}--\ref{v:drop} exists exactly when every projection \eqref{eq:proj} is injective on each of these spaces at every phase.
If injectivity holds also for the corresponding spaces of generalized eigenvectors, one index works for all sufficiently small perturbations in \eqref{eq:spectralpert}.
If this stronger test fails, arbitrarily small periodic linear perturbations acting on the full history can preclude even \ref{v:mono}--\ref{v:drop}.
In this converse the clocks stay fixed and the perturbation period may be an integer multiple of \(T\).

For constant equations with positive total delay the tests at \emph{all} nonzero moduli characterize existence with finiteness everywhere, respectively without and with local constancy at nonzero ends of long plateaux (Theorem~\ref{thm:all}).
Without periodicity, Theorem~\ref{thm:nonperiodic} tests visits to adjacent zeros on a finite-dimensional solution space.
Even with two smooth positive delays, \ref{v:mono}--\ref{v:drop} can admit a Borel index but no lower semicontinuous one.

For constant equations fix delays with positive sum and bounds on the diagonal and forward coefficients.
By Theorem~\ref{thm:mean}, small reverse gains preserve the gaps at \emph{every} \(p+1\), \(p\in\Pset\), precisely when each \(d_j\), \(j\in J\), is at most the mean \(\sum_j d_j/m\), with two exceptions.
Half the total delay is also allowed in a negative four-component cycle, and the entire delay in dimension two or in a negative three-component cycle.
The same criterion guarantees an index finite on every history.
Outside this range arbitrarily small reverse gains can give rapidly decaying analytic solutions with recurrent adjacent zeros.

For ordinary differential equations, related results include cyclic variation diminution \cite[Theorems 5--7]{BASM} and embeddings of period-map limit sets \cite[Theorems 4.1--4.2]{GZ}.
Tere\v{s}\v{c}\'ak \cite[(8.2)--(8.3) and Theorem 8.2, pp.~66--67]{Ter} treats monotone cyclic systems under his dissipativity condition \textup{(D)}.
His Poincar\'e--Bendixson theorem applies to regularizing semiflows satisfying his \(C^0\) and \(C^1\) bounds on the time maps for \(1/2\le t\le1\), provided the positive orbit closure stays in the prescribed set.
For bidirectional negative cycles under strong dissipativity, Cheng and Zhou \cite[(SD) and Theorem 4.1, pp.~12--13]{CZ} allow small multiples of a bounded \(C^1\) vector field.
If a solution stays in the domain for all forward time and its omega-limit set contains no equilibrium, that set is a nonconstant periodic orbit.

Here the index on differences of solutions gives planar embeddings of limit sets at fixed phase and a Poincar\'e--Bendixson alternative for bounded autonomous trajectories under the comparison hypotheses of Section~\ref{sec:app}.
For a single trajectory we allow several state-dependent delays without requiring weak dependence on the state.
Theorem~\ref{thm:morse} gives a finite Morse decomposition by the constant-index method of \cite{MP,G20,BGR}, using the spectral groups at zero.
For threshold delays we treat locally Lipschitz rates without the constancy near zero in \cite[Theorem 4.1]{BGR} (Corollary~\ref{cor:threshold}).
Mere continuity even with that constancy can allow nonuniqueness (Proposition~\ref{prop:nonunique}).

\par\noindent\textbf{Organization.}
Section~\ref{sec:neg} proves necessity in Theorem~\ref{thm:graph}.
Sections~\ref{sec:cuts}--\ref{sec:regular} prove nonincrease and strict drops for the explicit count.
In Section~\ref{sec:est} the factorization in Lemma~\ref{lem:LU} gives the finiteness result of Theorem~\ref{thm:finite}, completing Theorem~\ref{thm:graph}.
For Theorem~\ref{thm:robust} one can then go directly to the estimate for earlier histories in Proposition~\ref{prop:inverse} and the construction in Section~\ref{sec:robust}.
Theorem~\ref{thm:growth} and Lemma~\ref{lem:array} treat a separate problem. They give a sharp criterion on clock iterates for a one-way chain under the weaker nonlinear growth bound.
Section~\ref{sec:linear} uses sublevel ranks to order linear growth rates. In Section~\ref{sec:morse} the rates at the origin determine its position in the Morse decomposition.
Sections~\ref{sec:app}--\ref{sec:plane} apply Theorem~\ref{thm:robust} to differences of solutions to obtain planar dynamics, including for perturbations depending on the whole history.
Section~\ref{sec:boundary} combines finite sets of gaps with high-frequency estimates to prove Theorem~\ref{thm:mean}.
Section~\ref{sec:range} gives sufficient bounds and examples.

\par\noindent\textbf{Conventions and notation.}
We set \(R=mr\), use maximum norms on real coordinate spaces and omit \(c_0x^{-1}\) throughout.
Coefficient inequalities hold almost everywhere, argument constraints pointwise.
Numbered citations refer to the linked preprint when one is listed, including the version of 24 October 1994 for \cite{MPS2}.
Solutions are continuous including their histories and locally absolutely continuous during evolution, with the equations holding almost everywhere. Entire solutions are defined on \(\R\), and are backwards bounded if bounded on \((-\infty,0]\).

%% file: obstructions.tex
\section{Obstructions from a delayed link with reverse feedback}\label{sec:neg}

A bounded entire solution with nonzero histories and adjacent zeros at unbounded positive times contradicts \ref{v:mono}--\ref{v:drop}. Indeed we can select infinitely many disjoint intervals of length \(D\) ending at these times.
The contradiction uses only finiteness on this solution and a lower bound on the integer values.
We first keep the clocks fixed, then keep the coefficients and delays constant.

\input{prescribed}

The obstruction can also occur with analytic clocks that admit no simultaneous conjugacy to translations.
The next example has uniform Lipschitz bounds even for mixed compositions of the clocks.

\begin{example}\label{ex:analytic}
For \(m\ge3\) or \(\delta=-1\), let
\begin{gather*}
 \eta_j(t)=t-\pi-\alpha_j\ee^{-t^2}\sin t,\\
 x^0(t)=1-\cos t,\quad x^1(t)=-\sin t,\quad
 x^i(t)=-2+\cos(t+i)\quad(2\le i\le N)
\end{gather*}
with distinct sufficiently small \(\alpha_j>0\).
All clocks have derivatives close to one and lags at least \(2\).
The logarithms of the derivatives are bounded in modulus by
\(C(1+|t|)\ee^{-t^2}\).
The sum of this bound along any successive evaluations is uniformly finite by the gap of \(2\).
Two different clocks do not commute, as the two orders of composition have derivatives
\((1+\alpha_j\ee^{-\pi^2})(1-\alpha_k)\) and
\((1+\alpha_k\ee^{-\pi^2})(1-\alpha_j)\) at \(0\).

Use \(a_0=a_1=0\) and
\[
 b_0(t)=\frac{\sin t}{\sin(t-\alpha_1\ee^{-t^2}\sin t)}.
\]
For \(m\ge3\) take \(c_1=1,\ b_1=-1/(x^2\circ\eta_2)\), with the remaining rows solved for the diagonal after setting the incoming magnitudes to one.
For \(m=2,\ \delta=-1\) take
\(c_1=1/2,\ b_1(t)=(1+\cos t)/(2(1-\cos\eta_2(t)))\).
The quotients extend analytically across their zeros and stay between positive constants. Indeed \(t\mapsto t-\alpha_j\ee^{-t^2}\sin t\) fixes \(\pi\Z\) with derivative uniformly close to one, and one can use half angles in \(b_1\).
Substitution verifies \eqref{eq:lin}, with adjacent zeros in row \(0\) at \(2\pi\Z\).
\end{example}

\input{fixed-modes}

\subsection{Two frequencies compatible with a small-delay rescaling}

The prescribed-delay construction has no common bound on its coefficients as the delays shrink.
To see what can fail under fixed bounds, we first tune two delays with all diagonal coefficients zero.

\begin{lemma}\label{lem:modes}
For either sign and every \(m\ge2\) the following construction works for all sufficiently large multiples \(k\) of \(3\).
Take \(a_i=0,\ b_i=1\) for \(i<N\), \(b_N=B,\ c_1=A\), and \(c_j=\mu\) for \(2\le j\le N\).
Let \(d_1=d,\ d_j=(D-d)/(m-1)\) for \(2\le j\le m\).
For \((s,q,\mu)\) near \((0,1+1/k,0)\) there are smooth choices of \(A,B>0\), \(D>d>0\), such that \eqref{eq:lin} has complex exponential solutions with exponents
\(-s+\ii\) and \(-s+\ii q\), both with first amplitude equal to one.
\end{lemma}

\begin{proof}
Substitute \(x(t)=w\ee^{zt}\) in \eqref{eq:lin}. At \(\mu=0\) the characteristic determinant divided by \(z^{m-2}\), for \(z\ne0\), is
\begin{equation}\label{eq:char}
            z^2-A\ee^{-zd}-\delta B z^{2-m}\ee^{-zD}.
\end{equation}
Indeed the only nontrivial cycles in the determinant use the first two rows or the whole cycle, with both terms included also when \(m=2\).

Put \(\alpha=2\pi/3,\ \omega=4\pi/3,\ d=k\alpha+u,\ D=k\omega+v\).
At \(s=\mu=0,\ q=1+1/k\), the equations for the two roots become
\begin{equation}\label{eq:ift}
\begin{aligned}
 A\ee^{-\ii u}+\delta B\ii^{2-m}\ee^{-\ii v} &=-1,\\
 \ee^{-\ii\alpha}A\ee^{-\ii(1+h)u}
  +\ee^{-\ii\omega}\delta B(\ii(1+h))^{2-m}\ee^{-\ii(1+h)v}
  &=-(1+h)^2 ,
\end{aligned}
\end{equation}
where \(h=1/k\).
We treat \eqref{eq:ift} as a smooth system in real \(h\) near zero.
At \(h=0\) the two terms of the first equation are \(X=\ee^{-\ii\alpha}\) and \(Y=\ee^{-\ii\omega}\), respectively. These solve both equations and the complex coefficient matrix in \(X,Y\) is nonsingular.
Since \(X,Y\ne0\), the real Jacobian in \(A,B,u,v\) is nonsingular by polar coordinates.
The implicit function theorem gives solutions with nonsingular Jacobian for small \(h\). At \(h=1/k\) with \(k\) as stated, \(D>d>0\).

Fix such a \(k\) and use the full determinant at \(-s+\ii,-s+\ii q\).
A second application of the implicit function theorem gives the asserted dependence on the three parameters.
If \(w^0=0\), successive rows give \(w^1=\cdots=w^N=0\), so the normalization is possible.
\end{proof}

The two modes with common decay rate give a different obstruction from that in Theorem~\ref{thm:graph}. It concerns indices required to be finite even on rapidly decaying solutions.

\begin{theorem}\label{thm:torus}
In every dimension \(m\ge2\) and for either sign there is a sequence of autonomous linear systems with all delays positive and tending to zero and common bounds \eqref{eq:coeff}, including a common positive lower bound for every \(c_j,\ j\ge1\).
Each system has a nontrivial real analytic exponentially decaying solution on \(t\ge0\), extending analytically to \(\R\), with adjacent zeros at arbitrarily large times.
\end{theorem}

\begin{proof}
In Lemma~\ref{lem:modes} we take \(q=1+1/k\) and fix a sufficiently small \(s>0\). The two oscillatory factors have common period \(T=2\pi k\).
For large integers \(n\) set \(S=\ee^{sTn},\ \mu=S^{-2}\), and take the corresponding solution \(y\) with
\(y^0(t)=\ee^{-st}(\cos t-\cos(qt))\).
Thus \(y(t-Tn)=S y(t)\).
Define integers
\[
 e_1=2,\qquad e_m=m-2,\qquad e_j=0\quad(1<j<m),
 \qquad p_0'=0,\quad p_j'=j-2\quad(1\le j\le N).
\]
Here \(p_j'\) are scaling exponents. With the cyclic convention \(p_m'=p_0'\), set
\[
       x^j(t)=S^{p_j'}y^j(St),\qquad \widetilde d_j=(d_j+e_jTn)/S .
\]
The multiplier on \(b_i\) in the rescaled equation is
\(S^{1+p_i'-p_{i+1}'-e_{i+1}}=1\).
The multiplier on \(c_1\) is one and on every other \(c_j\) it is \(S^2\).
Hence the new reverse coefficients are \(A,1,\ldots,1\).
The numbers \(A,B\) converge to positive limits and \(\widetilde d_j\to0\).
The required zeros occur at the positive multiples of \(T/S\).
\end{proof}

Theorem~\ref{thm:torus} implies that the value \(\infty\) in Theorem~\ref{thm:robust} cannot in general be discarded even on analytic histories. Finiteness at any point of such a forward solution would contradict \ref{v:mono} and \ref{v:drop}.

The periodic solutions in Theorem~\ref{thm:fixed} also give analytic variable clocks for the remaining two-dimensional sign and, in fact, for every case.
The following perturbation keeps the solution exactly fixed.

\begin{corollary}\label{cor:noncommuting}
For every \(m\ge2\) and both signs there are analytic coefficients and analytic, pairwise noncommuting clocks with delays bounded above and away from zero such that \ref{v:mono}--\ref{v:drop} fail together.
All forward and reverse coefficients have positive magnitudes bounded away from zero, and all finite compositions of the clocks have a common bi-Lipschitz bound.
\end{corollary}

\begin{proof}
In Theorem~\ref{thm:fixed}(1) take all internal reverse links present and all delays positive.
Use the difference \(x\) of the real parts of the normalized modes, so \(x^0=\dot x^0=0\) at the common periods.
For \(y_j(t)=x^j(t-d_j)\) set
\[
           \eta_j(t)=t-d_j+\alpha_j\ee^{-t^2}y_j(t)
\]
with small positive \(\alpha_j\).
Then \(x^j(\eta_j(t))=y_j(t)D_j(t)\), where
\[
 D_j(t)=1+\alpha_j\ee^{-t^2}
      \int_0^1 (x^j)'(t-d_j+v\alpha_j\ee^{-t^2}y_j(t))\dif v .
\]
The analytic factors are uniformly close to one, so we may divide \(b_{j-1}\) by \(D_j(t)\).
If any \(y_j\) is identically zero, use \(1\) in the clock perturbation and keep \(b_{j-1}\) unchanged.
Thus the solution is preserved, and so are the zeros of its delayed inputs.
The logarithmic derivative bound in Example~\ref{ex:analytic} holds with a possibly different constant and positive lower delay, giving the assertion about compositions.

Every nonzero perturbation chosen in this way fails to commute with every nonzero translation, since the perturbation tends to zero at infinity and cannot be periodic.
Having fixed the earlier clocks, choose the next \(\alpha_j>0\) so small that its clock still fails to commute with each earlier one, by continuity at one point of inequality for each pair.
This completes the construction.
\end{proof}

%% file: prescribed.tex
\subsection{Prescribed clocks}

Suppose \eqref{eq:pattern} fails at \(j\in J\).
We prescribe \(p=x^{j-1}\) and \(q=x^j\) on intervals separated by long gaps. At a zero of \(q\), the current and delayed values entering its equation will determine which direction of crossing is possible.
In each construction the magnitudes of all allowed links are uniformly positive.

We use continuous tent functions on specified intervals, linear on both halves with value one at the midpoint and zero at and beyond the ends.
For a continuous signal \(f\) of constant sign and modulus at least \(\kappa>0\) on an interval of length \(l\), its integral against such a tent has modulus at least \(\kappa l/2\).
Thus a nonnegative multiple of the tent added to a coefficient can change the corresponding integral by any amount of the indicated sign, with a uniform bound on the multiple for bounded amounts and fixed \(\kappa,l\).

\begin{proof}[Proof of necessity in Theorem~\ref{thm:graph}]
We treat both delay classes together except for the placement of the zeros in the positive two-component case.

\casepf{1}{\(m\ge3\) or \(\delta=-1\)}
In both classes there is \(a>0\) such that \(d_j(T)\ge a\) at arbitrarily large \(T\).
Choose a sequence of these \(T\)'s more than \(100r\) apart. In each block put
\[
 u=\eta_j(T)+a/4,\qquad t=\eta_j^{-1}(u).
\]
Then \(T<t\le T+r\) and \(t-u\ge3a/4\).
We will have \(p(t)=q(u)=0\) but \(p(u)>0\).
On \([u-8r,u+8r]\) let
\begin{equation}\label{eq:pulse}
                q(s)=(s-u)\left(1-\frac{(s-u)^2}{64r^2}\right)^2 ,
\end{equation}
and let \(q=0\) outside all these intervals.
Then \(q\) is \(C^1\), \(q'(u)=1\) and \(|q'|\le1\).
For \(m\ge3\) take the other components besides \(p,q\) constant of modulus one, choosing \(\delta_j x^{j+1}=-1\).
In row \(j-1\) write \(g=0\) unless \(j-1\in J\), in which case \(g\) is a small positive multiple of the constant \(x^{j-2}\).

On each \([l_-,l_+]=[t-12r,t+12r]\) take a continuous cutoff \(\chi\) equal to one on \([t-10r,t+10r]\), linear down to zero at \(l_\pm\) and zero outside the blocks.
We prescribe
\begin{equation}\label{eq:primitive}
 p'=\chi\big(b_{j-1}(q\circ\eta_j)+g\big),\qquad
             p(l_-)=1,\quad p(t)=0,\quad p(l_+)=1 .
\end{equation}
We start with \(b_{j-1}=b_*>0\), with \(b_*,|g|\) so small that the integral of the absolute value on the right of \eqref{eq:primitive} over a block is less than \(1/8\).
We then add nonnegative multiples of tents on \([t-3r,t-2r]\) and \([t+2r,t+3r]\) to \(b_{j-1}\) to attain the two increments \(-1,1\).
Indeed \(r\le|\eta_j(s)-u|\le4r\) on both supports, and \(q(\eta_j(s))\) is negative on the first and positive on the second.
The multiples are uniformly bounded.
Let \(p=1\) between blocks. Outside \([t-3r,t+3r]\) in each block we have \(p\ge7/8\), by integration from the nearer endpoint.
Thus \eqref{eq:primitive} is the required equation with continuous bounded diagonal
\[
 a_{j-1}=(\chi-1)(b_{j-1}(q\circ\eta_j)+g)/p
\]
where \(\chi\ne1\), and zero elsewhere.

Set \(v=1\) for \(m\ge3\) and \(v=p\circ\eta_2\) for \(m=2,\ \delta=-1\).
We claim that for sufficiently small \(|g|\),
\begin{equation}\label{eq:denom}
                    \inf_{\R}(p+q^2)>0,\qquad \inf_{\R}(v+q^2)>0 .
\end{equation}
For \(g=0\) the function \(p\) is nonnegative, nonincreasing up to \(t\) and nondecreasing afterwards in each block.
For \(|s-u|\le a/8\), both \(s,\eta_2(s)\) precede \([u+a/4,u+a/2]\).
On this interval
\[
                 u-r\le\eta_j\le\eta_j(T)=u-a/4 ,
\]
so the integral of \(b_*|q\circ\eta_j|\) there gives a uniform positive lower bound for \(p(s)\) and \(p(\eta_2(s))\).
If either value is below \(7/8\) then \(s\in[t-3r,t+4r]\) for some block.
Here \(|s-u|\le5r\), so \eqref{eq:pulse} bounds \(|q|\) away from zero outside the \(a/8\)-neighbourhood of \(u\).
This proves \eqref{eq:denom} at \(g=0\).
Changing \(g\) changes each prescribed integral before the tent adjustment by at most \(24r|g|\), and hence \(p\) by at most \(48r|g|\), using the common endpoint data. This proves the claim.

Now let
\[
 A=\frac{2+q'}{p+q^2},\qquad B=\frac{2}{v+q^2},\qquad
 c_j=A,\quad b_j=B,\quad a_j=(A-B)q .
\]
Then \(q'=A p-B v+a_jq\).
In each constant row take unit magnitudes for the permitted links and solve for the diagonal by division by that constant.
All coefficients have the required bounds, and \(q(t)>0\) at the adjacent zeros in row \(j-1\).

\casepf{2}{\(m=2,\ \delta=1\)}
Both inputs to \(q\) have positive coefficients. We arrange for \(q\) to cross upwards at \(u_1\) with
\[
              p(u_1)>0,\qquad p(\eta_2(u_1))=0 .
\]
Thus the adjacent zero will occur in row \(1\).

We first choose the times. In each block write
\[
 u_0=\eta_1(t_0),\qquad w=\eta_2(u_1),\qquad t_1=\eta_1^{-1}(u_1).
\]
We need constants \(h,b>0\), common to all blocks, such that
\begin{equation}\label{eq:schedule}
\begin{aligned}
 w+2h&\le t_0,\qquad t_0+2h\le u_1,\qquad u_1+3h\le t_1,\\
 \eta_1(w+h)&\le u_0-b,\qquad
 u_0+b\le\eta_1(u_1+h)\le\eta_1(u_1+2h)\le u_1-b,\\
 \eta_2(s)&\le w-h\qquad (|s-u_0|\le b).
\end{aligned}
\end{equation}
We take \(b\le h\) and keep the different \(t_0\)'s more than \(100r\) apart.

\partpf{1}
Suppose both delays are at least \(a>0\).
Put \(h=a/4\). Among \(\lceil8r/a\rceil\) consecutive intervals of length \(h\) starting arbitrarily late, some interval has \(\eta_1\)-increment at least \(h/2\), since the total increment is at least the total length minus \(r\).
Choose \(t_0\) with \(u_0\) the midpoint of the image of this interval.
Then \(\eta_1(t_0-h)\le u_0-h/4\) and \(\eta_1(t_0+h)\ge u_0+h/4\).
Take \(w=t_0-2h,\ u_1=\eta_2^{-1}(w)\).
The two lower bounds on the delays now give \eqref{eq:schedule} with \(b=h/4\), using \(u_0\le t_0-4h\) for the last inequality.

\partpf{2}
Suppose \(d\) is recurrent and both delays are positive at \(u_*\).
Take \(u_1=u_*+s_n\) along the returning sequence, and set \(t_0=(w+u_1)/2\).
After translation back by \(s_n\) these times converge to the corresponding times obtained from \(u_*\).
This holds also for \(t_1\), by bounded delays and strict increase of the limiting clock.
In the limit \(w<t_0<u_1<t_1\) and \(\eta_2(u_0)<w\).
Choose \(h>0\) small and then \(b>0\) small so that all the required margins in \eqref{eq:schedule} hold strictly in the limit, using strict increase of \(\eta_1\) and continuity of \(\eta_2\).
They then hold on a subsequence.

In either class, let \(L=u_1-u_0\) and put
\[
 q(s)=-\frac{L}{\pi}\sin\frac{\pi(s-u_0)}{L}\qquad(u_0\le s\le u_1).
\]
Elsewhere use \(q(s)=(2r/\pi)\sin(\pi\min\{z,r\}/(2r))\), where \(z\) is the distance to the union of these intervals.
Thus \(q\) is \(C^1\) with slopes \(-1,1\) at \(u_0,u_1\), and \(2h\le L\le2r\).

On \([l_-,l_+]=[w-3r,t_1+3r]\) choose \(\chi\) as in Case~1, now equal to one on \([w-2r,t_1+2r]\).
Use \(p'=\chi b_0(q\circ\eta_1)\) to attain
\[
              p(l_-)=-1,\quad p(w)=0,\quad p(t_0)=1,\quad p(l_+)=-1 .
\]
Outside the blocks we set \(p=-1\).
We start with \(b_0\) a positive constant so small that \(\int_{l_-}^{l_+}\chi b_0|q\circ\eta_1|<1/8\) on every block.
For the three increments we add nonnegative multiples of tents on
\([w-h,w]\), \([w,w+h]\) and \([u_1+h,u_1+2h]\), respectively.
By \eqref{eq:schedule} the signal \(q\circ\eta_1\) has the required signs \(+,+,-\) there, with uniform lower bounds in modulus. Thus all three increments can be attained with bounded multiples.
We have \(|p|\le9/8\), with \(p\le-7/8\) up to \(w-h\) in the block and \(p\ge7/8\) on \([t_0,u_1+h]\).
As in \eqref{eq:primitive}, we use the diagonal to implement the cutoff where \(p\) is bounded away from zero.

Write \(v=p\circ\eta_2\).
Near \(u_0\) we have \(v\) below \(-1/2\) by \eqref{eq:schedule}, while near \(u_1\) we have \(p>1/2\).
These neighbourhoods have uniformly positive widths.
For \(y_\pm=\max(\pm y,0)\), put
\[
 F=q'-(p+v)/16,\qquad D_\pm=\frac{F_\pm}{q^2+p_\pm^2+v_\pm^2},
\]
taking zero when the numerator vanishes.
On uniform neighbourhoods of \(u_0,u_1\), \(F\) has the sign of the corresponding slope. The denominator for that sign is bounded away from zero there, and \(|q|\) is bounded below elsewhere.
Thus \(D_\pm\) are bounded and continuous. Finally
\[
 c_1=1/16+D_+p_++D_-p_-,\qquad
 b_1=1/16+D_+v_++D_-v_-,\qquad a_1=(D_+-D_-)q
\]
give \(q'=c_1p+b_1v+a_1q\).
At each \(u_1\) we have \(q(u_1)=v(u_1)=0\) and \(p(u_1)>0\), as required.
\end{proof}

Case~1 used only \(\limsup_{t\to\infty}d_j(t)>0\) for one \(j\in J\).
In Case~2 it suffices that some sequence of translates converge locally uniformly to delays with strictly increasing clocks and a common instant of positive delay.
In particular this holds if the clocks and their inverses have a common modulus of continuity and \(\limsup_{t\to\infty}\min(d_1(t),d_2(t))>0\), by compactness on bounded intervals.

%% file: fixed-modes.tex
\subsection{Two frequencies for prescribed constant delays}

For a direct example with two unit delays, consider
\[
 \dot x^0(t)=x^1(t-1),\qquad
 \dot x^1(t)=\tfrac{5\pi^2}{2}x^0(t)-\tfrac{13\pi^2}{2}x^0(t-1).
\]
With \(x^1(t)=(x^0)'(t+1)\) the equation reduces to
\((x^0)''(t)=\tfrac{\pi^2}{2}(5x^0(t-1)-13x^0(t-2))\).
Frequencies \(2\pi\) and \(3\pi\) both work.
Taking \(x^0(t)=\cos(2\pi t)-\cos(3\pi t)\) gives \(x^0(2n)=x^1(2n-1)=0\) for all integers \(n\).

We next prescribe constant delays and require one positive lag on a pair with reverse feedback. With three or more components we can allow every other delay to vanish.
Realization of several imaginary roots by varying coefficients and delays is studied, for example, in \cite[Theorems 2.1, 2.2 and 2.4]{BL} for scalar equations and products of scalar factors.
Here we keep every delay fixed, impose the sign and sparsity restrictions of \eqref{eq:lin}, and vary the frequencies.
The only two delays that enter the first step are the sums around a two-edge loop and the full cycle.

\begin{theorem}\label{thm:fixed}
Let all \(d_i\) be prescribed nonnegative constants. Suppose there is a \(j\in J\) with \(d=d_j>0\).
Write \(D=\sum_{i=1}^m d_i\). If \(m=2\), assume also \(d<D\).
For either sign \(\delta\), there are constant coefficients satisfying \eqref{eq:coeff}, with \(c_i>0\) exactly for \(i\in J\), giving the following examples.
\begin{enumerate}
\item A four-dimensional real space of periodic solutions with a common period.
Consequently, for every fixed linear map \(L:\X\to\R^3\), some nonzero periodic solution has \(Lx_t=0\) at all integer multiples of that period.
\item For a different choice of coefficients, a minimal invariant two-torus carrying an irrational translation. One may also realize this torus on the compact global attractor of a smooth system of the form \eqref{eq:source}.
\end{enumerate}
\end{theorem}

\begin{proof}
We construct two imaginary roots of the characteristic determinant, with frequency ratio varying over an open interval.
When \(d<D\) we reduce to two rows and use the phase difference between the two delays. When \(d=D\) we keep a third row and use the dependence of the modulus on frequency.

\step{1}{Reduction to two rows}
Assume \(d<D\) in Steps~1--4. Substitute \(x(t)=w\ee^{zt}\) in \eqref{eq:lin}.
For \(\Omega>0,\ \epsilon>0\), multiply rows \(j-1,j\) by \(1/\Omega\) and every other row by \(\epsilon/\Omega\).
Prescribe the following coefficients \emph{after} this scaling.
The diagonal coefficients of the differential equation are \(\alpha,0\) on the selected pair and \(-1\) elsewhere.
The forward magnitudes are one except for \(B\) in row \(j\).
Use reverse coefficient \(A\) in row \(j\), and \(\mu\) on all other allowed reverse links.
At \(\mu=0\) the scaled determinant is
\begin{equation}\label{eq:scaled}
 \left[(z/\Omega-\alpha)z/\Omega-A\ee^{-zd}\right](1+\epsilon z/\Omega)^{m-2}
                     -\delta B\ee^{-zD}.
\end{equation}
Indeed the only nontrivial permutation cycles available are the selected pair and the full circuit, giving both contributions even when \(m=2\).
The scaled matrix is smooth down to \(\epsilon=0\).

Write \(F(z)\) for \eqref{eq:scaled} at \(\epsilon=0\).
For fixed \(\Omega\) we seek a solution of
\[
              F(\ii\omega_-)=F(\ii\omega_+)=0,\qquad \omega_+=q\omega_-,
              \qquad \omega_->0,\quad q>1 ,
\]
with \(A,B>0\) and nonsingular real Jacobian in \(A,B,\alpha,\omega_-\) at fixed \(q\).

\step{2}{Choice of phases}
Except when \(\delta=-1,\ D=2d\), choose \(\Delta\) slightly larger than
\[
 \begin{cases}
 \pi/D,&\delta=1,\\
 2\pi/D,&\delta=-1,\ D>2d,\\
 \pi/d,&\delta=-1,\ D<2d .
 \end{cases}
\]
Then the numbers
\begin{equation}\label{eq:phase}
 A=-\frac{\sin(D\Delta)}{\sin((D-d)\Delta)},\qquad
 \delta B=\frac{\sin(d\Delta)}{\sin((D-d)\Delta)}
\end{equation}
give \(A,B>0\) and \(A\ee^{-\ii d\Delta}+\delta B\ee^{-\ii D\Delta}=-1\).
The signs follow by considering \(d\Delta,D\Delta,(D-d)\Delta\) on the indicated sides of the multiples of \(\pi\).

Take a sequence \(\Omega\to\infty\) with \(d\Omega,D\Omega\) tending to zero modulo \(2\pi\).
For example take \(d\Omega=2\pi n\) and use integer multiples \(nD/d\) approaching integers, by periodicity or the pigeonhole principle.
Set
\[
 q=\frac{\Omega+\Delta}{\Omega-\Delta},\quad
 \omega_-=\Omega-\Delta+u,\quad
 \omega_+=\Omega+\Delta+qu .
\]
Let \(F_\pm=F(\ii\omega_\pm)\).
After substitution these are smooth functions of \(A,B,\alpha,u\) and the parameters
\(1/\Omega,q,d\Omega\bmod 2\pi,D\Omega\bmod 2\pi\), taking the angles near zero.
Indeed \(\omega_\pm/\Omega\) is \(1\) plus the frequency offset divided by \(\Omega\), and the exponential factors use just the angles and offsets.

At the limiting parameters \(0,1,0,0\), take \(\alpha=u=0\) and \eqref{eq:phase}.
Both equations hold. In the two complex rows
\((F_++\overline{F_-})/2,\ (F_+-\overline{F_-})/2\)
the real Jacobian is block diagonal.
The first row has derivatives in \(A,B\) equal to \(-\ee^{-\ii d\Delta},-\delta\ee^{-\ii D\Delta}\), independent over \(\R\).
The second has derivatives in \(\alpha,u\) equal to
\[
          -\ii,\qquad
           \ii\big[dA\ee^{-\ii d\Delta}+D\delta B\ee^{-\ii D\Delta}\big].
\]
The bracket has imaginary part \((D-d)A\sin(d\Delta)\ne0\).
Hence the implicit function theorem gives the required solution with nonsingular Jacobian for a sufficiently large finite \(\Omega\).
Here varying \(u\) at fixed \(q\) varies \(\omega_-\) with derivative one.

\step{3}{The exceptional ratio}
For \(\delta=-1,\ D=2d\) set
\[
 \Omega=1,\quad \alpha=0,\quad \omega_-=2\pi/d,\quad \omega_+=3\pi/d,\quad
 A=(\omega_+^2-\omega_-^2)/2,\quad B=(\omega_+^2+\omega_-^2)/2 .
\]
These solve the two equations.
In the order \(-,+\) the derivatives in \(A,B\) are real, with rows \((-1,1),(1,1)\).
The imaginary derivatives in \(\alpha,\omega_-\) at \(q=3/2\) have rows
\[
              (-\omega_-,d(A-2B)),\qquad
              (-\omega_+,qd(-A-2B)).
\]
Their determinant is \(2q\omega_- d A\ne0\).

\step{4}{Restoring the other links}
With \(\Omega\) fixed as in Step~2 or~3, we apply the implicit function theorem to the full scaled determinant at \(\ii\omega_-\) and \(\ii q\omega_-\), now allowing \(q\) to vary directly.
Thus for small positive \(\epsilon,\mu\) the roots exist with \(A,B>0\) for every \(q\) in a nonempty open interval.
Dividing the scaled coefficients by the corresponding row factors gives finite coefficients with the required signs.

\step{5}{The case \(d=D\)}
Here \(m\ge3\).
Choose an additional row \(l\notin\{j-1,j\}\).
Use the same scaling as in Step~1 except that the row factor for \(l\) is now \(1/\Omega\).
Give the three distinguished rows the same scaled diagonal coefficient \(h=\delta H\), where \(H>0\).
Retain the other scaled coefficients of Step~1 and put \(B=\delta A(h-g)>0\) for real \(g\) near zero.
At \(\epsilon=\mu=0\) the scaled determinant is
\begin{equation}\label{eq:cubic}
      (z/\Omega-h)^3-A(z/\Omega-g)\ee^{-dz},
\end{equation}
since the term for the transposition is \(-A(z/\Omega-h)\ee^{-dz}\) and the full circuit contributes \(-\delta B\ee^{-dz}\).

Take \(\Omega=2\pi n/d\) and \(\omega_Q=Q\Omega+u_Q\), \(Q=1,2\).
At \(z=\ii\omega_Q\) the exponentials in \eqref{eq:cubic} are \(\ee^{-\ii d u_Q}\).
The equations extend smoothly to \(1/\Omega=0\).
At that limit and \(g=0\), equality of the squared moduli gives
\[
        A^2=(1+H^2)^3=(4+H^2)^3/4,\qquad
        H^2=\frac{4-4^{1/3}}{4^{1/3}-1}.
\]
Take the positive \(H,A\). The two modulus equations have nonsingular Jacobian in \(H,A\), since \((1+H^2)/(4+H^2)\) has positive derivative.
The arguments then determine the two \(u_Q\) independently modulo \(2\pi/d\), with derivative \(d\) in the corresponding phase equation.
Thus the real Jacobian in \(H,A,u_1,u_2\) is invertible.
At the limiting solution, differentiation in \(g\) gives \(H'=A'=0\), since \(|\ii Q-g|^2=Q^2+g^2\).
As \(\arg(\ii Q-g)\) has derivative \(1/Q\) at zero, \(d u_Q'=1/Q\).

By the implicit function theorem the solution persists for small \(1/\Omega,g,\epsilon,\mu\).
At \(g=0\), as \(1/\Omega,\epsilon,\mu\to0\),
\[
      \Omega\frac{\mathrm d}{\mathrm dg}\frac{\omega_2}{\omega_1}
                  \longrightarrow \frac1{2d}-\frac2d\ne0 .
\]
We can therefore fix \(n\) large and \(\epsilon,\mu>0\) small and vary \(g\) to obtain an open interval of frequency ratios, now with the required signs in all rows.

In both constructions we may normalize \(w^0=1\), since \(w^0=0\) would imply \(w^1=\cdots=w^N=0\) by successive rows.

\partpf{1}
Choose a rational \(q\). The real and imaginary parts of the two modes span four dimensions even on histories, since the exponentials with frequencies \(\pm\omega_-,\pm\omega_+\) in component zero are independent on every interval of positive length.
All solutions in this span have a common period.
Since \(L\) has range of dimension at most three, its restriction to this space of histories at time zero has a nonzero kernel. Periodicity gives the same zero observation at every integer multiple of the period.

\partpf{2}
For irrational \(q\) we vary the phases of the two modes independently and take the real part of their sum.
This defines a continuous injection from \((\R/2\pi\Z)^2\) into \(\X\) by the same independence.
The compact image is a torus. Its flow is translation by \((\omega_-t,\omega_+t)\), minimal by the density of irrational rotations.

For dissipativity, let \(Q\) exceed the absolute values of all coordinates there. Subtract \(L\chi(x^i)x^i\) in row \(i\), with \(\chi\) smooth, zero on \([-Q,Q]\), one off \([-2Q,2Q]\), and \(0\le\chi\le1\).
For \(C\) bounding the absolute row sums of the linear system and \(L>C\), the upper right derivative satisfies
\[
 D^+|x(t)|\le -L|x(t)|+C\norm{x_t}+2LQ .
\]
Choose \(Q_1>2LQ/(L-C)\) and \(\kappa>0\) with \(\kappa+C\ee^{\kappa r}<L\).
Comparison at a first contact gives
\(|x(t)|\le Q_1+\norm{x_0}\ee^{-\kappa t}\) for \(t\ge0\).
The constant ball of radius \(Q_1+1\) is positively invariant by the same inequality and absorbs bounded sets. After time \(r\) its images have a common Lipschitz bound.
By compactness, the intersection of the closed unions of these images over times \(t\ge n\), \(n>r\), attracts the ball. Continuity of the solution maps gives invariance, using convergent subsequences of preimages for the reverse inclusion.
This is a compact global attractor containing the torus.

\end{proof}

In (1) we may take any pair of fixed current or delayed evaluations, appending a zero coordinate.
Thus even a strict-drop test using simultaneous current neighbours instead of \eqref{eq:proj} fails for this periodic space.
For \eqref{eq:proj} in row zero one can simply take the difference of the real parts of the normalized modes, since at the common periods \(x^0=\dot x^0=0\).

For constant linear equations the result yields the following version of Theorem~\ref{thm:graph}.

\begin{corollary}\label{cor:constantgraph}
Fix the constant delays and \(J\). Every \emph{constant-coefficient} equation of the pattern admits a functional satisfying \ref{v:mono}--\ref{v:drop} if and only if
\[
      d_j=0\quad(j\in J)
           \qquad\text{or}\qquad m=2,\ d_2=0 .
\]
\end{corollary}

\begin{proof}
Necessity follows from Theorem~\ref{thm:fixed}(1).
For sufficiency use Theorem~\ref{thm:graph} when \(d_j=0\) for \(j\in J\).
If \(m=2,\ d_2=0\), the coefficient of \(x^0\) in row \(1\) is the constant \(C=c_1+\delta b_1\).
When \(C\ne0\) use Theorem~\ref{thm:graph} with \(c_1=0,\ b_1=|C|\) and closing sign \(\sgn C\). The projections \eqref{eq:proj} do not depend on the sign.
If \(C=0\), then \(x^1\) solves a scalar homogeneous ordinary differential equation.
An adjacent zero after at least \(2r\) of evolution implies \(x^1=0\) throughout the evolution interval.
Row zero then also gives a homogeneous ordinary differential equation over the final \(r\), so \(x_t=0\).
A constant index works with lookback \(2r\).
\end{proof}

With several disjoint pairs, the simultaneous resonance can involve more than two frequencies.

\begin{corollary}\label{cor:many}
If \(J\) contains \(k\ge2\) indices \(j\) with \(d_j>0\) for which the pairs \(\{j-1,j\}\) are disjoint, the dimensions in Theorem~\ref{thm:fixed}(1) and (2) can be taken to be \(2k\) and \(k\), respectively, with the kernel assertion for \(L:\X\to\R^{2k-1}\).
All diagonal coefficients can be strictly negative.
\end{corollary}

\begin{proof}
First decouple the pairs, setting \(b_{j-1}=1,\ c_j=A_j,\ a_{j-1}=a_j=-h_j\) on the chosen pairs, all other diagonal coefficients to \(-1\) and all remaining links to zero.
The factor for the \(j\)-th pair is \((z+h_j)^2-A_j\ee^{-zd_j}\).
Choose distinct \(\omega_j=(2n_j+1)\pi/d_j>0\).
At \(z=\ii\omega_j\) its factor vanishes for \(h_j=0,\ A_j=\omega_j^2\), with derivatives \(2\ii\omega_j,1\) in \(h_j,A_j\).
All the other factors are nonzero there.
Thus the real Jacobian of the \(k\) complex determinant equations is invertible by blocks.
Increasing \(\omega_j\) slightly gives \(h_j>0\), since implicit differentiation of the imaginary part gives \(h_j'=A_jd_j/(2\omega_j)>0\) at the starting value.
Now choose the frequencies in these open intervals either all rational or rationally independent, avoiding in the second case the countably many integer relations.
Turn on every other permitted link with a small positive magnitude by the implicit function theorem.
The mode normalization, dimension and kernel arguments apply as before.
For rationally independent frequencies the translation on the \(k\)-torus is minimal by Kronecker's theorem.
The same damping construction gives the compact attractor, with the cutoff taken nondecreasing in the absolute value.
\end{proof}

%% file: cuts.tex
\section{Sign changes on ordered histories}\label{sec:cuts}

The obstruction in Section~\ref{sec:neg} uses a reverse term acting on a component whose earlier values are still needed.
We begin the positive theory with the condition
\begin{equation}\label{eq:gate}
                     c_j(t)d_j(t)=0\quad\text{a.e.},\qquad 1\le j\le N .
\end{equation}
The reverse terms may therefore switch on and off with the delays.
For \(0\le c_j\le M\), condition \eqref{eq:gate} is equivalent to
\(\int_{\eta_j(t)}^t c_j=0\) for every \(t\).
Indeed, if \(\eta_j(t)<t\) then \(\eta_j(u)<u\) throughout \([\eta_j(t),t]\), by strict increase.
Conversely every \(u\) with \(\eta_j(u)<u\) lies in the interior of such an interval for a rational \(t>u\) close enough to \(u\).

\subsection{The count and the observation times}

We use an ordered list of intervals, each carrying real values, allowing singletons.
To include the sign of the closing link, we extend the list by successive copies, multiplying the values by \(\delta\) at each repetition.

\begin{definition}\label{def:word}
For a finite nonempty selection \(w_1,\ldots,w_l\) of nonzero values in order, its cost is
\begin{equation}\label{eq:cost}
 \sum_{k=1}^{l-1}{\bf 1}_{w_kw_{k+1}<0}+{\bf 1}_{\delta w_l w_1<0}.
\end{equation}
The variation of the list is the supremum of these costs, with value \(p_0\) if there is no nonzero value.
We call a finite selection a witness for its cost.
\end{definition}

The last summand in \eqref{eq:cost} rounds the internal number of changes up to \(\Pset\). Inserting a nonzero sample never lowers cost, by the triangle inequality on the two signs. Between two consecutive samples one may insert a nonnegative linear combination of their values without increasing variation. Zeros in this operation are omitted, and across the closing link one uses the signed copy. These statements follow by including the two neighbouring samples in any witness whenever they are nonzero.

To compare delayed inputs at different times we need both the interval still stored by each sender and its current value at the selected time.

\begin{definition}\label{def:cuts}
A cut is a vector \(s=(s_0,\ldots,s_N)\) such that
\[
 s_0\ge s_1\ge\cdots\ge s_N,\qquad
                   \eta_j(s_{j-1})\le s_j\quad(1\le j\le N).
\]
Its ordered history is
\begin{equation}\label{eq:list}
 x^0|_{[\eta_m(s_N),s_0]},\
 x^1|_{[\eta_1(s_0),s_1]},\ \ldots,\
 x^N|_{[\eta_N(s_{N-1}),s_N]},
\end{equation}
each interval in increasing order. Write \(W(s;x)\) for the variation.
For the common cut \(s_i=t\), write \(W(t,\phi)\) for this count with \(x_t=\phi\). The maximum absolute value on the same list is \(A(t,\phi)\), the active norm.
For \(\rho\ge0\) let \(W_\rho(t,\phi)\) count only values of modulus \(>\rho\norm{\phi}\), so \(W_0=W\).
We abbreviate \(W(t,x_t),A(t,x_t)\) by \(W(t),A(t)\).
\end{definition}

The active norm is a seminorm on the full history space.
It is continuous jointly in the history and the interval endpoints. The counts \(W_\rho\) are lower semicontinuous in the same variables, since each interval can be read on a fixed unit interval by affine parametrization and strict witnesses persist. This also works at collapsed intervals.
If a variation is finite and the list is nonzero, some witness attains it.

An important second choice of cut uses
\begin{equation}\label{eq:F}
 F_0=\mathrm{id},\qquad F_j=\eta_j\circ F_{j-1}\quad(1\le j\le N),
 \qquad H=\eta_m\circ F_N .
\end{equation}
The cut \(s_j=F_j(t)\) will be called the aligned cut at \(t\).
Its list is \(x^0|_{[H(t),t]}\) followed by the single values \(x^j(F_j(t))\), \(1\le j\le N\).
All \(F_j,H\) are increasing homeomorphisms of \(\R\) with \(t-R\le H(t)\le F_j(t)\le t\). In Figure~\ref{fig:cuts} the blue segments and dots show the stored intervals and singletons. The dashed arrows indicate successive applications of \(\eta_1\) and \(\eta_2\) on the aligned cut, and their separate applications at \(t\) on the common cut.
\input{cut-figure}

\subsection{Variation under an advance of the cut}

Advancing one component can lengthen its stored interval, while the receiving component consumes the initial part of that interval.
The difficulty is the predecessor term in the advancing row. Under \eqref{eq:gate} it acts only when that row has no stored interval of positive length.

\begin{proposition}\label{prop:move}
Under \eqref{eq:gate}, if \(s\le s'\) componentwise are cuts, then
\[
                     W(s';x)\le W(s;x).
\]
Here \(x\) supplies the initial list and satisfies the equations during every advance from \(s_i\) to \(s'_i\). A zero list stays zero.
For this proposition \(b_i\ge0\) suffices in place of the lower bound in \eqref{eq:coeff}.
\end{proposition}

\begin{proof}
We first describe an admissible motion, then approximate it by elementary changes of the list.

\step{1}{Moving times}
For a scalar parameter \(u\), put \(s_i(u)=\min\{s_i',\max\{s_i,u\}\}\).
The ordering of the coordinates persists.
If \(s_j(u)=s'_j\), feasibility follows from the final cut. Otherwise \(s_j(u)\ge u\), and either \(s_{j-1}(u)\le u\) or \(s_{j-1}(u)=s_{j-1}\). Feasibility follows from retardation or the initial cut.
Split the path at the finitely many endpoints \(s_i,s'_i\). In each open piece a time is either fixed or moving at \(u\).
When \(j\ge1\) moves and \(d_j(u)=0\), we have
\[
         u\le s_{j-1}(u),\qquad
         \eta_j(s_{j-1}(u))\le u=\eta_j(u).
\]
Thus \(s_{j-1}(u)=u\), and the \(j\)-th interval is a singleton.

\step{2}{Elementary updates}
Partition each piece into cells \(I\) of length at most \(h<1/M\).
Starting with the original list, extend each moving signal by its latest value between updates, always discarding the prefixes excluded by the moving cut.
For a moving \(j\) with \(\int_I c_j>0\), choose one interior point of \(I\) at which \(d_j=0\). At this point add to the current \(j\)-th value the current value on its left times \(\int_I c_j\). This is a replacement of a singleton by Step~1.
At the right end of \(I\), for every moving \(i\) replace the endpoint value \(w\) by
\begin{equation}\label{eq:euler}
                  \left(1+\int_I a_i\right)w+
                      \left(\int_I b_i\right)w_{\rm right},
\end{equation}
where \(w_{\rm right}\) is the first value of the next interval, signed by \(\delta_i\).
Coincident operations are performed successively with the latest available values.
At a replacement we may first insert the new value next to the old one and then delete the old endpoint. The nonnegative combinations in both operations, copying and deletion cannot raise variation by \eqref{eq:cost}. They also preserve the zero list.

\step{3}{Passage to the solution}
On a cell of length \(l\) the supremum grows by a factor at most \((1+2Ml)^{2m}\). Thus all approximate values are bounded on the fixed path, and the change in each moving endpoint within a cell is \(O(l)\).
Take a common modulus \(\omega(h)\to0\) for the exact signals on the path and the signals composed with the clocks on the relevant compact intervals.
If \(E_k\) bounds the errors of all constructed values through the beginning of a cell, each sample used in an update differs from its exact counterpart anywhere in the corresponding integral by at most
\(E_k+C(h+\omega(h))\).
Indeed an earlier constructed sample has its stored error, and a sample constructed within the cell differs from its value at the beginning by \(O(l)\) plus the exact modulus.
For the predecessor update the exact predecessor has time \(u\) there by Step~1.
Comparing the sum of the increments with the integral equation gives, for the errors at cell ends,
\[
 E_{k+1}^{\,\rm end}\le(1+Cl)E_k+Cl(h+\omega(h)).
\]
More explicitly, one can take \(E_k\) to be the maximum error at \emph{mesh endpoints} through cell \(k\), starting with zero on the initial list. Every sample strictly inside an earlier cell differs from its left mesh value by \(O(h)\), so the same sample estimate applies with this choice and the recurrence holds for \(E_{k+1}\) itself.
Iteration gives uniform convergence at the mesh endpoints and then on the lists.
Every finite witness on the final list persists in the approximations. This proves the proposition.
\end{proof}

Bal\'azs and Garab \cite[\S5]{BG} also ask about piecewise continuous delayed times. For monotonicity alone one can allow arbitrary jumps of nondecreasing arguments.

\begin{corollary}\label{cor:jumps}
For common cuts, \(W\) is nonincreasing if every \(\eta_j\) is merely nondecreasing with \(t-r\le\eta_j(t)\le t\), provided \eqref{eq:gate} and the coefficient bounds hold.
This includes sample-and-hold inputs with those bounds.
\end{corollary}

\begin{proof}
Move all components at once. A predecessor update still acts on a singleton because the cut is common, and jumps of the clocks only delete prefixes.
In the error estimate let \(\omega_x\) be a modulus of continuity of \(x\) on the relevant compact interval.
In a cell \(I=[v,w]\) the extra error due to the forward samples in row \(i\) is bounded by
\[
 M|I|\,\omega_x(\eta_{i+1}(w)-\eta_{i+1}(v)).
\]
For each \(\epsilon>0\), cells with argument increment exceeding \(\epsilon\) have total length at most \(h\) times the total increment divided by \(\epsilon\).
On the other cells the modulus is at most \(\omega_x(\epsilon)\). Thus the total error tends to zero as \(h\to0\) and then \(\epsilon\to0\).
The proof of Proposition~\ref{prop:move} now applies.
\end{proof}

For a nonzero solution we will also need to exclude loss of the entire active history.

\begin{lemma}\label{lem:noext}
Assume \eqref{eq:coeff} and \eqref{eq:gate}. If \(A(u)>0\), the first later time \(t\) with \(A(t)=0\), if any, satisfies \(H(t)=t\), so every delay vanishes at \(t\).
In particular \(A\) remains positive if \(H<\mathrm{id}\). It also remains positive if all clocks are the identity.
The following bound holds for any \(u\) in the evolution interval, even without \eqref{eq:gate},
\begin{equation}\label{eq:growth}
                     |x(t)|\le A(u)\ee^{3M(t-u)}\qquad(t\ge u).
\end{equation}
\end{lemma}

\begin{proof}
Every value sampled at a time before \(u\) in the subsequent evolution lies in the list at \(u\), by monotonicity of the clocks.
The integral inequality for the running supremum gives \eqref{eq:growth}.
For identity clocks backward uniqueness of the linear ordinary differential equation suffices.

Let \(t>u\) be the first time when \(A(t)=0\).
Suppose \(H(t)<t\). Then some \(d_j(t)>0\), using \(j=m\) for component zero.
The sender vanishes on \([\eta_j(t),t]\) and has no predecessor term on a left neighbourhood of \(t\) by \eqref{eq:gate} or the absence of \(c_0\).
Its equation and \(b_i\ge\beta\) imply that the next sender vanishes on the image of this neighbourhood under the next clock. A continuous sampled signal zero almost everywhere there is zero everywhere.
The image extends strictly to the left of the next stored interval and joins it at its left endpoint.
Thus the next sender vanishes from strictly before that interval up to \(t\).
Repeating the argument around the cycle, the predecessor now vanishes near \(t\) at each step.
After a full circuit every stored interval, including the first one, has been extended to the left by a positive amount.
By continuity of the clocks \(A(v)=0\) for \(v<t\) sufficiently close to \(t\), a contradiction.
\end{proof}

\subsection{When the explicit count can increase}

The smallness assumption in Theorem~\ref{thm:robust} cannot be used to keep this same formula for \(V\).
There is a local characterization for each linear equation.
A related restriction on a prescribed sign count appears in Fusco and Rocha \cite[Theorem 6.1 and Lemma 6.2]{FR}. Under domain assumptions on a scalar semigroup on \(C[0,1]\), they deduce locality of its generator. Here a reverse input can introduce a new sign at the end of a stored interval.

\begin{proposition}\label{prop:necessary}
For \(m\ge3\), \(W\) is nonincreasing for every initial time and history in \eqref{eq:lin} if and only if \eqref{eq:gate} holds.
For \(m=2\) the necessary and sufficient conditions, almost everywhere, are
\[
 c_1=0\ \text{where }d_1,d_2>0,\qquad
 b_1+\delta c_1\ge0\ \text{where }d_1>0,\ d_2=0 .
\]
\end{proposition}

\begin{proof}
Sufficiency follows from Proposition~\ref{prop:move}. In the two-dimensional case, where \(d_1>0,\ d_2=0\), replace \(b_1\) by \(b_1+\delta c_1\) and \(c_1\) by zero without changing the equation.

If a condition fails on a set of positive measure, take a common Lebesgue point \(t\) of the coefficients there and an offending \(j\).
We have \(d_j(t)>0\). Prescribe \(x^j(t)=0\) with \(x^j\) strictly negative earlier in its history.
Choose \(x^{j-1}(t)\) large positive and \(\delta_j x^{j+1}(\eta_{j+1}(t))=-1\), so the right derivative of \(x^j\) at \(t\) is positive.
For \(m\ge3\) constant nonzero histories in all other coordinates suffice.
For \(m=2,\ d_2(t)>0\), join \(x^0(\eta_2(t))=-\delta\) to \(x^0(t)>0\) linearly, taking the older part constant.
In the remaining case \(\delta=-1,\ d_2(t)=0,\ c_1(t)>b_1(t)\), use \(x^0=1\) on the initial history.
The asserted right derivative follows in each case by averaging the integral equation at \(t\).
For small advances, a negative sample in the interior of the \(j\)-th history persists, as does the negative signed input on its right. All old changes can still be witnessed. The new positive endpoint between these two signs adds two changes.
\end{proof}

%% file: cut-figure.tex
\begin{figure}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
  stored/.style={line width=1.25pt,draw=linkblue},map/.style={->,dashed,line width=.55pt,shorten >=4pt,shorten <=4pt}]
\foreach \z/\name in {0/{Common cut},7.3/{Aligned cut}}{
 \begin{scope}[xshift=\z cm]
 \node[font=\small\bfseries] at (2.7,.95) {\name};
 \foreach \y/\i in {0/0,-1.16/1,-2.32/2}{
   \node[left] at (-.05,\y) {$x^\i$};
   \draw[gray!75,line width=.4pt] (0,\y)--(5.5,\y);
 }
 \draw[->,thin] (0,-2.93)--(5.55,-2.93) node[midway,below] {time};
 \end{scope}
}
\foreach \y/\a/\j in {0/2.3/3,-1.16/3.45/1,-2.32/2.65/2}{
 \draw[stored] (\a,\y)--(5.15,\y);
 \fill[linkblue] (\a,\y) circle(1.7pt) node[above,black] {$\eta_{\j}(t)$};
 \fill[linkblue] (5.15,\y) circle(1.7pt) node[above,black] {$t$};
}
\draw[map] (5.15,0) to[out=-100,in=12] (3.45,-1.16);
\draw[map] (5.15,-1.16) to[out=-100,in=12] (2.65,-2.32);
\begin{scope}[xshift=7.3cm]
 \draw[stored] (.45,0)--(5.15,0);
 \fill[linkblue] (.45,0) circle(1.7pt) node[above,black] {$H(t)$};
 \fill[linkblue] (5.15,0) circle(1.7pt) node[above,black] {$t$};
 \fill[linkblue] (3.45,-1.16) circle(1.9pt) node[above left,black] {$F_1(t)$};
 \fill[linkblue] (1.55,-2.32) circle(1.9pt) node[above left,black] {$F_2(t)$};
 \draw[map] (5.15,0) to[out=-100,in=12] (3.45,-1.16);
 \draw[map] (3.45,-1.16) to[out=-100,in=12] (1.55,-2.32);
\end{scope}
\end{tikzpicture}
\caption{Common and aligned observation times for \(m=3\).}\label{fig:cuts}
\end{figure}

%% file: regularity.tex
\section{Strict drops and the signs at interval endpoints}\label{sec:regular}

We now assume \eqref{eq:coeff} and \eqref{eq:gate}.
A \emph{plateau} is an interval on which \(W(t)\) is constant and finite.
If \(A(t)>0\) at its right endpoint, then every cut between the two common endpoint cuts has the same variation and is nonzero, by Proposition~\ref{prop:move}.
We use this observation to examine the input of each row without advancing any time past the plateau.

\subsection{A pair of consecutive zeros}

For \(0\le l\le N\) consider the cuts
\begin{equation}\label{eq:partial}
 G_i(u)=u\quad(i\le l),\qquad G_i(u)=\eta_i(G_{i-1}(u))\quad(i>l),
 \qquad h(u)=\eta_m(G_N(u)).
\end{equation}
Write \(z_i(u)=x^i(G_i(u))\), \(v(u)=\delta x^0(h(u))\).
For \(i\ge l\) the equation in integral form is
\begin{equation}\label{eq:stieltjes}
 \dif z_i=\big[(a_i\circ G_i)z_i+(c_i\circ G_i)z_{i-1}
                   +(b_i\circ G_i)z_{i+1}\big]\dif G_i,\qquad z_{N+1}=v .
\end{equation}
For \(i>l\), if \(c_i(G_i(u))\ne0\), then
\(\eta_i(G_i(u))=G_i(u)=\eta_i(G_{i-1}(u))\), so \(G_i(u)=G_{i-1}(u)\).
This holds almost everywhere for \(\mathrm dG_i\), since \(G_i\) carries this measure to Lebesgue measure.
Thus the change of variable in \eqref{eq:stieltjes} requires no differentiability.
These measures are atomless and positive on open intervals. Gronwall estimates in either orientation follow by using \(\sum_i G_i\) as time, in which every \(\mathrm dG_i\) has density at most one.

Here is the local argument we will use repeatedly.
When a right neighbour is zero at the terminal time, its earlier signs must also be located in the ordered history.

\begin{lemma}\label{lem:pair}
Suppose the lists of \eqref{eq:partial} are nonzero and have the same finite variation for \(u\) in a left neighbourhood of \(w\), including \(w\).
Assume \(z_i(w)=z_{i+1}(w)=0\) for some \(l\le i<N\).
Let \(k\) be the last index of the consecutive zeros starting at \(i\), stopping at \(N\) if necessary.
This is impossible in either of the following situations.
\begin{enumerate}
\item \(k<N\).
\item \(k=N\) and \(v\) has one weak sign just to the left of \(w\), with nonzero values arbitrarily close to \(w\) there. If \(h(w)=w\) and \(x^0(w)=0\), assume also that \(x^0\) has a strict sign just to the left of \(w\).
\end{enumerate}
\end{lemma}

\begin{proof}
In both situations the input to \(z_k\) has a weak sign \(r_*\in\{1,-1\}\) with nonzero values in every sufficiently short left interval. In (1) this is the sign of \(z_{k+1}(w)\).
We first compare witnesses and then integrate backwards.

\step{1}{The cost between two fixed signs}
Let \(y=z_{k-1}\) and \(z=z_k\).
Choose a maximizing witness at \(w\), including the immediate exterior neighbours of these two current entries whenever they are nonzero. In particular include \(z_{k+1}(w)\) in (1) and the signed first value of the next copy in (2) when it is nonzero.
Let \(P,Q\) denote the consecutive witness signs enclosing \(y,z\), reading in the extended list of Definition~\ref{def:word}. They may come from a single sample in consecutive copies.
If the left neighbour of \(y\) is a predecessor current used with nonzero coefficient at nearby times, we can include it at \(w\) when nonzero. Indeed, if \(k-1=l>0\), such use arbitrarily close to \(w\) requires \(d_l(w)=0\), and the interval of component \(l\) is then a singleton at \(w\).

For all \(u<w\) sufficiently close to \(w\), the witness signs persist in their order. Between \(P\) and \(Q\) we can insert \(y(u),z(u)\) and then the sign \(r_*\), allowing the last sign to be \(Q\) itself.
In (1) this follows by continuity.
In (2), if \(h(w)<w\), the history of \(x^0\) at \(u\) contains \([h(u),h(w)]\).
This supplies a signed sample of sign \(r_*\) before all the old samples of this interval, which can be kept at or to the right of \(h(w)\).
If \(h(w)=w\), the first signed value at \(u\) has sign \(r_*\) by continuity or the extra sign assumption.
Any left current contributing to the predecessor term of \(y\) at \(u\) is either \(P\) or between \(P\) and \(y(u)\) in the same comparison. If it was zero at \(w\), it is an additional sample there.

The entire insertion may cost at most \({\bf1}_{P\ne Q}\) changes. If \(P=r_*\), all entries through the inserted sign must have weak sign \(r_*\).
If \(P=-r_*\), the signs through that sample can change only once, from \(P\) to \(r_*\).
These conclusions hold at every sufficiently close earlier cut.

\step{2}{Backward integration}
If \(P=r_*\), both \(y,z\) have weak sign \(r_*\).
Removing the diagonal in the equation for \(z\) and integrating back from \(z(w)=0\) gives \(r_*z(u)<0\), since the right input is nonzero on an open subinterval and \(b_k\ge\beta\).
This is impossible.

For \(P=-r_*\), change all signs if necessary so \(P=1,\ r_*=-1\).
A negative entry cannot precede a positive one in the insertion.
Where \(y>0\) its predecessor contribution is nonnegative. Where \(z<0\) its right input is nonpositive.
Writing \(Y=y_++z_-\), backward integration of the positive and negative parts in \eqref{eq:stieltjes} gives
\[
       Y(u)\le M\int_u^w Y(\xi)\,\mathrm d(G_{k-1}+G_k)(\xi).
\]
The chain rule for the parts applies in the common time used after \eqref{eq:stieltjes}.
Thus \(y\le0,\ z\ge0\). The equation for \(z\) now gives \(z(u)>0\) throughout a short left interval.
Hence \(y=0\) there and its predecessor contribution is nonnegative by Step~1.
The strictly positive right contribution to \(y\) contradicts \eqref{eq:stieltjes}.
\end{proof}

\subsection{From the aligned cuts to each delayed pair}

The input \(v\) in Lemma~\ref{lem:pair} can vanish on a whole interval.
For the full alignment \(l=0\) we can move to the start of such an interval. This gives the missing sign information for all the other alignments.

For the statement, let \(j(i)=i\) for \(i>0\), \(j(0)=m\), and put
\begin{equation}\label{eq:neighbors}
 I_i(t)=[\eta_{j(i)}(t),t],\quad
 U_i(s)=\delta_i x^{i+1}(\eta_{i+1}(s)),\quad
 L_i(t)=
 \begin{cases}x^{i-1}(t),&i>0,\\ \delta x^N(t),&i=0.\end{cases}
\end{equation}
Thus \(L_i(t)\) is the signed entry just before \(I_i(t)\).
At a zero with a nonzero input, to cross in the direction of the input means to have its sign just after the zero and the opposite sign just before, on the sides under consideration.

\begin{theorem}\label{thm:regular}
Assume \(A(t)>0\) and \([t-5R,t]\) is a plateau contained in the evolution interval.
Then the following assertions hold.
\begin{enumerate}
\item For every \(s\in[t-r,t]\) and \(0\le i\le N\), \((x^i(s),U_i(s))\ne(0,0)\).
\item On each nonsingleton \(I_i(t)\) the zeros of \(x^i\) are finite in number and cross in the direction of \(U_i\). At a zero of \(x^i\) at the left endpoint \(w\) of any \(I_i(t)\), including a singleton, \(L_i(t)U_i(w)<0\).
\end{enumerate}
\end{theorem}

\begin{proof}
\partpf{1}
We use three stages, beginning with row zero.

\step{1}{Zeros of \(x^0\) on the full alignment}
At any \(w\in[t-2R,t]\) use \(l=0\), hence \(G_i=F_i,\ h=H\).
Suppose \(x^0(w)=x^1(\eta_1(w))=0\).
If \(H(w)=w\), the list consists of singletons and is nonzero, so Lemma~\ref{lem:pair}(1) applies.
For \(H(w)<w\) the lemma applies unless \(x^0\circ H\) vanishes on a left interval at \(w\).
Indeed the finite variation of a slightly earlier aligned list excludes arbitrarily many sign alternations just to the left of \(H(w)\).

In the exceptional case \(x^0\) vanishes on a left interval ending at \(H(w)\).
On any such interval all \(z_i\) vanish, by applying \eqref{eq:stieltjes} successively with positive forward coefficients and measures of full support.
Let \(b\) be the left endpoint of the maximal terminal zero interval in \([H^2(w),H(w)]\).
Then \(b>H^2(w)\), since otherwise the aligned list at \(H(w)\) would be zero.
At \(b\) all \(z_i\) vanish, but \(x^0\circ H\) cannot vanish on a left interval ending at \(b\). If it did, the finite linear chain \eqref{eq:stieltjes} with zero input and terminal vector zero would be zero there by backward uniqueness.
This contradicts the choice of \(b\).
Since the aligned list at \(b\) is nonzero while all its current entries vanish, \(H(b)<b\).
Now Lemma~\ref{lem:pair} applies at \(b\), again using finite variation.
All these cuts are inside the plateau, since \(b>H^2(w)\ge t-4R\) and the component times are at most \(R\) earlier.

We conclude that \(x^0(w)=0\) implies \(U_0(w)\ne0\).
As \(c_0\) is absent, the integrating factor for \(a_0\) shows that \(x^0\) crosses in the direction of \(U_0(w)\), on the available sides.

\step{2}{Internal rows}
Fix \(s\in[t-r,t]\) and \(i<N\).
Use \(l=i\) in \eqref{eq:partial}. The consecutive entries \(z_i(s),z_{i+1}(s)\) are exactly \(x^i(s),U_i(s)\).
Here \(h(s)\in[t-2R,t]\), so the input \(v\) has a strict sign just to the left of \(s\), by Step~1 or continuity.
This also covers \(h(s)=s\).
Lemma~\ref{lem:pair} excludes the simultaneous zeros.

\step{3}{Closing row}
Suppose \(x^N(s)=x^0(w)=0\), \(w=\eta_m(s)\), and use common cuts.
By Step~1, \(\delta x^0\) has sign \(r_*\) just before \(w\) and sign \(-r_*\) just after \(w\) if \(w<s\).
If \(w=s\), the next signed value \(\delta U_0(s)\) has sign \(-r_*\).
In a maximizing witness at \(s\), include this following sign \(-r_*\) (a sample just after \(w\) when \(w<s\)).
At a slightly earlier \(u\) the inserted sign \(r_*\) now follows \(x^N(u)\) and precedes \(-r_*\).
The cost comparison of Lemma~\ref{lem:pair} requires the preceding witness sign to be \(r_*\) and \(x^N(u)\) to have weak sign \(r_*\).
Its predecessor contribution has that same weak sign whenever present, since in that case \(I_N(u)\) is a singleton.
But \(\delta x^0(\eta_m(u))\) has strict sign \(r_*\).
Backward integration from \(x^N(s)=0\) gives the opposite sign, a contradiction.

\partpf{2}
On a nonsingleton \(I_i(t)\) the predecessor term vanishes almost everywhere by \eqref{eq:gate} and strict increase of the clock, or by \(i=0\).
At a zero, (1) gives \(U_i\ne0\), so after removal of the diagonal the signal is strictly monotone nearby in the direction of \(U_i\).
Hence the zeros are isolated and finite on the compact interval.

Suppose the left endpoint \(w<t\) is a zero.
The preceding value \(L_i(t)\) is nonzero by (1) in the preceding row.
The sign immediately to the right of \(w\) is that of \(U_i(w)\).
At slightly earlier common cuts the opposite sign is inserted before it, since the same crossing holds just to the left of \(w\) by continuity of the positive delay there.
Thus \(L_i(t)\) must have the opposite sign to \(U_i(w)\), or the two extra changes contradict the plateau.

If \(w=t\), again both neighbours are nonzero by (1).
Were their signs equal, the predecessor contribution near \(t\) would have the common weak sign and the forward term the common strict sign.
For row zero only the latter is used.
Backward integration gives the opposite sign just before \(t\), adding two changes between the persisting neighbours. This too contradicts the plateau.
\end{proof}

In particular, at an adjacent zero with \(A(t)>0\) and \(W(t)<\infty\) we have \(W(t-5R)>W(t)\) if the indicated interval is available.
If \(H<\mathrm{id}\) or all clocks are the identity, \(x_t\ne0\) already implies \(A(t)>0\) after at least \(r\) of evolution, by Lemma~\ref{lem:noext}.

\subsection{Disappearance of the active history}

If the delays vanish simultaneously, a nonzero history may outlast its active part.
We prove a strict drop also at such a history.

\begin{corollary}\label{cor:extinction}
For arbitrary continuous strictly increasing clocks with \(0\le d_j\le r\), \(W\) satisfies \ref{v:drop} with \(D=6R\).
\end{corollary}

\begin{proof}
It remains to exclude \(x_t\ne0,\ A(t)=0\) and \(W(t-6R)=W(t)=p_0\).
Choose \(u\in[t-r,t)\) with \(x(u)\ne0\), and let \(b>u\) be the first time with \(A(b)=0\).
By Lemma~\ref{lem:noext} all clocks fix \(b\).
Use the full alignment, so \(G_i=F_i,\ h=H\) in \eqref{eq:stieltjes} and \(z(b)=0\).
At every \(s\in(u,b)\) the aligned list has variation \(p_0\) and \(A(s)>0\).
Theorem~\ref{thm:regular} applies at \(s\) since \(s-5R>t-6R\).

For \(s<b\) sufficiently close to \(b\), put
\[
 Z=\max_{s\le q\le b}|z(q)|,\qquad
 \epsilon=3M\max_i(b-F_i(s))<1/2 .
\]
If \(H(s)=s\), integration backwards on \([s,b]\) gives \(Z\le\epsilon Z\).
Then the aligned list at \(s\) is zero, a contradiction.
Thus \(H(s)<s\).

Suppose \(x^0(s)=0\). After changing all signs we have \(z_1(s)>0\) and \(x^0\) negative immediately to the left of \(s\).
For \(\delta=1\) this already contradicts \(W=p_0\).
For \(\delta=-1\), variation one implies \(z_i(s)\ge0\) for all \(i\) and \(x^0\le0\) on \([H(s),s]\).
Integrate \eqref{eq:stieltjes} forward, separating out the input known at \(s\). Write \(e_N\) for the last coordinate vector and set
\[
 d=z(s)+e_N\int_s^{H^{-1}(s)}
          (b_N\circ F_N)(q)\,\delta x^0(H(q))\,\mathrm dF_N(q).
\]
All partial sums of these known contributions lie componentwise between \(0\) and \(d\), and \(d\ne0\).
The other integrals are bounded by \(\epsilon Z\) in maximum norm.
Hence \(Z\le |d|+\epsilon Z\) and \(|d|=|d-z(b)|\le\epsilon Z\), a contradiction.

It follows that \(x^0\) has one strict sign \(\sigma\) just to the left of \(b\).
The same is true of \(x^0\circ H\).
Integrate backwards from \(b\) in the variables \((-1)^{m-i}\delta\sigma z_i\).
The off-diagonal coefficients are now nonnegative and the last input is strictly positive before \(b\).
All transformed coordinates are positive just to the left of \(b\). Indeed, removal of the diagonal and iteration of the integral equation give nonnegativity, then strict positivity propagates from the last row by full support of the measures.
Thus the \(m\) entries \(z_i(s)\) alternate strictly in sign.
This exceeds \(p_0\) for \(m\ge3\) and also for \(m=2,\ \delta=1\).
For \(m=2,\ \delta=-1\) it gives \(\sgn z_0(s)=-\sigma\), again impossible.
\end{proof}

The condition on the full circuit has a role even for strictly increasing individual clocks. A single common instant of zero lag can permit extinction.

\begin{example}\label{ex:extinction}
Let \(\delta=(-1)^m,\ b_i=2,\ c_i=0\). All components have the same delay
\[
 d(t)=
 \begin{cases}
  \min(1/2,-t),& t<0,\\
  \min(1/2,t/2),&t\ge0.
 \end{cases}
\]
The clocks are bi-Lipschitz and \(H(t)=t\) only at zero.
Use the distribution function of Fabius \cite[(1)]{Fab}, namely the distribution function \(F\) of \(S=\sum_{n\ge1}2^{-n}U_n\) for independent uniform random variables on \([0,1]\).
In law \(S=(U_1+S')/2\) for an independent copy \(S'\).
Conditioning first shows that \(F\) is continuous and then gives
\(F'(v)=2(F(2v)-F(2v-1))\) by integration over \(U_1\).
Also \(F(v)>0\) for \(v>0\), as is seen by bounding a finite initial sum and the remaining tail.
Set \(x^i(t)=(-1)^iF(-t)\) and \(a_i(t)=0\) for \(t\ge-1/2\).
For \(v>1/2\) put
\[
                  a_i(-v)=\frac{2F(v+1/2)-F'(v)}{F(v)} .
\]
These coefficients are continuous and bounded. Direct substitution gives a bounded entire solution of \eqref{eq:lin}. It has \(A(t)>0\) for \(t<0\) and \(A(0)=0\).
\end{example}

%% file: estimates.tex
\section{Finiteness and estimates for earlier segments}\label{sec:est}

A strict drop is useful only on solutions with finite count.
We prove finiteness for \eqref{eq:lin} under \eqref{eq:coeff} and \eqref{eq:gate} by factoring the aligned system on one interval at a time.
The same factorization yields a bound for earlier segments in terms of the final active norm. This second estimate will be used to construct sublevels for perturbed equations.

\subsection{Reduction to successive integrations}

Take \(l=0\) in \eqref{eq:partial}, so \(z_i=x^i\circ F_i\) and \(v=\delta x^0\circ H\).
The predecessor terms in \eqref{eq:stieltjes} obstruct direct iteration of the integrals. A lower triangular substitution removes them while preserving the first output and the last input.

\begin{lemma}\label{lem:LU}
On a compact interval \(I=[u,w]\) of length at most \(L\) where the aligned equations hold, there is a continuous invertible lower triangular change \(y=Tz\) such that
\begin{equation}\label{eq:chain}
 \mathrm d y_i=y_{i+1}\,\mathrm d\mu_i\quad(i<N),\qquad
 \mathrm d y_N=\delta(x^0\circ H)\,\mathrm d\mu_N,\qquad
 y_0=g x^0 .
\end{equation}
For a constant \(C\ge1\) depending only on \(m,M,\beta,r,L\),
\[
  \norm{T},\norm{T^{-1}}\le C,\qquad C^{-1}\le g\le C,\qquad
              C^{-1}\,\mathrm d F_i\le\mathrm d\mu_i\le C\,\mathrm d F_i .
\]
In particular the \(\mu_i\) have bounded total masses and no atoms.
\end{lemma}

\begin{proof}
Use \(q=\sum_{i=0}^N(F_i(s)-F_i(u))\) as time. Its range has length at most \(m(L+R)\).
Write \(\rho_i=\mathrm dF_i/\mathrm dq\), so \(0\le\rho_i\le1\).
With primes denoting derivatives in \(q\), the system is
\[
 z'=Az+e_N\rho_N(b_N\circ F_N)v ,
\]
where \(e_N\) is the last coordinate vector. The tridiagonal matrix \(A\) has bounded entries, nonnegative off-diagonals and \(A_{i,i+1}=\rho_i(b_i\circ F_i)\).
Let \(U'=AU,\ U(0)=I_m\).

We need uniform lower bounds for the leading principal minors of \(U\).
For each \(k\), differentiate the minors formed from the first \(k\) columns and arbitrary increasing \(k\)-tuples of rows. The diagonal coefficient of a minor is the sum of the selected diagonal entries of \(A\).
All other terms replace one row index by an adjacent one. A repeated row gives zero, and the remaining replacements preserve order, with nonnegative coefficients.
This linear system preserves nonnegativity, as one sees by adding \(kM\) to its diagonal via a scalar integrating factor and iterating the integral equation.
Initially the leading minor is one and all others are zero. Hence the leading minor is at least \(\ee^{-kMq}\).

Consequently Gaussian elimination gives \(U=LB\) with \(L\) unit lower triangular and \(B\) upper triangular, both absolutely continuous.
The factors and their inverses are uniformly bounded, since the entries of \(U\) are bounded by Gronwall's inequality and each pivot is a ratio of successive leading minors.
For \(w=L^{-1}z\) the new coefficient matrix is
\[
             B'B^{-1}=L^{-1}AL-L^{-1}L'.
\]
It is upper triangular by the left side. On the right \(L^{-1}L'\) is strictly lower triangular, and \(L^{-1}AL\) has no entries above the first superdiagonal and agrees with \(A\) on that superdiagonal.
Thus the new diagonal entries \(D_i\) are bounded and the only other entries are \(A_{i,i+1}\). Also \(L^{-1}e_N=e_N\) and \(w_0=z_0\).
Set \(g_i(q)=\exp(-\int_0^q D_i)\), \(y_i=g_iw_i\).
For \(i<N\) the measures in \eqref{eq:chain} are
\((g_i/g_{i+1})(b_i\circ F_i)\,\mathrm dF_i\), and the last is \(g_N(b_N\circ F_N)\,\mathrm dF_N\).
These formulas give all the bounds.
\end{proof}

\subsection{Zeros on a sequence of circuits}

The interval lengths of iterates of a clock need not be comparable.
Instead of comparing their derivatives, we follow a product of sample magnitudes. Only the total mass in each integration will enter.

\begin{theorem}\label{thm:finite}
Assume \eqref{eq:coeff} and \eqref{eq:gate}. Let \(x\) solve \eqref{eq:lin} on \(\R\) with
\(\sup_{s\le0}\ee^{\lambda s}|x(s)|<\infty\) for some \(\lambda\ge0\).
\begin{enumerate}
\item If for some \(\sigma\) with \(H^n(\sigma)\to-\infty\) we have
\begin{equation}\label{eq:samples}
               x^i(F_i(H^n(\sigma)))=0
             \quad(0\le i\le N,\ n\ge0),
\end{equation}
then \(x\equiv0\).
\item The variation \(W(t)\) is finite for every \(t\), including when \(H\) has fixed points.
\end{enumerate}
\end{theorem}

\begin{proof}
\partpf{1}
Let \(J_n=[H^{n+1}(\sigma),H^n(\sigma)]\).
These intervals have length at most \(R\) and cover \((-\infty,\sigma]\) by assumption.
Apply Lemma~\ref{lem:LU} separately on every \(J_n\), with common bounds.
All \(y_i\) vanish at both ends by \eqref{eq:samples}.
If \(x^0\) vanishes on every \(J_n\), then \eqref{eq:chain} and full support of the measures give \(y_i=0\) there for all \(i\).
Every aligned list at times \(\le\sigma\) is then zero. Proposition~\ref{prop:move} gives zero common lists, and \eqref{eq:growth} gives the assertion.

Suppose \(x^0\) is nonzero somewhere in \(J_n\).
On that interval let \(y_{N+1}=\delta x^0\circ H\).
If \(y_i\) has \(K\) nonzero samples of alternating signs, its increments from the left endpoint through the samples to the right endpoint have alternating signs.
Each increment is an integral of \(y_{i+1}\) against a positive atomless measure.
Thus \(y_{i+1}\) has \(K+1\) alternating samples, one in each open gap.
As \(H\) maps \(J_n\) increasingly onto \(J_{n+1}\), each full circuit adds \(m\) samples of \(x^0\) on the next interval.
In particular we can reach any prescribed number \(K\).

Fix \(K\) and now keep just \(K\) samples at each step.
For \(t_1<\cdots<t_K\) in \(J_n\) as above let \(t_0\) be its left endpoint.
In \((t_{j-1},t_j)\) there is a sample of \(y_{i+1}\) of the sign of \(y_i(t_j)\) and of magnitude at least
\[
              \frac{|y_i(t_j)|}{2\mu_i((t_{j-1},t_j))}.
\]
Indeed the increment has that sign and magnitude at least \(|y_i(t_j)|\).
If \(C_1\) bounds each total mass, the product of the \(K\) gap masses is at most \((C_1/K)^K\) by the arithmetic-geometric mean inequality.
Writing \(c>0\) for the common lower bound on \(g\), the product of the absolute values of \(K\) samples of \(x^0\) therefore increases from \(J_n\) to \(J_{n+1}\) by a factor at least
\begin{equation}\label{eq:amgm}
                    \left[c\left(\frac{K}{2C_1}\right)^m\right]^K .
\end{equation}
Choose \(K\) with \(c(K/(2C_1))^m>\ee^{\lambda R}\).
Iteration of \eqref{eq:amgm} contradicts the growth bound, since \(H^n(\sigma)\ge\sigma-nR\).

\partpf{2}
If a common list has infinite variation, the aligned list at the same time has infinite variation by Proposition~\ref{prop:move}.
Only its interval of \(x^0\) can have infinitely many changes.
On a compact interval this gives a strictly monotone sequence of alternating nonzero samples tending to some \(\sigma\). Indeed some point has unbounded variation in every neighbourhood, by a finite covering argument. One side then has both signs arbitrarily near the point.

Apply Lemma~\ref{lem:LU} on a neighbourhood of \(\sigma\).
Since \(y_0=g x^0\) with \(g>0\), integration between consecutive samples gives alternating samples tending to \(\sigma\) for \(y_1\), then for every \(y_i\) and finally for \(x^0\circ H\).
Consequently \(z(\sigma)=0\) and \(x^0\) has accumulating alternations at \(H(\sigma)\).
Repetition gives \eqref{eq:samples}.
Here \(H(t)<t\), since the aligned list at \(t\) has infinite variation.
Thus \(H(\sigma)<\sigma\) for \(\sigma\in[H(t),t]\) by strict increase.
If \(H^n(\sigma)\) has a finite limit \(b\), then \(H(b)=b\), all clocks fix \(b\) and \eqref{eq:samples} gives \(x(b)=0\).
Hence \(A(b)=0\) and \eqref{eq:growth} gives \(x^0=0\) on \([b,\infty)\), contradicting the alternations at \(\sigma>b\).
In the remaining case (1) gives the contradiction.
\end{proof}

In the single-delay setting \eqref{eq:samples} is the simultaneous vanishing condition of \cite[Theorem 3.9(i)]{BG}.
Theorem~\ref{thm:finite} needs no uniform modulus even for the individual clocks.
Its uniform coefficient bounds are stronger than the growth condition (H4) of \cite{BG} alone for a nonlinear equation.
The proof also works for the scalar equation \(\dot x=a x+\delta b(x\circ\eta_1)\) with the indicated coefficient bounds and \(\eta_1(t)<t\), by taking \(y_0\) from the scalar integrating factor and using just one integration per circuit.

\begin{remark}\label{rem:mass}
For \ref{v:mono}--\ref{v:drop} in the case \eqref{eq:gate}, the uniform lower bound on each \(b_i\) can be replaced by nonnegativity and \(\int_I b_i>0\) on every nondegenerate interval \(I\).
Indeed the strict sign arguments above require only that \((b_i\circ G_i)\,\mathrm dG_i\) give positive mass to every open interval. This follows by change of variables.
In Lemma~\ref{lem:LU} one then compares \(\mathrm d\mu_i\) with \((b_i\circ F_i)\,\mathrm dF_i\), retaining full support and the uniform upper bound on the masses used in \eqref{eq:amgm}.
In particular linear coefficients positive at every time may approach zero in the remote past.
\end{remark}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:graph}]
Suppose \eqref{eq:pattern} holds.
In the positive two-component case, on \(\{d_1>0,\ d_2=0\}\) combine \(c_1\) with \(b_1\) as in Proposition~\ref{prop:necessary}.
The resulting equation has the same clocks, satisfies \eqref{eq:gate} and still has the bounds \eqref{eq:coeff}, with \(2M\) in place of \(M\).
In every other case \eqref{eq:gate} holds directly.
Proposition~\ref{prop:move}, Theorem~\ref{thm:finite} and Corollary~\ref{cor:extinction} give \ref{v:mono}--\ref{v:drop} with \(V=W\), \(D=6R\).
Section~\ref{sec:neg} proved necessity in both classes.
\end{proof}

\subsection{Nonlinear signed feedback along a single solution}

For the original nonlinear rows it is useful to impose a sign condition only at zero self value, as in the signed systems of \cite[\S4, (4.1)--(4.2)]{MPS2}.
We include the sign of the link in the last variable. Thus, writing \(p\) for the predecessor and \(u\) for the self value, let
\[
       g_i(t,p,u,s)=f^i(t,p,u,\delta_i s),
\]
omitting \(p\) and taking it to be zero in row zero.
On an argument box containing zero in its interior, suppose \(g_i\) is measurable in time and Lipschitz in the three state variables separately with bounds \(C_i(t),M,M\), where \(0\le C_i\le M\).
Suppose \(g_i(t,0,0,0)=0\) and
\begin{equation}\label{eq:signed}
       s\,g_i(t,p,0,s)>0\qquad(s\ne0,\ ps\ge0).
\end{equation}
Then \(p\,g_i(t,p,0,0)\ge0\) by continuity.

\begin{proposition}\label{prop:signed}
Under these assumptions a solution staying in the box satisfies \eqref{eq:lin} with measurable coefficients \(|a_i|\le M,\ 0\le c_i\le C_i,\ 0<b_i\le M\).
In particular \(W\) satisfies \ref{v:mono}--\ref{v:drop} on such solutions when \(C_jd_j=0\) almost everywhere.
If the left side of \eqref{eq:signed} is at least \(\beta s^2\) on the indicated set, one may take \(b_i\ge\beta\), so Theorem~\ref{thm:robust} also applies under \eqref{eq:small}.
\end{proposition}

\begin{proof}
Fix a row and a time, suppressing these indices. Take \(a\) from the difference quotient in \(u\), with \(a=0\) at \(u=0\).
It remains to write \(g(p,0,s)=cp+bs\).
If \(s=0\), take \(b=M\) and divide by \(p\) for \(c\), taking \(c=0\) if \(p=0\). If \(p=0,\ s\ne0\), take \(c=0\) and divide by \(s\) for \(b\).
Otherwise write \(P'=|p|,\ S=|s|\) and \(G=\sgn(s)g(p,0,s)\).
For \(ps>0\) we have \(0<G\le MS+CP'\), and take
\[
                 b=\min(M,G/S),\qquad c=(G-bS)/P'.
\]
For \(ps<0\), comparison with \(g(0,0,s)\) and \(g(p,0,0)\), respectively, gives \(-CP'<G\le MS\).
In this case take
\[
                 b=\min(M,(G+CP')/S),\qquad c=(bS-G)/P'.
\]
These expressions are measurable and give the stated bounds, including \(b\ge\beta\) in the quantitative case since then \(G+CP'\ge\beta S\) for \(ps<0\).
Apply Remark~\ref{rem:mass} for the qualitative assertion.
\end{proof}

For monotone inputs we can dispense with the Lipschitz condition on the rows in this argument.
Suppose \(g_i\) is measurable, nondecreasing in \(p,s\), independent of \(p\) when \(C_i=0\), and
\[
    |g_i(t,p,u,s)|\le C_i(t)|p|+M(|u|+|s|),\qquad
                 s g_i(t,0,0,s)>0\quad(s\ne0).
\]
Then the qualitative assertion of Proposition~\ref{prop:signed} holds with \(2M,2C_i\) as bounds.
Indeed, again suppressing the indices, project \(g\) onto
\[
                 [-Cp_- - Ms_-,\ Cp_+ + Ms_+].
\]
Here \(p_+,p_-\) are the nonnegative positive and negative parts.
Monotonicity and the growth bound show that the error is at most \(M|u|\).
Each endpoint is \(cp+bs\) with \(0\le c\le C,\ 0\le b\le M\), using just the terms of one sign.
By interpolation the same holds for the projection.
For \(u\ne0\) increase \(b\), if necessary, to \(M|u|/(|u|+|s|)\), and absorb the error into \(au\), with \(|a|\le2M\).
At \(u=0\), use the formulas in the proof of Proposition~\ref{prop:signed} with \(2C\) in place of \(C\).
Indeed for \(ps<0\) we have \(-CP'\le G\le MS\), with \(G>0\) when \(C=0\), so \(G+2CP'>0\).
For \(ps\ge0,\ s\ne0\) the strict sign follows from monotonicity.
If \(g-\beta s\) is nondecreasing in \(s\), projection for this difference with bound \(M+\beta\) and subsequent addition of \(\beta s\) give \(b\ge\beta\) and \(c\le C\) directly.

\input{growth}

\subsection{An inverse estimate at bounded variation}

For constant delays and a one-way chain, Garab \cite[Lemma 2.4 and Proposition 2.5]{G20} obtains an estimate for a preceding segment by finding small values on subintervals and then producing large alternating values.
We use this method on the transformed chain \eqref{eq:chain}. The intervals now move with the clocks, and the norm controlling the estimate uses only the active part of the final history.

\begin{proposition}\label{prop:inverse}
Fix the uniform data of Theorem~\ref{thm:robust}, and assume \eqref{eq:lin}, \eqref{eq:coeff}, \eqref{eq:gate} with either \eqref{eq:gap} or identity clocks.
For each \(p\in\Pset\) there exist \(B_p,K_p<\infty\) such that
\begin{equation}\label{eq:inverse}
 W(u)\le p,\quad t-u\ge B_p
 \quad\Longrightarrow\quad
 \sup_{t-2r\le s\le t}|x(s)|+\Lip(x_t)\le K_p A(t)
\end{equation}
whenever \([u,t]\) is an interval of evolution.
\end{proposition}

\begin{proof}
It suffices to estimate the supremum, since \eqref{eq:lin} then bounds the Lipschitz constant.
We may require \(B_p\ge2r\). If \(A(t)=0\), Lemma~\ref{lem:noext} gives \(A=0\) throughout the preceding evolution interval.
For identity clocks we use backward Gronwall over \(2r\).
In the remaining case suppose the estimate fails.
Translate \(t\) to zero and rescale to obtain solutions \(x_n\) with starting times \(u_n\to-\infty\) such that
\[
 W_n(u_n)\le p,\qquad A_n(0)=1,\qquad
                 \sup_{[-2r,0]}|x_n|\longrightarrow\infty .
\]
We may continue each solution forward by \eqref{eq:lin}, which has a unique global continuation by the integral equation and the bounded coefficients.
All translated clocks and their inverses have a subsequence converging uniformly on compact intervals, by equicontinuity and bounded lags. The limits are mutually inverse homeomorphisms.
We use subscripts \(n\) on the maps in \eqref{eq:F} and no subscript for their limits.
Starting with a bounded interval in row zero, we will find bounded samples on earlier intervals. Between such samples, each large value will yield two large increments of opposite signs.

\step{1}{A bounded final interval}
Put
\[
 T_n=F_{N,n}^{-1}(0)+r,\qquad T=\lim T_n,\qquad
 s_{j,n}=H_n^j(T_n),\quad s_j=H^j(T).
\]
Then \(r\le T_n\le R+r\), and \(H_n(T_n)\ge\eta_{m,n}(0)\).
By \eqref{eq:growth}, \(x_n^0\) is uniformly bounded on \([s_{1,n},T_n]\).
For \(K=p+m+1\) we choose \(J\) large enough that
\[
                   s_J<-2r-KR-r,
\]
which is possible by \eqref{eq:gap}.
Use Lemma~\ref{lem:LU} once on \([s_{J,n},T_n]\). Its length is at most \(JR\), so all bounds are uniform.
Write \(y_{i,n}\) for the transformed coordinates. On the portion for which \(H_n(s)\ge s_{J,n}\), we can write the last row as
\begin{equation}\label{eq:lastmeasure}
 \mathrm d y_{N,n}=\delta(y_{0,n}\circ H_n)\,\mathrm d\widehat\mu_{N,n},
 \qquad
 \mathrm d\widehat\mu_{N,n}=\frac{\mathrm d\mu_{N,n}}{g_n\circ H_n}.
\end{equation}
All measures in use have uniformly bounded mass and their mass on every fixed interior interval of positive length is bounded below for large \(n\). This follows from Lemma~\ref{lem:LU} and strict increase of the limiting \(F_i\).

\step{2}{Bounded samples on earlier intervals}
For each \(i\) and every fixed open subinterval of \((s_J,T)\) there is a sample of \(y_{i,n}\) bounded in absolute value independently of large \(n\). The bound may depend on the subinterval.

It suffices to work on the open intervals \((s_{j+1},s_j)\) in order of increasing \(j\). For \(i=0,\ j=0\), Step~1 gives the assertion.
If it holds for \(y_{i,n}\), take bounded samples in the first and last thirds of a compact subinterval of positive length.
For \(i<N\), integration between the samples bounds the modulus of the integral of \(y_{i+1,n}\).
Either this continuous function has a zero between the samples, or its minimum modulus there is bounded by the integral bound divided by the mass on the middle third.
For \(i=N,\ j+1<J\) use \eqref{eq:lastmeasure}. Given an open subinterval of \((s_{j+2},s_{j+1})\), choose a compact interval of positive length in \((s_{j+1},s_j)\) mapped strictly inside it by \(H\). The same inclusion holds for \(H_n\) for large \(n\).
We obtain a bounded sample of \(y_{0,n}\) in the prescribed subinterval.
This proves the assertion by induction, since every open interval contains a subinterval away from the finitely many endpoints \(s_j\).

\step{3}{Alternating samples with diverging magnitudes}
Some component of \(x_n\) has samples tending to infinity in modulus in \([-2r,0]\), after passage to a subsequence.
Their aligned times lie in \([-2r,T_n-r]\), by \(F_{j,n}^{-1}\le F_{N,n}^{-1}\).
The inverse matrix bound gives an index \(i\) and samples of \(y_{i,n}\) diverging in modulus with times tending to a point \(v\in[-2r,T-r]\).

Suppose there are \(k\) ordered alternating samples of \(y_{i,n}\), all diverging in modulus and with times tending to the same interior point \(v\).
By Step~2 we can flank them on both sides by bounded samples, first in fixed small intervals to the left and right of \(v\).
The \(k+1\) increments between consecutive samples, including the flanks, alternate in sign and diverge in modulus.
Since the measures have bounded mass, each open gap contains a sample of the next integrand of the indicated sign with modulus tending to infinity.
For \(i=N\) the fixed sign \(\delta\) multiplies all signs and \(H_n\) preserves their order.
Taking the two flanking intervals successively closer to \(v\) and a diagonal subsequence, we obtain \(k+1\) such samples with times tending to \(v\) for row \(i+1\), or to \(H(v)\) for row zero.
Explicitly, for flanks within \(1/l\) of \(v\), choose \(n\) large enough that all new magnitudes exceed \(l\) and the old samples lie between the flanks.

We can repeat this at most \(K\) times as needed, since a change of limiting time goes back by at most \(R\) and we chose \(s_J\) with this margin.
After between \(p+1\) and \(p+m\) steps the row is zero and there are at least \(p+2\) alternating samples.
They give the same signs for \(x_n^0\).
With \(w_n\) the last of their times, all lie in \([H_n(w_n),w_n]\) for large \(n\), since their span tends to zero and \(w_n-H_n(w_n)\ge a\).
The aligned cut at \(w_n\) follows the common cut at \(u_n\). Its variation is at most \(p\) by Proposition~\ref{prop:move}, contradicting the \(p+2\) alternating samples.
\end{proof}

As a consequence, once \(W\) is finite a nonzero active solution cannot decay faster than every exponential.
Indeed \eqref{eq:inverse} gives \(\norm{x_{t-r}}\le K_p\norm{x_t}\) at all sufficiently late times.
The estimate will also ensure that late normalized histories lie in a fixed compact subset of \(\X\).

%% file: growth.tex
\subsection{A sharp condition on the iterates under a growth bound}\label{sub:growth}

We now return to the nonlinear one-way system of \cite{BG}, including the scalar case,
\begin{equation}\label{eq:bg}
 \dot x^i=f^i(t,x^i,x^{i+1})\quad(i<N),\qquad
 \dot x^N=f^N(t,x^N,x^0(\eta(t))) .
\end{equation}
Here \(\eta=\eta_m\) and \(W\) counts the interval \([\eta(t),t]\) of \(x^0\) followed by the other current components, if any.
We assume \textup{(H1)--(H3)} as in Section~\ref{sec:intro} and use classical solutions as in \cite[\S2.1]{BG}.
Condition \textup{(H4)} requires, on each bounded box, a constant \(C\) independent of time with
\begin{equation}\label{eq:sourcegrowth}
                    |f^i(t,u,v)|\le C(|u|+|v|).
\end{equation}
Bal\'azs and Garab \cite[Theorems 3.9 and 3.10]{BG} impose a common Lipschitz bound on all iterates of \(\eta\).
We determine exactly how fast a bound can grow if it is to guarantee their finiteness conclusion for every equation.

Let \(L_0=1\) and let \(1\le L_n<\infty\) be nondecreasing with \(L_{n+j}\le L_nL_j\).
Given any nondecreasing bounds \(B_n\ge1\) for \(\Lip(\eta^n)\), we may first take their submultiplicative minorant
\[
            L_n=\min\{B_{j_1}\cdots B_{j_k}:j_l\in\N,\ j_l\ge1,\ \textstyle\sum_l j_l=n\},\qquad n\ge1.
\]
The bounds on the iterates are equivalent by composition. Concatenating partitions gives submultiplicativity, and shortening a partition by one unit gives monotonicity.

\begin{theorem}\label{thm:growth}
Fix \(m=N+1\ge1\) and either sign \(\delta\).
\begin{enumerate}
\item If \(\sum_{n\ge1}L_n^{-1}=\infty\), then for every equation \eqref{eq:bg} satisfying \textup{(H1)--(H4)} and \(\Lip(\eta^n)\le L_n\) the following conclusions hold.
A backwards-bounded entire solution with \(x(\eta^n(\sigma))=0\) for all \(n\ge0\) at some \(\sigma\) is identically zero. Every backwards-bounded entire solution has \(W(t)<\infty\) for all \(t\). For a nonzero such solution each component has finitely many zeros on compact intervals.
\item If \(\sum_{n\ge1}L_n^{-1}<\infty\), there is such a system with smooth rows and a smooth clock satisfying
\[
 \begin{gathered}
 \Lip(\eta^{\pm n})\le L_n,\qquad
 0<\inf_t(t-\eta(t))\le\sup_t(t-\eta(t))<\infty,\\
 f^i(t,0,v)=\delta_i v,\qquad |f^i(t,u,v)|\le |v| .
 \end{gathered}
\]
It has a nonzero entire solution bounded by one, with \(x(\eta^n(0))=0\) for all \(n\ge0\) and infinitely many sign changes of \(x^0\) on \([\eta(0),0]\).
With \eqref{eq:sourcegrowth} in place of the last bound, one can also require this orbit to lie on a backwards-bounded pullback attractor.
\end{enumerate}
\end{theorem}

For example, if \(L_n=(1+\epsilon n)^p\) with \(\epsilon>0\) and \(p\ge0\), the series diverges exactly for \(p\le1\).
In particular the one-step speed bounds in part~\textup{(2)} can be arbitrarily close to one.

\begin{proof}
\partpf{1}
The argument uses a weighted maximum over the earlier samples. Its successive levels play a role similar to the levels of the derivative maximum in Bang's proof of quasianalyticity, see \cite[\S2, Lemma 2.1 and Corollary 2.3]{NSV}.
Here the differentiation is with respect to different increasing functions in each row.

We give the estimate for several clocks. Let the entire solution be backwards bounded. Suppose \eqref{eq:samples} holds with \(H^n(\sigma)\to-\infty\), and on the past of \(\sigma\) we have
\begin{equation}\label{eq:multi-growth}
 |\dot x^i|\le C\big(|x^i|+|x^{i+1}\circ\eta_{i+1}|
                         +\mathbf 1_{\{d_i=0\}}|x^{i-1}|\big),
\end{equation}
omitting the predecessor for \(i=0\).
On \(J=[H(\sigma),\sigma]\) put
\[
     G_{i,n}=F_i\circ H^n,\qquad z_{i,n}=x^i\circ G_{i,n},\qquad
     Z=\max_{i,n\ge0}\ee^{-n}|z_{i,n}| ,
\]
where \(0\le i\le N\) and \(n\ge0\).
The maximum is continuous by uniform decay of the weighted tail. Both endpoint values are zero.
The variation measure of \(\ee^{-n}z_{i,n}\) is bounded by
\[
                  C(2+\ee) Z\,\mathrm dG_{i,n}.
\]
Indeed when the predecessor contributes we have \(G_{i-1,n}=G_{i,n}\) there, and only the last row uses a term with index \(n+1\).

Suppose \(Z\) attains a positive value.
For every sufficiently large integer \(k\), take the interval \(J_k\) from the first attainment of \(\ee^{-k}\) to the first attainment of \(\ee^{1-k}\), reading from the left endpoint of \(J\).
Their interiors are disjoint.
At the higher end choose an attaining pair \(i,n\).
By boundedness in the past we have \(n\le k+c\) with a fixed integer \(c\ge0\).
Taking the increment of this weighted coordinate gives
\begin{equation}\label{eq:levels}
      \int_{J_k}\mathrm dG_{i,n}\ge (1-\ee^{-1})/(C(2+\ee)).
\end{equation}
If \(\mathrm dG_{i,n}\le L_n\mu\) on \(J\) for a fixed finite atomless measure \(\mu\), summation gives a contradiction since \(\sum_k1/L_{k+c}=\infty\).
Thus all the aligned coordinates vanish on \(J\) and every preceding circuit.
They cover the past up to their respective \(F_i(\sigma)\).
In the one-way system \(F_i=\mathrm{id}\), \(H=\eta\), and ordinary length serves as \(\mu\).
Here the iterates tend to \(-\infty\) by strict retardation and continuity.
All components consequently vanish up to \(\sigma\), hence everywhere by \eqref{eq:sourcegrowth} and Gronwall's inequality.

In fact every component of a nonzero solution has only finitely many distinct zeros on each compact interval.
We need only propagation of accumulating zeros, a variant of the propagation of alternating signs in \cite[Lemma 3.7]{BG}.
If a component has distinct zeros converging monotonically to \(\sigma\), its input must also have zeros accumulating at \(\sigma\) on the same side.
Otherwise the input has constant strict sign there, so by \textup{(H2)} all the component zeros there are simple crossings in the same direction, which is impossible.
Across the last row these input zeros are zeros of \(x^0\) accumulating at \(\eta(\sigma)\) by strict increase.
Starting at an accumulation for \(x^0\) and repeating around the circuit now gives the sampled vector zeros, a contradiction.

For several clocks, the conclusions on sampled zeros and finite variation apply under \eqref{eq:multi-growth} whenever the local linear representation of \eqref{eq:lin}, \eqref{eq:coeff}, \eqref{eq:gate} holds with bounds on compact time intervals.
Indeed one then uses Proposition~\ref{prop:move} from the aligned cut at \(\sigma\) and the local argument of Theorem~\ref{thm:finite}(2), including the case of a finite limiting iterate.
It suffices to have the measure condition for each \(\sigma\) with \(H^n(\sigma)\to-\infty\).
Another sufficient condition is uniform integrability of the densities of all \(\mathrm dG_{i,n}\) relative to a finite measure on \(J\).
This too contradicts \eqref{eq:levels}, since the measures of the pairwise disjoint interiors tend to zero and the \(\mathrm dG_{i,n}\) have no atoms.

\partpf{2}
We first transfer functions on a reference interval to successive delay intervals. We then construct smooth rows realizing the prescribed orbit and add dissipation outside a box.
The construction of the reference functions occupies the next subsection.

\step{1}{From reference functions to physical time}
Write \(a_n=1/L_n\). We use functions \(X_k,T_k,P_k^*\) on \([-1,0]\), \(k\ge0\), with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The \(X_k\) are smooth, bounded by one, vanish at both endpoints and change sign infinitely often near zero.
We have \(X_k'=T_k X_{k+1}\), with \(T_k\) smooth and equal to one on a neighbourhood of the zero set of \(X_k\).
\item The \(P_k^*\) are nonnegative and smooth, with uniformly bounded integrals, and \(P_k^*\ge |T_k|\) wherever \(|T_k|>1\).
For each \(n\ge0\) the function
\begin{equation}\label{eq:smoothsum}
       W_n^*(s)=\sum_{j\ge0}a_{|n-j|}
                      \sum_{i=0}^N P_{jm+i}^*(s)
\end{equation}
is continuous, smooth in the interior, zero at the endpoints and identically zero near every interior zero of any \(X_k\).
\end{enumerate}
Lemma~\ref{lem:array} below proves their existence.

Choose \(g(v)=1+\int_0^v h(w)\dif w\), where \(h\) is smooth, takes values in \([0,1]\), is zero below \(1/2\) and one above \(1\).
Then \(\max(1,v)\le g(v)\le1+v\) for \(v\ge0\), and \(vg'(v)\le g(v)\).
Use \(D_n=g(W_n^*)\) as a density of physical time.
It is smooth and identically one near both endpoints.
Since \(\sum a_j<\infty\), the numbers \(l_n=\int_{-1}^0 D_n\) lie in \([1,C_m]\) for some finite \(C_m\).
Submultiplicativity and monotonicity give
\(a_b a_{|n-j|}\le a_{|n+b-j|}\le L_b a_{|n-j|}\).
Since \(g\) is nondecreasing and \(g(v)/v\) is nonincreasing on \(v>0\), we have
\begin{equation}\label{eq:time-ratio}
                         a_b\le D_{n+b}/D_n\le L_b .
\end{equation}

Place consecutive intervals of lengths \(l_n\) backwards from zero, starting with \(n=0\).
Let \(t_n:[-1,0]\to\R\) parametrize interval \(n\) increasingly by \(t_n'=D_n\).
Set
\[
       \eta(t_n(s))=t_{n+1}(s),\qquad
       x^i(t_n(s))=\delta^n X_{nm+i}(s).
\]
The lag is at least one, by integrating \(D_n\) on \([-1,s]\) and \(D_{n+1}\) on \([s,0]\), and at most \(2C_m\).
Continue \(\eta(t)=t-l_0\) for \(t\ge0\).
The clock is smooth across the joins since the densities are one near the endpoints.
The derivative of \(\eta^b\) on interval \(n\) is \(D_{n+b}/D_n\).
Starting at positive time one first takes translations, then at most \(b\) steps from interval zero.
Hence \eqref{eq:time-ratio} gives both Lipschitz bounds in the theorem.

\step{2}{The row functions}
On interval \(n\), put \(k=nm+i\) and \(d_i^*(t_n(s))=T_k(s)/D_n(s)\).
By \eqref{eq:smoothsum}, \(|d_i^*|\le1\).
Moreover \(d_i^*=1\) on a neighbourhood of the zero set of \(x^i\) in the interval.
Choose a smooth even function \(\psi_k:\R\to[0,1]\), zero near zero and one at all \(x^i(t)\) with \(d_i^*(t)\ne1\).
This is possible since the closure of these times is compact and disjoint from the zero set.
Set
\begin{equation}\label{eq:growthrow}
           f^i(t,u,v)=\delta_i v\big[1+(d_i^*(t)-1)\psi_k(u)\big].
\end{equation}
These functions equal \(\delta_i v\) near the joins.
For the last input the signs agree since \(\delta\delta^{n+1}=\delta^n\).
The differential equations follow from \(X_k'=T_kX_{k+1}\), including at the joins where the derivatives are zero.
The block endpoints include every \(\eta^n(0)\).

For positive time replace the bracket in \eqref{eq:growthrow} by \(1-\chi(t)\psi(u)\) with smooth cutoffs in \([0,1]\), \(\chi=0\) near zero, \(\chi=1\) for \(t\ge1/4\), \(\psi=0\) near zero and \(\psi=1\) for \(|u|\ge1\).
The method of steps gives the forward solution.
Starting with current values zero and past bounded by one, \(|f^i|\le |v|\) gives \(|x(t)|\le\ee^t-1\) up to \(1/4\), by Gronwall's inequality for the running supremum.
After that time the velocities vanish at and beyond the faces \(|x^i|=1\), giving the asserted bound.

\step{3}{A pullback attractor}
To impose dissipation replace \(f^i\) by
\(\zeta(u)f^i-(1-\zeta(u))u\), with a smooth cutoff \(\zeta\in[0,1]\) equal to one for \(|u|\le1\) and zero for \(|u|\ge2\).
This preserves the solution and all the source conditions \textup{(H1)--(H4)}.
Each component now has velocity \(-x^i\) for \(|x^i|\ge2\).
Hence the closed history ball of radius two is forward invariant and absorbs every bounded set in a time uniform in the start, allowing \(r\) units for the initial past to pass.
This holds on the full history space or the reduced space of \cite[(2.1)]{BG}.
At each terminal time take the intersection of the closures of the images of this ball from all earlier starting times.
These sets are nested and compact once the elapsed time exceeds \(r\), by the uniform derivative bound on the ball.
The intersection attracts every bounded set as the starting time tends to \(-\infty\), by absorption and nested compactness.
The solution maps are continuous by the integral equation and local derivative bounds.
They map these intersections onto one another, by factoring at the intermediate time and using continuity on nested compact sets.
Thus the intersections form a backwards-bounded pullback attractor.
It contains the constructed orbit, whose count at zero is infinite.
\end{proof}

\input{array}

%% file: array.tex
\subsection{Smooth functions for the convergent series}

The difficulty in applying \eqref{eq:growthrow} is to arrange \(X_k'=X_{k+1}\) near every zero of \(X_k\), while keeping the time needed for the rest of each transition uniformly bounded.
Near zero in the reference interval we use successive derivatives of a single flat function.
Farther from zero we prescribe the amplitudes separately, so that each large change of \(X_k\) occurs while \(|X_{k+1}|\) is large.
We give the construction, including the matching between these two regions.

\begin{lemma}\label{lem:array}
For every \(m\ge1\) and every sequence \(L_n\) as in Theorem~\ref{thm:growth}\textup{(2)}, there exist \(X_k,T_k,P_k^*\) satisfying \textup{(i)} and \textup{(ii)} in Step~1 of its proof.
\end{lemma}

\begin{proof}
It suffices to work on \([-1/2,0]\).
We reflect by \(X_k(-1-s)=(-1)^k X_k(s)\), with even reflection for \(T_k,P_k^*\).
The first two steps concern the flat function and the positions of its zeros.
We then specify all transitions, estimate the quotients \(X_k'/X_{k+1}\) and verify \eqref{eq:smoothsum}.
Constants in the proof may depend on \(m\) and the sequence \(L_n\).

\step{1}{A change of variable near the endpoint}
Since \(a_n=L_n^{-1}\) is nonincreasing and summable, the sum
\(\sum_{p\ge0} 2^p a_{\lfloor 2^p/m\rfloor}\) is finite, by condensation.
Choose \(b_p>0\) of sum one with
\[
                  2^p a_{\lfloor 2^p/m\rfloor}=o(b_p).
\]
Indeed one can multiply the summands by positive integers tending to infinity sufficiently slowly and normalize. For instance, increase the multiplier by one each time the remaining sum first drops below a new threshold \(2^{-j}\).
For \(u>0\) put
\begin{equation}\label{eq:density}
 s(u)=-\frac18\sum_{p\ge0}\frac{b_p2^p}{2^p+u},\qquad
 \mu(u)=s'(u)=\frac18\sum_{p\ge0}\frac{b_p2^p}{(2^p+u)^2},
 \qquad B=1/\mu .
\end{equation}
Then \(s\) increases from \(-1/8\) to \(0\), and
\begin{equation}\label{eq:densitylower}
       \mu(u)\ge c(1+u)^{-2},\qquad
       a_{\lfloor\ell/m\rfloor}=o(\mu(\ell)) .
\end{equation}
For the latter bound use just the term with \(2^p\le\ell<2^{p+1}\).
Also \(\mu(u)\) and \(\mu(v)\) are comparable for \(u/2\le v\le2u\).
On the complex disk \(|v-u|\le u/4\) the series for \(\mu(v)\) converges locally normally, and the real part of each summand is bounded below by a fixed positive multiple of its value at \(u\).
Thus \(B\) is holomorphic there with \(|B(v)|\le C(1+u)^2\) and \(|B'(v)/B(v)|\le C/u\), the latter by termwise differentiation.
For \(L_n=(1+\epsilon n)^3\), the simpler \(s(u)=-1/(8u)\), \(u\ge1/2\), also has all these estimates and suffices below.

\step{2}{Derivative zeros}
Define \(F(s(u))=\ee^{-u^4}\sin(\pi u)\), \(F(0)=0\).
By differentiation in \(s\), write
\[
 F^{(k)}(s(u))=(-4u^3 B(u))^k\ee^{-u^4} Q_k(u),\qquad
 Q_k(u)=\Im\big(\ee^{\ii\pi u}P_k(u)\big),
\]
where \(P_0=1\) and
\[
 P_{k+1}=\left(1-\frac{\ii\pi}{4u^3}-
                 \frac{k}{4u^3}\left(\frac3u+\frac{B'}B\right)\right)P_k
                       -\frac{P_k'}{4u^3}.
\]
For large real \(u\) and \(0\le k\le u/10\),
\begin{equation}\label{eq:derivativecontrol}
 |P_k(u)-1|+|P_k'(u)|\le Ck/u^3,\qquad
                   |F^{(k)}(s(u))|\le\ee^{-u^4/2}.
\end{equation}
Indeed, use disks about \(u\) of radii \(k-j+1\) for \(P_j\), \(0\le j\le k\).
By Cauchy's estimate the supremum of \(P_{j+1}-P_j\) in modulus on the next disk is at most \(C/u^3\) times that of \(P_j\) on the current disk.
Summing the resulting geometric bound gives \(Ck/u^3\) for \(P_k-1\) on the unit disk, hence also for the derivative at its centre.
The second estimate follows from \(B(u)\le C(1+u)^2\).
In particular \(F\) is smooth and flat at zero.

The phase \(\pi u+\arg P_k(u)\), with argument close to zero, differs from \(\pi u\) by \(O(u^{-2})\) and has derivative \(\pi+O(u^{-2})\).
Thus for large integers \(j\ge10(k+2)+1\) there is a unique zero \(\alpha_{k,j}\) of \(Q_k\) within \(1/16\) of \(j\), with no other zeros between successive such intervals.
The sign of \(F^{(k+1)}\) at \(s(\alpha_{k,j})\) is \((-1)^{k+j}\).
This is also its sign just before \(s(\alpha_{k+1,j})\), whence
\begin{equation}\label{eq:tailzeros}
       \alpha_{k,j}<\alpha_{k+1,j}<\alpha_{k,j+1},\qquad
       s(\alpha_{k+1,j})-s(\alpha_{k,j})\ge c j^{-5}.
\end{equation}
Indeed, at \(u=\alpha_{k,j}\),
\(
 |Q_{k+1}(u)|=|Q_k'(u)|/(4u^3)\ge c/u^3
\)
by differentiation in \(s\).
Now use the uniform upper bound for \(|Q_{k+1}'|\) and \eqref{eq:densitylower}.

\step{3}{The order of the transitions}
Take \(I_k=I_*+20k\), where \(I_*\) is a sufficiently large integer.
In row \(k\) the first interval of constant sign to the right of \(-1/2\) has label \(\lceil k/2\rceil\).
Every subsequent zero begins an interval with the next label \(\ell\).
The sign is \((-1)^\ell\), and until label \(I_k\) we prescribe the plateau height in modulus
\[
                          A_{k,\ell}=\exp(-(\ell-k/2)^2).
\]
At label \(I_k\) we join \(F^{(k)}\) permanently, with its zeros labelled by \(\ell=j+k\) as in \eqref{eq:tailzeros}.
The following positions ensure the required order in adjacent rows.

For \(\ell\ge1\) put
\[
 h_\ell=\min\{k\ge0:\ell\le I_k\},\qquad j_\ell=\ell-h_\ell,\qquad
 \theta_\ell=
 \begin{cases}2/3,&\ell=I_{h_\ell},\\1/3,&\text{otherwise}.\end{cases}
\]
Let \(J_\ell\) be the image under \(s\) of the closed interval of radius \(1/16\) about \(j_\ell-\theta_\ell\).
These intervals increase strictly with disjoint closures and have lengths comparable to \(\mu(\ell)\).
In fact \(j_{\ell+1}=j_\ell+1\) except at \(\ell=I_{h_\ell}\), where \(j_{\ell+1}=j_\ell\) and the two shifts are \(2/3,1/3\) in that order.
They lie to the right of \(-1/4\) and avoid all derivative zeros used in \eqref{eq:tailzeros}.

The transitions to label \(\ell\) up to and including the join are exactly those with
\begin{equation}\label{eq:indices}
                \lceil k/2\rceil<\ell\le I_k
         \qquad\Longleftrightarrow\qquad
                  h_\ell\le k\le2\ell-2 .
\end{equation}
Each involves a descent in modulus, a short constant segment, possibly modified in Step~4, and a crossing.
Within the first third of \(J_\ell\) choose disjoint closed intervals for the descents in increasing order of \(k\), of lengths
\[
                       w_{k,\ell}=\frac{|J_\ell|}{20(2\ell-k)^2}.
\]
There is room even with gaps of the same lengths since \(\sum_{j\ge2}j^{-2}<1\).
For the crossings use two rules.
\begin{itemize}
\item If \(k\ge1\) and \(I_{k-1}<\ell\le I_k\), or if \(k=0,\ell=I_0\), use
\[
          z_{k,\ell}=s(\alpha_{k,\ell-k}),\qquad w=d_\ell=\ell^{-8}.
\]
We call these the prescribed zeros. They have \(k=h_\ell\).
\item For all other crossings in \eqref{eq:indices}, choose disjoint closed intervals of lengths \(w=w_{k,\ell}\) within the last third of \(J_\ell\) in \emph{decreasing} order of \(k\). Let \(z_{k,\ell}\) be the midpoint.
\end{itemize}
Every crossing is centred at \(z=z_{k,\ell}\) and uses at most \([z-w/4,z+w/4]\).
A prescribed zero lies after \(J_\ell\) and, if \(\ell<I_k\), before \(J_{\ell+1}\).
All margins here exceed \(d_\ell\) for large \(I_*\) by \eqref{eq:densitylower} and \eqref{eq:tailzeros}.
The repeated integer at \(\ell=I_k\) places \emph{both} \(J_\ell,J_{\ell+1}\) before \(z_{k,\ell}\).

\step{4}{The functions \(X_k\)}
All smooth changes between constants below use a fixed smooth increasing step rescaled to the indicated interval, constant on neighbourhoods of its ends.
For even \(k\) start with the signed plateau of modulus one at \(-1/2\).
For odd \(k\) rise in signed coordinates from zero with slope one near \(-1/2\) to the first height \(\ee^{-1/4}\) within distance \(1/32\), using the same smooth profile for all such \(k\).
For example use a convex interpolation from the linear function to the constant on the second half of that distance.
Here and below a signed coordinate on the interval with label \(\ell\) means \((-1)^\ell X_k\).

On the middle half of each descent interval decrease the modulus from \(A_{k,\ell-1}\) to
\[
         S_{k,\ell}=
         \begin{cases}
           \ee^{-4\ell^2},&\ell<I_k,\\
           \ee^{-9\ell^2},&\ell=I_k .
         \end{cases}
\]
Continue by constants between all the specified changes.
For a crossing with \(\ell<I_k\) write \(S=S_{k,\ell}\), \(A=A_{k,\ell}\), \(B_1=A_{k+1,\ell}\).
We connect \(-S\) to \(A\) in the coordinate \((-1)^\ell X_k\) with slope \(B_1\) near \(z=z_{k,\ell}\).
Put
\[
                      e=\min\{w/64,S/(8B_1)\}.
\]
On \(|s-z|\le w/8\) take the odd function of \(s-z\) whose derivative is a smooth even cutoff times \(B_1\), equal to \(B_1\) on \(|s-z|\le e\) and zero for \(|s-z|\ge 2e\).
The resulting constants have moduli \(H_1\) with \(eB_1\le H_1\le2eB_1\le S/4\).
On \([z-w/4,z-w/8]\) and \([z+w/8,z+w/4]\) use steps from \(-S\) to \(-H_1\) and from \(H_1\) to \(A\), respectively.
In particular, since \(S\le A\le B_1\), throughout this crossing
\begin{equation}\label{eq:lowercross}
                     |X_k(s)|\ge c w S\min(1,|s-z|).
\end{equation}

For \(\ell=I_k\) change from \((-1)^{\ell-1}S_{k,\ell}\) to \(F^{(k)}(s)\) by smooth convex interpolation on \([z-d_\ell/4,z-d_\ell/8]\).
Use \(F^{(k)}\) exactly thereafter.
The two values in the interpolation have the same sign.

Finally, before each prescribed zero with \(k\ge1\), put
\[
                   y_{k,\ell}=s(\alpha_{k-1,\ell-k}) .
\]
This is a zero of the preceding row after its join or at the join itself, since \(\ell-1\ge I_{k-1}\).
On \(|s-y_{k,\ell}|\le d_\ell/16\) replace the constant \((-1)^{\ell-1}S_{k,\ell}\) by a smooth convex combination with \(F^{(k)}(s)\), using \(F^{(k)}\) alone within distance \(d_\ell/32\).
Here the cutoff has derivative bounded by \(C/d_\ell\).
This interval lies after \(J_\ell\) and before the entire crossing by \eqref{eq:tailzeros}.
The signs agree, and by \eqref{eq:derivativecontrol} the modulus can only diminish.
This modification ensures \(X_{k-1}'=X_k\) near \(y_{k,\ell}\).
We now have smooth functions \(X_k\), of modulus at most one, with the asserted oscillations and no further zeros in the interior.

\step{5}{Estimates before the join}
Write \(Y=X_{k+1}\). We first verify its values wherever \(X_k\) changes before reaching \(F^{(k)}\).
In the following table, the last line includes the interpolation to \(F^{(k)}\) on the left of \(z_{k,I_k}\) but excludes the already exact part.
\[
\begin{array}{ll}
 \text{location in row }k & |Y|\\ \hline
 \text{initial rise, odd }k & 1\\
 \text{descent},\ k\le2\ell-3 & A_{k+1,\ell-1}\\
 \text{descent},\ k=2\ell-2 & A_{k+1,\ell}\\
 \text{crossing or modification at }y_{k,\ell},\ \ell<I_k & A_{k+1,\ell}\\
 \text{modification or interpolation},\ \ell=I_k & S_{k+1,\ell+1}
\end{array}
\]
Indeed, during a descent the next row has yet to descend, unless its initial label is already \(\ell\).
At a nonfinal crossing it has crossed first by the reverse order within \(J_\ell\), or it began at \(\ell\).
For a prescribed nonfinal zero and its modification, row \(k+1\) has crossed in \(J_\ell\) and cannot descend again until \(J_{\ell+1}\).
At the final label \(\ell=I_k\) we have \(j_\ell=j_{\ell+1}=\ell-k\).
By \eqref{eq:tailzeros}, with \(<\) denoting strict left-to-right order,
\[
       J_\ell<J_{\ell+1}<z_{k,\ell}=y_{k+1,\ell+1}<z_{k+1,\ell+1}.
\]
Row \(k+1\) crosses in \(J_\ell\) and descends in \(J_{\ell+1}\).
Its modification about \(z_{k,\ell}\) has radius \(d_{\ell+1}/16<d_\ell/8\), so it starts after the interpolation in row \(k\).
Thus \(|Y|=S_{k+1,\ell+1}\) during this interpolation and, for \(k\ge1\), during the earlier modification at \(y_{k,\ell}\).
Figure~\ref{fig:join} shows where the interpolation falls on this plateau.
\input{join-figure}

On the initial rise the quotient \(T_k=X_k'/Y\) is bounded and equals one near the centre.
On a descent or either outer step of a nonfinal crossing we have
\begin{equation}\label{eq:transitionbound}
              |T_k|\le C w^{-1}\exp(-(\ell-k/2)),
\end{equation}
using the length \(w_{k,\ell}\) on descents.
Indeed the ratios \(A_{k,\ell-1}/A_{k+1,\ell-1}\) and \(A_{k,\ell}/A_{k+1,\ell}\) are \(\exp(-(\ell-k/2)+5/4)\) and \(\exp(-(\ell-k/2)+1/4)\), respectively.
The exceptional descent has \(\ell-k/2=1\) and bounded ratio.
In the middle of the crossing \(|T_k|\le1\), with equality \(T_k=1\) near the zero since \(Y=(-1)^\ell B_1\).
For a prescribed nonfinal zero \(w=\ell^{-8}\) and \(k\le\ell/20\), so even \eqref{eq:transitionbound} is at most one for large \(I_*\).

On the modification at \(y_{k,\ell}\) and on the final interpolation the derivative has modulus at most
\[
                 C d_\ell^{-1}(S_{k,\ell}+\ee^{-c\ell^4})
\]
by \eqref{eq:derivativecontrol}, since \(u\) is comparable to \(\ell\).
For \(\ell<I_k\), divide by \(A_{k+1,\ell}\ge\ee^{-\ell^2}\).
For \(\ell=I_k\), divide by \(\ee^{-4(\ell+1)^2}\), using \(S_{k,\ell}=\ee^{-9\ell^2}\).
Both bounds are at most one for large \(I_*\).

\step{6}{The overlap of successive joins}
From \(z_{k,I_k}-d_{I_k}/8\) until \(z_{k+1,I_{k+1}}\) we must compare \(F^{(k+1)}\) with \(Y\).
By \eqref{eq:tailzeros}, the zeros of \(F^{(k+1)}\) in this interval are precisely the prescribed zeros \(z_{k+1,\ell}\), \(I_k<\ell\le I_{k+1}\), of \(Y\).
The zeros of \(F^{(k)}\) are precisely \(y_{k+1,\ell}\) for these same labels.
In particular \(Y=F^{(k+1)}\) near each zero of \(X_k\).

During each modification of \(Y\) or its interpolation to \(F^{(k+1)}\), we have \(|Y|\ge |F^{(k+1)}|\) by the convex interpolation of values of the same sign and \eqref{eq:derivativecontrol}.
At a nonfinal crossing of \(Y\), \eqref{eq:lowercross} applies with \(w=\ell^{-8}\).
Also \(|F^{(k+1)}(s)|\le \ee^{-c\ell^4}|s-z_{k+1,\ell}|\) there by \eqref{eq:derivativecontrol} for \(k+2\).
Throughout the remaining plateaux and descents \(|Y|\ge\ee^{-9\ell^2}\) with \(\ell\) the next crossing label, and \(u\) is comparable to \(\ell\).
Thus \(|F^{(k+1)}|\le|Y|\) throughout the overlap.
Beyond it \(Y=F^{(k+1)}\).
These bounds hold with a single choice of \(I_*\), since all applications of \eqref{eq:derivativecontrol} and \eqref{eq:tailzeros} here have \(k+2\le u/10\) with room to spare.

The quotient extends smoothly wherever \(Y\) has a simple zero, by division of the two smooth functions by the corresponding linear factor.
On constant portions of \(X_k\) take \(T_k=0\) in their interiors.
Near the endpoints take \(T_k=1\).
The reflection at \(-1/2\) is smooth by the initial profiles.
This proves \textup{(i)}.

\step{7}{The majorants}
On the right half choose a fixed smooth nonnegative bump for all odd rows to majorize the initial rise quotient wherever its modulus exceeds one, supported away from the centre and before \(J_1\).
The only other necessary supports are within \(J_\ell\), on descents and on the two outer steps of crossings there.
Take smooth nonnegative bumps on the respective allocated intervals, equal to
\[
               \frac{C(2\ell-k)^2\exp(-(2\ell-k)/2)}{\mu(\ell)}
\]
on the changing portions, with no larger values and with supports disjoint from the middle of each crossing.
This suffices by \eqref{eq:transitionbound}.
Call the reflected sum \(P_k^*\).
Its integral is bounded independently of \(k\) by summing \(C\exp(-(2\ell-k)/2)\) over the labels in \eqref{eq:indices} and adding the fixed initial contribution.

The supports within all \(J_\ell\) are disjoint over all rows and avoid every zero of every row.
Only finitely many meet any compact subinterval of \((-1,0)\), apart from the identical initial bumps, which enter \eqref{eq:smoothsum} with summable coefficients.
Thus \(W_n^*\) is smooth there and vanishes near all interior zeros.
For fixed \(n\), at most one row contributes at a point in \(J_\ell\).
When \(k<\ell\) the exponential factor dominates all polynomial factors by \eqref{eq:densitylower}.
When \(k\ge\ell\) the weight satisfies
\[
             a_{|\lfloor k/m\rfloor-n|}
               \le L_n a_{\lfloor k/m\rfloor}
               \le L_n a_{\lfloor\ell/m\rfloor}=o(\mu(\ell)).
\]
Hence \(W_n^*\to0\) at zero and, by reflection, at \(-1\).
This proves \textup{(ii)}.
\end{proof}

%% file: join-figure.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
  band/.style={fill=black!8},
  change/.style={draw=citegreen,fill=citegreen!12,line width=.65pt},
  guide/.style={densely dashed,black!60,line width=.5pt}]
% The abscissas encode order only. Both rows use the reference coordinate s.
\foreach \a/\b/\idx in {.20/2.00/\ell,2.34/4.14/{\ell+1}}{
  \path[band] (\a,-.18) rectangle (\b,1.32);
  \node[above] at ({(\a+\b)/2},1.32) {\(J_{\idx}\)};
}
\foreach \y/\row in {1.14/k,0/{k+1}}{
  \node[left] at (-.03,\y) {\(X_{\row}\)};
  \draw[->,line width=.5pt] (0,\y)--(13.25,\y) node[right] {\(s\)};
}
% The earlier modification is absent from row zero.
\draw[change] (4.63,1.02) rectangle (5.47,1.26);
\node[above] at (5.05,1.32) {\(y_{k,\ell}\) (\(k\ge1\))};
\draw[linkblue,line width=2pt] (6.55,1.14)--(8.25,1.14);
\node[above] at (7.40,1.32) {interpolation};
\draw[guide] (6.55,1.08)--(6.55,.05) (8.25,1.08)--(8.25,.05);
\draw[guide] (10.33,1.14)--(10.33,.13);
\fill (10.33,1.14) circle (1.8pt);
\node[above] at (10.33,1.32) {\(z=z_{k,\ell}=y_{k+1,\ell+1}\)};
\fill (1.56,0) circle (1.8pt);
\node[below] at (1.33,-.18) {crossing};
\draw[very thick] (2.60,.10)--(2.79,-.10);
\node[below] at (3.02,-.18) {descent};
\draw[linkblue,line width=2pt] (4.14,0)--(9.53,0);
\node[below] at (6.84,-.18) {\(\lvert Y\rvert=S_{k+1,\ell+1}\)};
\draw[change] (9.53,-.12) rectangle (11.13,.12);
\node[below] at (10.33,-.18) {modification};
\fill (12.38,0) circle (1.8pt);
\node[below] at (12.38,-.18) {\(z_{k+1,\ell+1}\)};
\end{tikzpicture}
\caption{Order in \(s\) at \(\ell=I_k\), with zeros (dots) and modifications (boxes).
Interpolation ends at \(z-d_\ell/8\), before the lower box starts at \(z-d_{\ell+1}/16\).}
\label{fig:join}
\end{figure}

%% file: perturbations.tex
\section{Closed sublevels for small accumulated reverse feedback}\label{sec:robust}

By Proposition~\ref{prop:necessary}, even a small positive reverse coefficient on a delayed link can lead to an increase of \(W\).
To prove Theorem~\ref{thm:robust}, we start with histories satisfying three inequalities, follow all allowed evolutions for a bounded time and take the closure.
Using the estimate for earlier histories in Proposition~\ref{prop:inverse}, we show that every nonzero trajectory starting in this set returns to its interior.

We call \eqref{eq:lin} with \eqref{eq:gate} the \emph{exact equation}. In this section we impose the uniform bounds of Theorem~\ref{thm:robust}, including the common modulus and the alternatives on the clocks.

\subsection{Limits of comparisons and stability of the sign count}

The admissible class in \eqref{eq:incl} is closed under concatenation.
We describe its solutions by measurable controls in fixed intervals by writing
\begin{equation}\label{eq:controls}
\begin{gathered}
 c_j=v_j C_j,\qquad e_i=u_i E\norm{x_t},\\
 \xi_j(t)-t=(1-w_j)\max\{-r,-d_j(t)-\nu\}
                  +w_j\min\{0,-d_j(t)+\nu\}
\end{gathered}
\end{equation}
with \(0\le v_j,w_j\le1,\ |u_i|\le1\).
Together with \(a_i,b_i\), these realize every permitted evolution, by taking zero parameters when a quotient is indeterminate.
For fixed controls the right side is measurable in time and Lipschitz in the history with constant \(4M\).
Successive short intervals of length \(<1/(4M)\) give unique global solutions by contraction of the integral equation, and
\begin{equation}\label{eq:globalbound}
 \norm{x_{t+h}}\le \ee^{4Mh}\norm{x_t},\qquad
                |\dot x(t)|\le 4M\norm{x_t}\quad\text{a.e.}
\end{equation}

We use two compactness facts. The first concerns the equation as \(\nu\to0\).
The second concerns the signs of histories when there is convergence only in the uniform norm.

\begin{lemma}\label{lem:compact}
Let \(\nu_n\to0\), allowing zero, and translate the systems and their solutions in time together.
Suppose the solutions are uniformly bounded on compact time intervals, including the required histories, with equicontinuous initial histories when there is a finite initial time.
After passage to a subsequence the clocks and solutions converge uniformly on compact intervals to clocks and a solution of the exact equation.
This holds also for intervals exhausting \(\R\).
\end{lemma}

\begin{proof}
Use \eqref{eq:globalbound} and Arzel\`a--Ascoli, including the inverses of the nominal clocks. The limit clocks satisfy the same bounds.
The coefficients have local weak star limits in \(L^\infty\) along a subsequence, preserving \eqref{eq:coeff}. This follows on a countable exhaustion by weak star compactness and separability of \(L^1\).
If \(d_j(s)>0\) in the limit, a small closed neighbourhood of \(s\) is contained in \([\eta_{j,n}(t),t]\) for a fixed \(t>s\) and large \(n\). By \eqref{eq:small} the \(L^1\) norm of \(c_{j,n}\) there tends to zero. Thus \eqref{eq:gate} holds in the limit.
The errors tend to zero in \(L^1\) on compact intervals by the second bound in \eqref{eq:small}.
The actual delayed samples converge uniformly to the limiting nominal samples by \eqref{eq:errors} and continuity of the limiting solution.
Passing to the integral equations gives the result.
\end{proof}

When an endpoint moves, a short new part of the history can contain extra sign changes.
Omitting sufficiently small samples controls this effect at a regular limiting history.

\begin{lemma}\label{lem:trim}
Suppose the convergence in Lemma~\ref{lem:compact} holds and \(t_n\to t\), with convergence of solutions and clocks on the intervals needed for \([t_n-2r,t_n]\).
Assume the equations hold on \([t_n-r,t_n]\), and the limiting solution satisfies the hypotheses of Theorem~\ref{thm:regular} at \(t\).
Then for all large \(n\),
\begin{equation}\label{eq:trim}
      W_{\sqrt{\nu_n}}(t_n,(x_n)_{t_n})=W(t,x_t).
\end{equation}
Here all counts use their own nominal clocks. For exact equations the left side can use threshold zero.
\end{lemma}

\begin{proof}
Any fixed witness in the limit persists above the shrinking threshold. We prove the reverse inequality.
Divide the trajectories by the norms of their terminal histories, which converge to a positive number before normalization.
For each component, parametrize its stored interval affinely on \([0,1]\).
The resulting functions converge uniformly. On limit intervals of positive length the zeros are finite and separated by Theorem~\ref{thm:regular}.
Away from small disjoint neighbourhoods of these zeros the signs are fixed.
A singleton with a nonzero value likewise has a fixed sign.

Near a limit zero at \(v\in I_i(t)\), including a zero singleton, let \(s_*=\sgn U_i(v)\).
By Theorem~\ref{thm:regular}(1) the actual signed input to the \(i\)-th row has sign \(s_*\) on the corresponding part of \(I_{i,n}(t_n)\) for large \(n\).
Multiply \(x_n^i\) there by
\(g_{i,n}(s)=\exp(-\int_{t_n}^s a_{i,n}(q)\dif q)\).
For any \(s_1<s_2\) in this part,
\begin{equation}\label{eq:adverse}
 s_*\big[(g_{i,n}x_n^i)(s_2)-(g_{i,n}x_n^i)(s_1)\big]\ge -C\nu_n .
\end{equation}
Indeed the forward integral has the required sign. The predecessor integral is bounded by \eqref{eq:small} on the \emph{whole} stored interval, and there is no predecessor for \(i=0\).
The error has the same bound up to a constant by \eqref{eq:small}, since the normalized solutions are bounded on the preceding \(2r\).
The factors lie in \([\ee^{-Mr},\ee^{Mr}]\).
Thus a retained sign \(s_*\) cannot be followed there by a retained sign \(-s_*\), since \(2\ee^{-Mr}\sqrt{\nu_n}>C\nu_n\) for small positive \(\nu_n\).
For exact equations the right side of \eqref{eq:adverse} can be zero.

At an interior zero the enclosing signs in the limit are \(-s_*,s_*\).
At a zero at the left endpoint the preceding signed entry is \(-s_*\) by Theorem~\ref{thm:regular}(2).
At a zero at the right endpoint the next signed entry is \(s_*\) by definition of \(U_i\).
For a zero singleton both statements hold. Thus in the extended ordered list every zero neighbourhood lies between fixed opposite signs, and contributes at most the one change already present between them. The adjacent entries used here are nonzero, so the neighbourhoods can be chosen separately, with a common intervening witness if necessary.
This proves \eqref{eq:trim}.
\end{proof}

\subsection{Two tests on normalized histories}

We first bound the count needed to accommodate entire solutions.
For \(\Lambda=\lambda+1\), call \(s\) a record over length \(l\) if
\begin{equation}\label{eq:record}
 |x(s)|>0,\qquad
 |x(s+v)|\le |x(s)|\ee^{-\Lambda v}\quad(-l\le v\le0).
\end{equation}
An infinite record uses the whole past.

\begin{lemma}\label{lem:cap}
There are \(P\in\Pset\) and \(L_0>0\) such that every entire solution of an exact equation with an infinite record at zero satisfies \(W(L_0)\le P\).
\end{lemma}

\begin{proof}
Otherwise we can choose such solutions with \(W_n(n)>n\), normalized by \(|x_n(0)|=1\).
Lemma~\ref{lem:compact} with \eqref{eq:record} gives a nonzero limiting entire solution with the same bound in the past.
Its count at zero is finite by Theorem~\ref{thm:finite}, or trivially for identity clocks.
It stays active by Lemma~\ref{lem:noext} and has a constant finite count from some time onwards.
At the end of a plateau of length \(5R\) in that tail, Lemma~\ref{lem:trim} for exact equations gives bounded counts for the sequence. This contradicts nonincrease and \(W_n(n)>n\).
\end{proof}

Enlarge \(P\) within \(\Pset\) to include the requested levels through \(p_*\).
Choose \(B>B_P+2r+1\) using Proposition~\ref{prop:inverse}, and put \(L=B+(P+1)5R\).
Choose \(K>4\) so large that for every exact solution with \(A(0)>0,\ W(0)\le P\) and \(t\ge B\),
\begin{equation}\label{eq:slack}
  A(t)\ge (4/K)\norm{x_t},\qquad
             4M\sup_{[t-2r,t]}|x|\le (K/4)\norm{x_t}.
\end{equation}
This follows from \eqref{eq:inverse} and \(A(t)\le\norm{x_t}\).
For estimates on perturbed histories we will use the second inequality with \eqref{eq:globalbound}. Uniform convergence of histories by itself would give no upper bound on their Lipschitz constants.

For \(p\in\Pset,\ p\le P\) define two tests. The first tolerates a fixed error in the uniform norm and the second requires an actual Lipschitz bound.
Write \(\widehat\phi=\phi/\norm{\phi}\) for \(\phi\ne0\), and \(\mathcal L_K=\{\psi\in\X:\Lip(\psi)\le K\}\).

\begin{definition}\label{def:tests}
The sets \(E_p^\rho(t)\) and \(S_p^\nu(t)\) contain zero.
For nonzero histories membership is given, respectively, by
\begin{align}
 E_p^\rho(t):\qquad &
 A(t,\widehat\phi)\ge 1/K,\quad
 \dist(\widehat\phi,\mathcal L_K)\le\rho,\quad W_\rho(t,\phi)\le p,\label{eq:wide}\\
 S_p^\nu(t):\qquad &
 A(t,\widehat\phi)\ge 2/K,\quad
 \Lip(\widehat\phi)\le K/2,\qquad W_{\sqrt{\nu}}(t,\phi)\le p .\label{eq:tight}
\end{align}
\end{definition}

For fixed data these sets have closed graphs by lower semicontinuity of the counts.
If \(0\le\sqrt\nu<\rho\), every nonzero point of the graph of \(S_p^\nu\) lies in the interior of the graph of \(E_p^\rho\).
Indeed, a violation of the count in \eqref{eq:wide} approaching that point would give a limiting witness of cost \(>p\) with normalized magnitudes at least \(\rho\).
To see this, retain just a bounded number of alternating samples witnessing the excess and pass to limits of their interval indices and unit-interval parameters. Opposite signs cannot coalesce within an interval. This also proves the following two facts for varying clocks with converging endpoints and converging nonzero normalized histories.
\begin{enumerate}
\item If \(\rho_n\to0\) and the histories satisfy \eqref{eq:wide}, the limit has \(W\le p\) and \(\Lip\le K\). The same conclusion holds for \eqref{eq:tight} with \(\nu_n\to0\).
\item If the limit has \(W\le p,\ A>1/K,\ \Lip<K\) after normalization, then the histories eventually satisfy \eqref{eq:wide} for any fixed \(\rho>0\).
\end{enumerate}

A return to the second test allows the evolution to start afresh under any admissible controls.

\begin{lemma}\label{lem:restart}
There are \(\rho_*>0,\nu_*>0,\theta>0\) and \(l_*>0\), depending only on the uniform data, with the following properties for \(0<\rho\le\rho_*,\ 0<\nu\le\nu_*\).
\begin{enumerate}
\item From \(x_s\in E_p^\rho(s)\), \(p\le P\), every solution reaches \(x_{s+h}\in S_p^\nu(s+h)\) at some \(h\in[B,L]\), and
\begin{equation}\label{eq:bridge}
                   A(s+v)\ge\theta\norm{x_s}\quad(0\le v\le L).
\end{equation}
\item Every solution with a record at \(s\) over length \(l_*\) reaches a nonzero history in \(S_P^\nu(s+h)\) for some \(h\in[L_0+B,L_0+L]\), provided the equation holds from \(s-l_*\) through \(s+L_0+L\).
\end{enumerate}
In (1) the solution may be continued through the indicated interval by any admissible controls.
\end{lemma}

\begin{proof}
\partpf{1}
The zero history gives the zero solution.
If the assertion fails for arbitrarily small \(\rho,\nu\), translate \(s\) to zero and take a sequence with \(\rho_n,\nu_n\to0\), \(p\) fixed and \(\norm{(x_n)_0}=1\).
The initial histories are precompact because their distances to \(\mathcal L_K\) tend to zero and their norms are bounded.
By Lemma~\ref{lem:compact} and the facts after Definition~\ref{def:tests}, the limit solves an exact equation and has \(A(0)\ge1/K,\ W(0)\le p\).
Lemma~\ref{lem:noext} gives \(A(v)>0\) throughout \([0,L]\).
In particular a sequence violating \eqref{eq:bridge} with \(\theta\to0\) is impossible by continuity and compactness of the time interval.

The limiting count is nonincreasing from at most \(p\).
Among the \(P+1\) consecutive intervals of length \(5R\) from \(B\) to \(L\) at least one is a plateau.
At its right endpoint \eqref{eq:slack} gives both strict margins needed for \eqref{eq:tight}, using \eqref{eq:globalbound} for the approximating solutions.
By Lemma~\ref{lem:trim} the last inequality of \eqref{eq:tight} also holds for large \(n\). This proves the uniform return.

\partpf{2}
If no such \(l_*,\nu_*\) work, take counterexamples with lengths tending to infinity and \(\nu_n\to0\), translated and normalized by \(|x_n(0)|=1\).
Continue forward and apply Lemma~\ref{lem:compact} with \eqref{eq:record} and \eqref{eq:globalbound} on each compact interval.
The limit has an infinite record and \(W(L_0)\le P\) by Lemma~\ref{lem:cap}.
It remains active since \(A(0)>0\).
Apply the plateau argument in (1) starting at \(L_0\). The limiting active norm at the selected endpoint is positive, so the approximating histories there are nonzero.
This contradicts failure of the return to \(S_P^\nu\).
\end{proof}

\subsection{Reachable histories}

Fix one \(\rho\in(0,\rho_*]\) from now on.
Restrict \(\nu\) so that \(0<\nu\le\nu_*\) and \(\sqrt\nu<\rho\).
All reachability statements below use the given nominal clocks and envelopes on the original time axis.

\begin{construction}\label{con:reach}
For \(p\in\Pset,\ p\le P\), take the closure in \(\R\times\X\) of
\begin{equation}\label{eq:reachable}
 \big\{(t,x_t): x_b\in E_p^\rho(b),\quad 0\le t-b\le L,\quad
            x\ \text{solves \eqref{eq:incl} on }[b,t]\big\}.
\end{equation}
Write \(\mathcal R_p(t)\) for the fibre of this closure at \(t\).
Define \(V(t,\phi)\) to be the least \(p\) with \(\phi\in\mathcal R_p(t)\), or \(\infty\) if none exists.
\end{construction}

The closure includes \(E_p^\rho(t)\) by duration zero.
The sublevels are nested and symmetric cones, since a scalar multiple of a solution satisfies the same constraints, with the sign of \(u_i\) in \eqref{eq:controls} reversed for negative scalars.
Time translations preserving \(d_j,C_j,E\) preserve the construction.

\begin{lemma}\label{lem:invariant}
If \(x_s\in\mathcal R_p(s)\), then every continuation stays in \(\mathcal R_p\).
For every \(B'>0\) there is \(\gamma_{B'}>0\), uniform in the data of the class, such that
\begin{equation}\label{eq:lower}
 A(s+h)\ge\gamma_{B'}\norm{x_s}\qquad(0\le h\le B').
\end{equation}
On any continuation of length \(L\) there is a time \(b'\in[s,s+L]\) with \(x_{b'}\in S_p^\nu(b')\).
\end{lemma}

\begin{proof}
First start from a point of \eqref{eq:reachable} before taking closure, with initial time \(b\in[s-L,s]\).
Iterate Lemma~\ref{lem:restart}(1) along the continued solution, using \(S_p^\nu\subset E_p^\rho\). This gives times beginning at \(b\) with successive gaps in \([B,L]\).
Every later point is within \(L\) after the last such time, hence belongs to \eqref{eq:reachable}.
The first return at or after \(s\) lies in \([s,s+L]\), taking the first positive step if \(s=b\).
By \eqref{eq:bridge} and \eqref{eq:globalbound}, one may take
\[
     \gamma_{B'}=\ee^{-4ML}\theta^{\,2+\lceil(L+B')/B\rceil}
\]
after reducing \(\theta\) to at most one.
Short continuations can be extended arbitrarily for this argument.

Now let \((s_n,\phi_n)\) in \eqref{eq:reachable} converge to \((s,x_s)\).
Continue from these points using the controls of the given solution at the same elapsed times in \eqref{eq:controls}.
The translated envelopes converge in \(L^1\) on any compact interval by continuity of translations for locally integrable functions. The nominal offsets converge uniformly there. The right sides evaluated on the given trajectory therefore converge in \(L^1\), by uniform continuity of that trajectory on compact intervals.
The common Lipschitz bound \(4M\) and Gronwall's inequality give uniform convergence of the continuations in elapsed time, including their histories.
Invariance and \eqref{eq:lower} pass to the limit.
Taking a convergent subsequence of the return times and using the closed graph of \(S_p^\nu\) proves the last assertion.
\end{proof}

\subsection{Identification on a plateau}

The sublevels in Construction~\ref{con:reach} use the fixed threshold \(\rho\) even as the perturbation size tends to zero.
This separation of thresholds allows identification at the terminal time, including when the limiting count there might have dropped.

\begin{proof}[Proof of Theorem~\ref{thm:robust}]
\partpf{1}
Closedness, scaling and the time symmetries follow from Construction~\ref{con:reach}.
Lemma~\ref{lem:invariant} gives nonincrease.
For a nontrivial entire solution with the stated past bound,
\(\ee^{\Lambda s}|x(s)|\to0\) as \(s\to-\infty\).
The solution cannot vanish on an entire negative half-line by \eqref{eq:globalbound}.
Maximizing the weighted value on successively earlier half-lines gives infinite records arbitrarily far in the past.
By Lemma~\ref{lem:restart}(2), before any prescribed time there is a return to \(S_P^\nu\subset E_P^\rho\). Hence \(V\le P\) everywhere on this solution.
The zero history has value \(p_0\).

\partpf{2}
Use \eqref{eq:lower} and \(A(s+h)\le\norm{x_{s+h}}\).

\partpf{3}
Put \(D=L+B+5R\).
We show that for all sufficiently small \(\nu\) a nonzero endpoint with \(V(t-D)=V(t)=p<\infty\) satisfies \eqref{eq:separation} and
\begin{equation}\label{eq:identified}
 x_t\in S_p^\nu(t),\qquad W_{\sqrt{\nu}}(t,x_t)=p .
\end{equation}
For exact trajectories the ordinary count \(W(t,x_t)\) also equals \(p\).

Take any sequence of such endpoints with \(\nu_n\to0\), passing to a subsequence with fixed \(p\).
By Lemma~\ref{lem:invariant} there is a time in \([t-D,t-D+L]\) at which the history belongs to \(S_p^{\nu_n}\).
It is nonzero by forward uniqueness. Translate this time to zero, normalize its history to norm one, and write \(t_n\in[B+5R,D]\) for the resulting terminal time.
After passage to a subsequence \(t_n\to t_*\).
The initial Lipschitz bound, Lemma~\ref{lem:compact} and \eqref{eq:tight} give an exact limiting solution with \(A(0)\ge 2/K,\ W(0)\le p\).
In particular \(A(t_*)>0\), and \eqref{eq:slack} holds at \(t_*\).

If \(W(t_*)<p\), then \(p\ge p_0+2\) and \(W(t_*)\le p-2\).
The fixed-\(\rho\) assertion after Definition~\ref{def:tests} gives membership of the terminal histories in \(E_{p-2}^\rho\) for all large \(n\).
Returning to the original times, this contradicts \(V(t)=p\).
Thus the entire limiting interval \([0,t_*]\) has count \(p\).
Theorem~\ref{thm:regular} gives nonzero adjacent projections there at the terminal time.
Both the nominal and actual projections converge to these values, since the arguments differ by at most \(\nu_n\).
The normalized terminal histories satisfy the first two bounds in \eqref{eq:tight} for large \(n\) by \eqref{eq:slack} and \eqref{eq:globalbound}. Lemma~\ref{lem:trim} gives the count in \eqref{eq:identified}, also without the threshold for exact equations.

This subsequence argument excludes both failure of \eqref{eq:identified} for arbitrarily small \(\nu\) and a sequence with the minimum in \eqref{eq:separation}, divided by \(\norm{x_t}\), tending to zero as \(\nu\to0\).
Choose \(\nu_0,\gamma>0\) accordingly.
By \eqref{eq:identified} the terminal point is interior to the graph of \(E_p^\rho\), while the graph of \(\mathcal R_{p-2}\) is closed and does not contain it (use the empty set if \(p=p_0\)).
It follows that \(V=p\) on a neighbourhood of \((t,x_t)\).
\end{proof}

The simultaneous-neighbour test in \cite[Theorem 4.2(b)]{MPS2} has a counterpart at the left endpoint of each stored interval.
Recall \(j(0)=m,\ j(i)=i\) for \(i>0\) and the signed preceding value \(L_i(t)\) in \eqref{eq:neighbors}.

\begin{corollary}\label{cor:ends}
After a possible reduction of \(\nu_0\) in Theorem~\ref{thm:robust}, there exists \(\zeta>0\) with the following property.
Under the plateau hypothesis in part~\textup{(3)}, for
\[
 t-r\le w\le t,\quad |w-\eta_{j(i)}(t)|\le\zeta,\qquad
 w-r\le u\le w,\quad |u-\eta_{i+1}(w)|\le\zeta ,
\]
we have
\[
 |x^i(w)|\le\zeta\norm{x_t}
    \quad\Longrightarrow\quad
          L_i(t)\,\delta_i x^{i+1}(u)\le-\zeta\norm{x_t}^2 .
\]
In particular when \(d_{j(i)}(t)\le\zeta\) we can use \(w=t\), and we can take either the actual or the nominal right argument.
\end{corollary}

\begin{proof}
Otherwise take failures with \(\nu,\zeta\to0\).
Use the same normalized subsequence as in the proof of \eqref{eq:identified}, fixing \(i\).
Then \(w\) converges in translated time to the left endpoint of \(I_i(t_*)\), and \(u\) to the next clock evaluated there.
The limiting history has a zero at that endpoint with \(L_i(t_*)U_i(w_*)\ge0\), where \(w_*=\lim w\).
This contradicts Theorem~\ref{thm:regular}(2).
Finally reduce \(\nu_0\) to at most \(\zeta\).
\end{proof}

%% file: splitting.tex
\section{Ranks, exponential separation and Floquet multipliers}\label{sec:linear}

We next determine the ranks of the sublevels in Construction~\ref{con:reach}.
In a linear equation they distinguish growth rates.
Tere\v{s}\v{c}\'ak \cite[Theorem B, p.~7]{Ter} proves exponential separation for a continuous family of compact linear maps over a homeomorphism of a compact metric space.
For a fixed complemented cone \(C\) of finite rank, he assumes that for each fibre map \(T\) and each \(v\in C\setminus\{0\}\) there is a neighbourhood \(U\) of \(v\) with \(T(U)\subset C\setminus\{0\}\).
Related results concern measurable invariant cone families \cite[Theorem 1]{LW} and decompositions for several strongly invariant cones \cite[Theorem A]{Feng}.
Here the cones can vary with time and we have uniform estimates directly on the time axis.
We construct both complementary subspaces and then use the observations on finite-dimensional solution spaces to test individual equations, first with periodic coefficients and then without periodicity.

\subsection{Moment coordinates on a sublevel}

A closed set invariant under real scaling has rank \(k\) if it contains a \(k\)-dimensional subspace and none of larger dimension.
Following the complemented cone convention of \cite[p.~7]{Ter}, we also exhibit a closed subspace of codimension \(k\) meeting it only at zero.
For \(p\in\Pset,\ p\le P\), put
\begin{equation}\label{eq:rank}
 k_p=
 \begin{cases}
 p+1,&\text{under \eqref{eq:gap}},\\
 \min(p+1,m),&\text{for identity nominal clocks}.
 \end{cases}
\end{equation}
Read every interval of the common cut on one unit of length, including singletons.
For \(0\le n<k_p\) define
\begin{equation}\label{eq:moments}
 (Q_p(t)\phi)_n=
       \sum_{i=0}^{N}\int_0^1(i+z)^n\phi^i\big(-(1-z)d_{j(i)}(t)\big)\dif z,
\end{equation}
where \(j(0)=m\) and \(j(i)=i\) for \(i>0\).
These linear maps are uniformly bounded and \(Q_p(t)\phi\) depends continuously on \((t,\phi)\).

\begin{proposition}\label{prop:rank}
The choices in Theorem~\ref{thm:robust} can be made such that for all allowed \(p\le P\) the following hold with uniform \(b,\kappa>0\).
\begin{enumerate}
\item \(\mathcal R_p(t)\) has rank \(k_p\). There are nested \(k_p\)-planes \(Y_p(t)\subset\mathcal R_p(t)\), and
\begin{equation}\label{eq:momentbound}
         |Q_p(t)\phi|\ge b\norm{\phi}\qquad(\phi\in\mathcal R_p(t)).
\end{equation}
\item For every admissible continuation from a nonzero \(x_s\in\mathcal R_p(s)\) and every \(t\ge s+D\),
\begin{equation}\label{eq:strong}
       \{\psi:\norm{\psi-x_t}\le\kappa\norm{x_t}\}\subset\mathcal R_p(t).
\end{equation}
\item A solution with \(x_v\notin\mathcal R_P(v)\setminus\{0\}\) for every \(v\ge s\) satisfies
\begin{equation}\label{eq:fastest}
       \norm{x_t}\le C\ee^{-(\lambda+1)(t-s)}\norm{x_s}\qquad(t\ge s),
\end{equation}
with a uniform \(C\).
\end{enumerate}
\end{proposition}

\begin{proof}
\partpf{1}
Under \eqref{eq:gap} a uniform \(h_*>0\) satisfies \(\max_j d_j(t)\ge h_*\).
Otherwise, after translation and passage to a subsequence, all limiting clocks fix zero, contrary to \eqref{eq:gap}.
Enlarge \(K\) in \eqref{eq:slack} before choosing any tolerances so that \(K\ge 2(P+1)/h_*\).
Divide a longest stored interval into \(P+1\) equal pieces. On each use a continuous piecewise linear function vanishing off the piece and at its two endpoints, with value one at its midpoint and linear on both halves. All other components are zero.
The span of the first \(p+1\) functions satisfies \eqref{eq:wide} for every \(\rho>0\).
Indeed \(A=\norm{\phi}\), the normalized Lipschitz constant is at most \(K\), and the list has at most \(p\) internal changes.
For identity clocks take the span of constant histories on the first \(k_p\) coordinate axes.
These give the planes \(Y_p(t)\).

To prove \eqref{eq:momentbound}, first consider a history with \(A>0,\ W\le p\).
The list on the \(m\) unit intervals has at most \(k_p-1\) internal changes, since in the identity case there are also at most \(m-1\).
There is a real polynomial of degree at most \(k_p-1\) of matching sign wherever the list is nonzero, apart from its roots and the finitely many interval endpoints.
Indeed, place one root between consecutive runs of opposite nonzero signs, using a common boundary point if their closures meet. Choose the overall sign on the first run.
Every nonzero sample has a one-sided neighbourhood of that sign in its own unit interval.
The integral of the product is therefore positive, so \(Q_p(t)\phi\ne0\).

Now let \(\rho_n,\nu_n\to0\), with \(\sqrt{\nu_n}<\rho_n\).
If no uniform lower bound holds for sufficiently small parameters, take normalized histories in the sublevels with moment vectors tending to zero, fixing \(p\) along a subsequence.
By joint continuity for each fixed system we may take histories before closure in \eqref{eq:reachable}, changing the normalized moments by \(o(1)\).
Translate to the start of each such reach and normalize the starting history instead.
The starts are precompact by \eqref{eq:wide}, with limiting \(A\ge1/K\) and \(W\le p\).
The durations have a limit in \([0,L]\).
Lemma~\ref{lem:compact} gives a limiting exact solution, whose terminal history has \(A>0,\ W\le p\) by Lemma~\ref{lem:noext} and Proposition~\ref{prop:move}.
Its moments vanish, a contradiction. Thus we can fix \(\rho\) sufficiently small and then choose \(\nu_0\) as in Theorem~\ref{thm:robust}, reducing it if necessary.
Since \(Q_p(t)\) is injective on \(Y_p(t)\), its kernel has codimension \(k_p\), and \eqref{eq:momentbound} precludes any larger subspace in \(\mathcal R_p(t)\).

\partpf{2}
Use the argument for \eqref{eq:identified} starting at \(t-D\), now with \(V(t-D)\le p\).
The return in Lemma~\ref{lem:invariant} still belongs to \(S_p^\nu\).
In any sequence with \(\nu\to0\) a subsequence of normalized terminal histories converges, with the interval endpoints, to a normalized history with \(W\le p,\ A\ge4/K,\ \Lip\le K/4\), by \eqref{eq:slack}.
If \eqref{eq:strong} failed for arbitrarily small \(\nu,\kappa\), we could take normalized terminal histories and points outside \(E_p^\rho\) at distance tending to zero from them.
By the fixed-\(\rho\) assertion after Definition~\ref{def:tests}, all such points belong to \(E_p^\rho\) for sufficiently large indices, a contradiction. We reduce \(\nu_0\) accordingly.

\partpf{3}
There can be no record of length \(l_*\) at any \(v\ge s+l_*\), since Lemma~\ref{lem:restart}(2) gives a nonzero return to \(S_P^\nu\) from such a record.
Consequently the maximum of \(\ee^{(\lambda+1)(v-s)}|x(v)|\) over \(s\le v\le t\) is attained within the first \(l_*\) units of time. Otherwise a positive maximizing value would be a record.
Using \eqref{eq:globalbound} on that initial interval and allowing \(r\) more units for the histories proves \eqref{eq:fastest}.
\end{proof}

\input{endpoint}

\subsection{Linear evolution in the cone and its complement}

Fix the measurable coefficients and arguments of \eqref{eq:incl}.
Here we allow \(e_i(t)=\ell_i(t)x_t\) with linear functionals \(\ell_i(t)\in\X^*\), measurable on each fixed history and with \(\norm{\ell_i(t)}\le E(t)\).
This defines bounded real linear solution operators \(U(t,s)\) on \(\X\), \(t\ge s\).
Indeed the evaluation on any continuous path of histories is measurable by approximation by simple functions, and the argument for \eqref{eq:globalbound} applies.
All bounds below are uniform over these operators. We may use the cones of Proposition~\ref{prop:rank} or, when applicable, the common construction of Proposition~\ref{prop:common}.

The strict inclusion \eqref{eq:strong} gives a direct comparison of two trajectories without any invertibility assumption on \(U(t,s)\).

\begin{lemma}\label{lem:separate}
There are constants \(C,\alpha>0\) such that, if \(0\ne x_s\in\mathcal R_p(s)\) and \(y_v\notin\mathcal R_p(v)\setminus\{0\}\) throughout \([s,t]\), then
\begin{equation}\label{eq:expsep}
     \frac{\norm{y_t}}{\norm{x_t}}
       \le C\ee^{-\alpha(t-s)}
          \frac{\norm{y_s}}{\norm{x_s}}
\end{equation}
for the solutions of the same linear equation.
\end{lemma}

\begin{proof}
Write \(C_v=\mathcal R_p(v)\). For \(s\le v\le t-D\),
\begin{equation}\label{eq:ang}
                    \dist(y_v,C_v)\ge b_0\norm{y_v}
\end{equation}
with a uniform \(b_0>0\).
Indeed, if \(\norm{y_v-z}<b_0\norm{y_v}\) for \(z\in C_v\), the image of \(z\) after \(D\) has norm at least \(\gamma_D(1-b_0)\norm{y_v}\) by Theorem~\ref{thm:robust}(2).
The difference of images has norm at most \(\ee^{4MD} b_0\norm{y_v}\).
Choose \(0<b_0<1\) with \(\ee^{4MD}b_0<\kappa\gamma_D(1-b_0)\) and take \(\kappa<1\). By \eqref{eq:strong}, \(y_{v+D}\) would be a nonzero element of \(C_{v+D}\), a contradiction.
This proves \eqref{eq:ang} even if \(y\) reaches zero. In that event \eqref{eq:expsep} follows immediately, so assume now that \(y_t\ne0\).

For \(s+D\le v\le t-D\) let \(r_v\) be the largest \(r'\) for which \(x_v+\theta y_v\in C_v\) whenever \(|\theta|\le r'\).
Closedness, scaling, \eqref{eq:strong} and \eqref{eq:ang} give
\begin{equation}\label{eq:radius}
 \kappa\frac{\norm{x_v}}{\norm{y_v}}\le r_v
              \le b_0^{-1}\frac{\norm{x_v}}{\norm{y_v}} .
\end{equation}
In fact \(y_v+x_v/r_v\in C_v\) for the upper bound.
If \(v+D\le t-D\), both vectors \(x_{v+D}\pm r_v y_{v+D}\) have norm at least \(b_0 r_v\norm{y_{v+D}}\) by \eqref{eq:ang} and \(x_{v+D}\in C_{v+D}\).
The whole old interval of parameters remains admissible. Applying \eqref{eq:strong} to its two endpoints and using linearity therefore gives
\[
                     r_{v+D}\ge(1+\kappa b_0)r_v .
\]
Iterate from \(s+D\) in steps of \(D\) through the last such time at most \(t-D\).
Equation \eqref{eq:radius} gives \eqref{eq:expsep} with \(\alpha=D^{-1}\log(1+\kappa b_0)\), after adjusting \(C\) for the first and last time intervals of length at most \(2D\).
On those intervals and for \(t-s<2D\) use \eqref{eq:globalbound} and Theorem~\ref{thm:robust}(2).
\end{proof}

We construct the leading subspace by advancing planes from the past.
The complementary subspace consists of histories whose future never enters the nonzero part of the cone.

\begin{mainthm}\label{thm:splitting}
Under the choices in Proposition~\ref{prop:rank}, every linear evolution just described has splittings, for \(p\in\Pset,\ p\le P\),
\begin{equation}\label{eq:splitting}
 \X=\mathcal E_p(s)\oplus\mathcal F_p(s),\qquad
 \dim\mathcal E_p(s)=k_p .
\end{equation}
The projections are uniformly bounded, and for \(t\ge s\),
\begin{equation}\label{eq:invariance}
 U(t,s)\mathcal E_p(s)=\mathcal E_p(t),\qquad
 U(t,s)\mathcal F_p(s)\subset\mathcal F_p(t).
\end{equation}
The \(\mathcal E_p\) increase and the \(\mathcal F_p\) decrease with \(p\).
More precisely,
\begin{enumerate}
\item \(\mathcal F_p(s)\) consists of the histories whose forward solutions avoid \(\mathcal R_p(t)\setminus\{0\}\) for every \(t\ge s\).
The space \(\mathcal E_p(s)\) consists of the histories at \(s\) of entire solutions with \(V\le p\) everywhere.
\item For \(0\ne x_s\in\mathcal E_p(s),\ y_s\in\mathcal F_p(s)\), estimate \eqref{eq:expsep} holds.
On \(\mathcal F_P\) we have the absolute estimate \eqref{eq:fastest}.
\item Set \(\mathcal F_{p_0-2}=\X,\ k_{p_0-2}=0\). The spaces
\[
 \mathcal B_p(s)=\mathcal E_p(s)\cap\mathcal F_{p-2}(s)
\]
are mapped bijectively onto \(\mathcal B_p(t)\) by \(U(t,s)\), have dimensions \(k_p-k_{p-2}\le2\), and
\(\mathcal E_p(s)=\bigoplus_{q\in\Pset,\ q\le p}\mathcal B_q(s)\).
Every nonzero solution in \(\mathcal B_p\) has constant index \(p\) and satisfies \eqref{eq:separation} at all times.
\end{enumerate}
\end{mainthm}

\begin{proof}
\partpf{1}
Fix \(p\) and write \(C_s=\mathcal R_p(s)\), \(Y_s=Y_p(s)\), \(Q_s=Q_p(s)\), and \(k=k_p\).
We first let the terminal time tend to infinity in the kernel of the terminal moments. The complementary space so obtained will serve as a fixed kernel for the projections onto planes advanced from the past.

\step{1}{The complementary space}
For each \(T\ge s+D\) take
\[
                     F_s^T=\ker(Q_T U(T,s)).
\]
This is a closed complement of \(Y_s\), since the operator maps \(Y_s\) bijectively to \(\R^k\) by \eqref{eq:momentbound} and nonextinction.
Every solution from \(F_s^T\) avoids \(C_v\setminus\{0\}\) up to \(T\). Entry at any time would give a nonzero element of \(C_T\) with zero moments.
Thus \eqref{eq:ang} holds for \(y_s\in F_s^T\).
In particular in the decomposition \(z=x+y,\ x\in Y_s,\ y\in F_s^T\), we have \(\norm{y}\le b_0^{-1}\norm{z}\), by comparison to \(-x\).
The projections \(P_s^T\) onto \(Y_s\) along \(F_s^T\) are uniformly bounded.

For \(T'>T\) and \(y\in F_s^{T'}\), write \(y=x+z,\ x=P_s^T y,\ z\in F_s^T\).
If \(x\ne0\), compare \(y,z\) separately to \(x\) in \eqref{eq:expsep} through time \(T\).
By \(U(T,s)x=U(T,s)y-U(T,s)z\) we obtain
\[
         \norm{x}\le C\ee^{-\alpha(T-s)}(\norm{y}+\norm{z}).
\]
Since \(P_s^T-P_s^{T'}=P_s^T(I-P_s^{T'})\), the projections are Cauchy in operator norm.
Let \(F_s\) be the kernel of their limit, a projection onto \(Y_s\).
For \(y\in F_s\) use \(y^T=(I-P_s^T)y\to y\).
At each fixed \(v\ge s\), \eqref{eq:ang} applied at \(v\) for \(T\ge v+D\) passes to the limit, including a possible zero image.
Thus \(U(v,s)y\) avoids \(C_v\setminus\{0\}\).
Conversely, for any \(y\) with this avoidance property, the estimate for \(P_s^T y\) just proved holds for all \(T\), using \(y\) in place of a vector of \(F_s^{T'}\).
Hence \(y\in F_s\).
This proves the characterization and forward invariance of \(F_s\).
It also gives uniform bounds for the projections onto \emph{any} \(k\)-plane in \(C_s\) along \(F_s\), by the angle estimate and \(\operatorname{codim}F_s=k\).

\step{2}{The leading space}
For fixed \(t\) and \(s<t\), let \(E_t^s=U(t,s)Y_s\), a \(k\)-plane in \(C_t\).
Write \(P_t^s\) in this step for the projection onto \(E_t^s\) along \(F_t\).
For \(s'<s<t\) and \(x\in Y_s\), decompose \(x=y+f\) along
\[
               U(s,s')Y_{s'}\oplus F_s .
\]
We have \(\norm{f}\le b_0^{-1}\norm{x}\).
By Lemma~\ref{lem:separate},
\[
 \norm{U(t,s)f}\le C b_0^{-1}\ee^{-\alpha(t-s)}\norm{U(t,s)x}.
\]
The projection of \(U(t,s)x\) onto \(E_t^{s'}\) along \(F_t\) is \(U(t,s)y\).
Since both projections have the same kernel, the estimate and uniform boundedness imply
\(\norm{P_t^s-P_t^{s'}}\le C'\ee^{-\alpha(t-s)}\).
Their limit as \(s\to-\infty\) is a projection with kernel \(F_t\) and range \(E_t\subset C_t\).
Indeed the limit annihilates \(F_t\) and the difference between any vector and its image is in \(F_t\).
Thus \(\dim E_t=k\).
The identity \(U(v,t)E_t^s=E_v^s\) for \(s<t\le v\) gives \(U(v,t)E_t\subset E_v\) by passage to the limit, and injectivity on \(E_t\) gives equality.
In particular, each vector in \(E_t\) has an entire continuation in the leading spaces, by inverting these finite-dimensional restrictions.

If an entire solution stays in \(C_s\) at every \(s\), project \(x_s\) onto \(F_s\) along \(E_s\), with result \(f_s\).
Then \(f_t=U(t,s)f_s\) by invariance.
For a nonzero such solution, Lemma~\ref{lem:separate} gives
\[
                   \norm{f_t}\le C b_0^{-1}\ee^{-\alpha(t-s)}\norm{x_t}.
\]
Letting \(s\to-\infty\) proves \(x_t\in E_t\).
Both nesting assertions follow from the characterizations and nesting of the sublevels.

\partpf{2}
The estimate follows from (1) and Lemma~\ref{lem:separate}, and \eqref{eq:fastest} follows from Proposition~\ref{prop:rank}(3).

\partpf{3}
By nesting, projection along \(\mathcal F_{p-2}\) onto \(\mathcal E_{p-2}\) splits \(\mathcal E_p\) as \(\mathcal E_{p-2}\oplus\mathcal B_p\), with the first summand zero at the initial level.
The dimensions and direct sum follow by induction.
Equation \eqref{eq:invariance} gives inclusion of each image in the corresponding \(\mathcal B_p\), and injectivity and equal dimensions give equality.
Every nonzero history there belongs to \(\mathcal R_p\) and to no lower sublevel, by (1). Inverting the restricted evolution gives an entire trajectory with that same value, so Theorem~\ref{thm:robust}(3) applies at all times.
\end{proof}

In particular, one can read the eventual finite level and the leading term of a forward solution from a single history.

\begin{corollary}\label{cor:leading}
For any \(x_s\notin\mathcal F_P(s)\) there is exactly one \(p\) with \(x_s\in\mathcal F_{p-2}(s)\setminus\mathcal F_p(s)\).
Then \(V(t,x_t)=p\) for all sufficiently large \(t\).
There is a unique \(z_s\in\mathcal B_p(s)\) with \(x_s-z_s\in\mathcal F_p(s)\), and \(z_s\ne0\).
Writing \(z_t=U(t,s)z_s\), we have
\[
               \frac{\norm{x_t-z_t}}{\norm{z_t}}
          \le C\ee^{-\alpha(t-s)}\frac{\norm{x_s-z_s}}{\norm{z_s}}
          \qquad(t\ge s).
\]
For the exact equation on the same clocks, the eventual value of \(W\) is also \(p\).
\end{corollary}

\begin{proof}
Nesting gives the unique \(p\). By Theorem~\ref{thm:splitting}(1) the orbit enters \(\mathcal R_p\setminus\{0\}\) and avoids the nonzero part of every lower sublevel.
Write \(x_s=z_s+y_s\) in \(\mathcal E_p(s)\oplus\mathcal F_p(s)\).
Since \(x_s,y_s\in\mathcal F_{p-2}(s)\) and \(x_s\notin\mathcal F_p(s)\), we have \(0\ne z_s\in\mathcal B_p(s)\).
The estimate follows from \eqref{eq:expsep}, and the assertion about \(W\) from the exact version of \eqref{eq:identified}.
\end{proof}

\subsection{All levels for the exact equation}

For \eqref{eq:lin} satisfying \eqref{eq:gate} we may take \(C_j=c_j,\ E=0,\ \xi_j=\eta_j\).
Then \eqref{eq:small} holds for every \(\nu>0\).
For each finite collection of levels, Theorem~\ref{thm:splitting} applies.
The resulting spaces have the following intrinsic description.

\begin{corollary}\label{cor:exact}
For the exact equations with \eqref{eq:gap} or identity clocks and the common modulus as in Theorem~\ref{thm:robust}, the splittings exist simultaneously for all \(p\in\Pset\).
The histories in \(\mathcal E_p(s)\) are exactly those of entire solutions with \(W\le p\) everywhere.
The histories in \(\mathcal F_p(s)\) are exactly those with \(A(s)=0\) or with \(W(t)>p\) at every \(t\ge s\).
In particular, for \(A(s)>0\),
\[
  \lim_{t\to\infty}\ee^{\sigma(t-s)}\norm{x_t}=0\ \text{for every }\sigma>0
     \quad\Longleftrightarrow\quad
  W(t)=\infty\ \text{for every }t\ge s .
\]
\end{corollary}

\begin{proof}
Fix \(p\) and choose \(P\ge p\) in the construction.
For any exact solution, a nonzero point at the end of a \(V\)-plateau of length \(D\) has \(V=W\) by the proof of \eqref{eq:identified}.
On a nontrivial entire solution with \(V\le p\), this applies throughout a sufficiently early half-line, since there are only finitely many levels below \(p\).
Thus \(W\le p\) everywhere by nonincrease.
Conversely, \(W\le p\) on an entire solution implies \eqref{eq:slack} at every time by starting sufficiently far back, and hence membership in \(E_p^\rho\) everywhere. This proves the characterization of \(\mathcal E_p\).

With \(A(s)>0\), if \(W\) ever falls to \(p\) or below, the same estimate gives nonzero membership in \(E_p^\rho\) at all sufficiently late times.
If instead there is entry into \(\mathcal R_p\setminus\{0\}\), \(V\) eventually stabilizes and \(W=V\le p\) thereafter.
A history with \(A(s)=0\) leads to zero after time \(r\) and so cannot enter the nonzero cone, by Theorem~\ref{thm:robust}(2).
This proves the characterization of \(\mathcal F_p\).
In particular, all these spaces are independent of the auxiliary choices, including the number of levels.

If \(W(t)\) remains infinite, the solution belongs to \(\mathcal F_P\) for the construction with any prescribed \(\lambda>0\).
Now use \eqref{eq:fastest}. If \(W\) is ever finite, \eqref{eq:inverse} precludes such decay when \(A(s)>0\).
\end{proof}

\subsection{Periodic coefficients}

Ivanov and Lani-Wayda \cite[Proposition 2.10(a)--(c), pp.~13--14]{ILW} give the spectral ordering for the constant-coefficient negative cycle as a specialization of the Floquet theory of Mallet-Paret and Sell \cite{MPS1}.
For the scalar unit-delay equation with periodic coefficients see \cite[Theorem 5.1]{MPN}.
Here the subspaces come from the histories on the original intervals of all senders.

Suppose all data of the linear equation, including the offsets \(t-\xi_j(t)\), the nominal delays and the envelopes, have period \(T>0\).
For each \(s\) the monodromy operator is \(M_s=U(s+T,s)\).
Some power of \(M_s\) is compact by \eqref{eq:globalbound} and Arzel\`a--Ascoli, taking the elapsed time at least \(r\).
We take spectra after complexification, and count nonzero eigenvalues with algebraic multiplicity.

\begin{corollary}\label{cor:floquet}
Under the assumptions of Theorem~\ref{thm:splitting}, the leading \(k_p\) multipliers are the eigenvalues of \(M_s|_{\mathcal E_p(s)}\).
They are nonzero and of strictly larger modulus than any remaining spectral value.
The product of the multipliers on every nonzero \(\mathcal B_p(s)\) is positive.
The spectrum outside the leading \(k_P\) lies in \(\{|z|\le\ee^{-(\lambda+1)T}\}\).

For an exact periodic system with \(H(t)<t\) for all \(t\), the nonzero spectrum consists of infinitely many multipliers. In nonincreasing order of modulus they satisfy
\begin{equation}\label{eq:float}
      |\lambda_{p+1}|>|\lambda_{p+2}|\qquad(p\in\Pset).
\end{equation}
There may be additional gaps within groups.
On the real space \(\mathcal B_p(s)\setminus\{0\}\) the explicit count is \(p\).
\end{corollary}

\begin{proof}
The characterizations in Theorem~\ref{thm:splitting}(1) imply \(T\)-periodicity of the spaces.
For each positive integer \(n\), exponential separation gives
\[
 \norm{M_s^n|_{\mathcal F_p(s)}}\,
 \norm{(M_s^n|_{\mathcal E_p(s)})^{-1}}
                   \le C\ee^{-\alpha nT}.
\]
Taking \(n\)-th roots, the spectral radius on \(\mathcal F_p(s)\) is at most \(\ee^{-\alpha T}\) times the smallest modulus on \(\mathcal E_p(s)\), by the spectral radius formula. Complexification changes the bounds at most by fixed factors.
Together with \eqref{eq:fastest} this proves the spectral bounds.
To check the sign, choose a real basis of \(\mathcal E_p(s)\).
The determinant of \(Q_p(v)U(v,s)\) on this basis is continuous and nonzero for \(s\le v\le s+T\), by \eqref{eq:momentbound}.
Since \(Q_p(s+T)=Q_p(s)\), the quotient of its final and initial determinants is \(\det(M_s|_{\mathcal E_p(s)})>0\).
Taking ratios for successive levels proves the sign assertion.

For an exact periodic system the positive continuous periodic function \(t-H(t)\) has a positive minimum. The clocks and their inverses have a common modulus by periodicity of their offsets.
We may therefore take \(p_*\) and \(\lambda\) arbitrarily large in Theorem~\ref{thm:robust}, keeping the system fixed. Corollary~\ref{cor:exact} identifies the spaces for every such choice.
Since \(k_p=p+1\), this proves \eqref{eq:float} and exhausts the nonzero spectrum.
On \(\mathcal B_p\) use Theorem~\ref{thm:splitting}(3) and the exact version of \eqref{eq:identified}.
\end{proof}

\input{individual}

\input{all-histories}

\input{nonperiodic}

%% file: endpoint.tex
\subsection{An index determined by the current delays}\label{subsec:common}

Construction~\ref{con:reach} uses the given nominal clocks and envelopes.
When the delays are themselves observable functions of the history, it is useful to have a single function of the current delays and the history, valid for every continuation of the clocks.
The extra requirement for such a construction is the ability to join nearby delay vectors.

Fix \(L_c>1\) and let
\[
 \mathcal D_a=\{d\in[0,r]^m:\max_j d_j\ge a\}.
\]
Allow all nominal delay paths \(d(t)\in\mathcal D_a\) whose clocks satisfy
\begin{equation}\label{eq:bi}
 L_c^{-1}(v-u)\le\eta_j(v)-\eta_j(u)\le L_c(v-u)\qquad(u<v).
\end{equation}
Assume \eqref{eq:coeff}, \(|\xi_j-\eta_j|\le\nu,\ t-r\le\xi_j(t)\le t\) and
\begin{equation}\label{eq:point}
 c_j(t)d_j(t)\le\nu/L_c,\qquad
             |e_i(t)|\le\min\{M,\nu/r\}\norm{x_t}.
\end{equation}
These data meet the previous hypotheses. Indeed \(H(t)\le\eta_j(t)\) for each \(j\), so \eqref{eq:gap} holds.
Use \(C_j(t)=\min\{M,\nu/(L_c d_j(t))\}\) with value \(M\) at zero delay.
For \(\eta_j(t)\le u\le t\),
\[
 d_j(u)\ge u-\eta_j(t)+(t-u)/L_c\ge d_j(t)/L_c .
\]
Hence \(\int_{\eta_j(t)}^t C_j\le\nu\). The constant error envelope in \eqref{eq:point} also satisfies \eqref{eq:small}.

\begin{proposition}\label{prop:common}
Under these assumptions the conclusions of Theorem~\ref{thm:robust} and Proposition~\ref{prop:rank} hold for one function
\[
                  V(t,\phi)=\mathcal V(d(t),\phi)
\]
common to all the paths, with constants uniform for sufficiently small \(\nu>0\).
The sublevels of \(\mathcal V\) are closed in \(\mathcal D_a\times\X\), and local constancy at the end of a plateau holds in this product.
The identification \eqref{eq:identified} holds with this index as well.
\end{proposition}

\begin{proof}
Both tests in Definition~\ref{def:tests} use only the delay vector at the observation time. We take the closure in \(\mathcal D_a\times\X\) of all pairs \((d(t),x_t)\) in \eqref{eq:reachable}, now allowing every path satisfying \eqref{eq:bi} and \eqref{eq:point}. Any finite delay path can be extended by constant delays at either end.
The return and lower bounds of Lemma~\ref{lem:restart} are uniform over this family. Concatenation of paths with matching delay vectors preserves \eqref{eq:bi} by addition of increments and preserves \eqref{eq:point}.

For passage to the closure, suppose reachable pairs \((d_n,\phi_n)\) converge to \((d,\phi)\).
Join \(d_n\) to \(d\) by a straight segment to their componentwise maximum and a straight segment from there to \(d\), using slopes of absolute value at most \(1-1/L_c\) in each coordinate. The duration can be taken at most \(2|d_n-d|/(1-1/L_c)\).
On each segment the vector dominates one of its endpoints in \(\mathcal D_a\), and \eqref{eq:bi} holds.
During this short connection we set the reverse coefficients and errors equal to zero.
The resulting histories still converge to \(\phi\), by \eqref{eq:globalbound} and uniform convergence of the initial histories.
We can now append the prescribed continuation with identical controls and delays in elapsed time. By Gronwall's inequality the solutions converge uniformly on compact intervals of elapsed time.

Thus the argument of Lemma~\ref{lem:invariant} gives invariance, \eqref{eq:lower} and a return to the closed second test within \(L\) after the connection. For the latter, take the first return at or after its endpoint before passing to the limit.
The record argument is unchanged.
The proof of \eqref{eq:identified} uses only this return, uniform compactness as \(\nu\to0\) and the two tests. In the product topology the same interior and closed-set argument gives local constancy.
Finally the proof of Proposition~\ref{prop:rank} allows varying paths throughout, and all moments depend only on \(d(t)\) and the history.
\end{proof}

%% file: individual.tex
\subsection{A spectral test for an individual periodic equation}\label{sub:individual}

The preceding results use bounds on the coefficients of a whole family of equations.
Suppose instead that we know the Floquet spaces of one periodic equation.
We can then characterize existence of a periodic homogeneous index with closed sublevels, and also decide when the drop property persists under small perturbations.

Fix \eqref{eq:lin} with \(T\)-periodic coefficients satisfying \eqref{eq:coeff} and continuous \(T\)-periodic delays in \([0,r]\).
Here we impose neither \eqref{eq:small} nor any monotonicity of \(\eta_j\).
Write \(U(t,s)\) for this fixed evolution and \(M_s=U(s+T,s)\).
Let \(\rho_1>\cdots>\rho_q\ge1\) be the distinct moduli of its multipliers of modulus at least one, a finite list since a power of \(M_s\) is compact.
For each \(\rho_j\) let
\[
 \begin{aligned}
   K_j(s)&=\text{real span of the real and imaginary parts of eigenvectors},\\
   G_j(s)&=\text{real span of the real and imaginary parts of generalized eigenvectors},
 \end{aligned}
\]
using all eigenvalues of \(M_s\) of that modulus.
For either family \(D_j=K_j\) or \(D_j=G_j\), consider the condition
\begin{equation}\label{eq:spectraltest}
  D_j(s)\cap\ker\pi_i^\eta(s)=\{0\}
       \quad(0\le s\le T,\ 1\le j\le q,\ 0\le i\le N).
\end{equation}
In particular the dimension of each space tested must be at most two.

Call an index homogeneous if it is invariant under multiplication of the history by any nonzero real scalar.
We will compare the fixed equation with all solutions of \eqref{eq:incl} having the \emph{same} \(a_i,b_i,c_i\) and satisfying
\begin{equation}\label{eq:spectralpert}
 |\xi_j(t)-\eta_j(t)|\le\nu,\qquad
 t-r\le\xi_j(t)\le t,\qquad |e_i(t)|\le\nu\norm{x_t}.
\end{equation}
In particular this allows perturbations of all row coefficients, since their changes can be included in \(e_i\).

\begin{mainthm}\label{thm:individual}
For this fixed periodic equation the following assertions hold.
\begin{enumerate}
\item A \(T\)-periodic homogeneous lower semicontinuous index satisfying \ref{v:mono}--\ref{v:drop} exists if and only if \eqref{eq:spectraltest} holds for \(K_j\).
It can be chosen with finitely many finite values and the lower bound of Theorem~\ref{thm:robust}(2).
\item One can in addition require local constancy at every nonzero endpoint of a sufficiently long finite plateau, as in Theorem~\ref{thm:robust}(3), if and only if \eqref{eq:spectraltest} holds for \(G_j\).
In this case one such index works simultaneously for \eqref{eq:spectralpert} for all sufficiently small \(\nu>0\).
It retains the bounds in \textup{(1)} and has uniform separation \eqref{eq:separation} on these plateaux.
If the test for \(G_j\) fails, arbitrarily small periodic linear perturbations acting on the history, with the clocks unchanged, preclude even \ref{v:mono}--\ref{v:drop} alone. Their periods may be multiples of \(T\).
\end{enumerate}
For constant data the indices in both assertions can be taken time independent.
\end{mainthm}

We give the details, since the distinction between ordinary and generalized eigenspaces depends on the regularity required of the index.
The sufficiency proof in part~\textup{(2)} uses separation of growth rates to construct cones.
For a \(C^1\) map on a Banach space, Tere\v{s}\v{c}\'ak \cite[Theorem C, pp.~8--9]{Ter} assumes that a continuous family of compact linear operators represents differences of the map on a compact invariant set. The operators must satisfy his cone and transversality conditions.
His result applies to maps sufficiently close in \(C^1\) on a prescribed neighbourhood of the invariant set.
If the closure of a forward orbit stays in that neighbourhood, its omega-limit set embeds in \(\R^d\), where \(d\) is the codimension of the subspace in the transversality condition.
For persistence of exponential separation in linear cocycles see \cite[\S3, Main Theorem]{FengP}.
In \eqref{eq:spectralpert} the delayed evaluations need not be close in operator norm on~\(\X\).

\begin{proof}
We first collect the spectral facts used in both parts.
Let \(P_j(s)\) denote the real spectral projection onto \(G_j(s)\), and put
\[
  P_{\le j}(s)=\sum_{l=1}^jP_l(s),\quad
  E_j(s)=\operatorname{ran}P_{\le j}(s),\quad F_j(s)=\ker P_{\le j}(s)
\]
with \(P_{\le0}=0\).
For \(0\le s\le T\) the maps \(A_s=U(s,0),\ B_s=U(T,s)\) satisfy
\(M_0=B_sA_s,\ M_s=A_sB_s\).
They intertwine the two monodromies and give bijections of the corresponding nonzero generalized eigenspaces. Indeed both compositions are invertible on these spaces.
The nonzero spectra coincide and
\begin{equation}\label{eq:phaseproj}
               P_j(s)=A_s (M_0|_{G_j(0)})^{-1}P_j(0)B_s .
\end{equation}
This follows by intertwining the resolvents and integrating around the selected eigenvalues, then using \(A_s B_s=M_s\).
The maps \(A_s,B_s\) are strongly continuous by the integral equation and continuous dependence, using translation in \(L^1\) for the coefficients.
Thus the projections are strongly continuous, periodic and uniformly bounded. In particular \((s,\phi)\mapsto P_j(s)\phi\) is continuous.
The unit spheres of \(K_j(s)\) and \(G_j(s)\), together with their phases in \([0,T]\), form compact sets, by applying \(A_s\) to bases at zero.
The evolution carries these spaces bijectively onto the corresponding spaces at later times, with uniformly bounded inverses on bounded time intervals.

On \(F_q\) the evolution decays exponentially, say with exponent \(-2\Lambda<0\).
Also, for each \(j\ge1\) there are \(C,\alpha>0\) with
\begin{equation}\label{eq:phasesep}
 \norm{U(t,s)|_{F_j(s)}}\,
 \norm{(U(t,s)|_{E_j(s)})^{-1}}\le C\ee^{-\alpha(t-s)} .
\end{equation}
At multiples of \(T\) starting at zero these assertions follow from the spectral radius formula, since the remaining moduli are strictly below \(1\) or \(\rho_j\), respectively.
Factor a general interval at the first and last intervening multiples of \(T\) and use boundedness over one period, including the inverse on \(E_q\).
Consequently every entire solution with \(|x(t)|=O(\ee^{-\Lambda t})\) as \(t\to-\infty\) lies in \(E_q(t)\) at every time. Indeed its projection onto \(F_q\) is zero by propagation from the distant past.

A last fact concerns a nonzero \(\phi\in G_j(s)\).
For some integer \(h\ge0\), some \(0\ne v\in K_j(s)\) and a sequence \(n\to\infty\),
\begin{equation}\label{eq:twolimits}
               \frac{M_s^{\pm n}\phi}{(\pm n)^h\rho_j^{\pm n}}\longrightarrow v
\end{equation}
with both signs along the same sequence. Negative powers here and below are taken on \(G_j(s)\).
To see this, take \(n\) with all phases \((\lambda'/\rho_j)^n\to1\) for the eigenvalues \(\lambda'\) of modulus \(\rho_j\), by simultaneous approximation on a finite torus.
On each generalized eigenspace write \(M_s=\lambda'(I+N')\) with \(N'\) nilpotent.
Use the finite binomial expansion of \((I+N')^{\pm n}\), taking the highest degree \(h\) occurring in the vector.
The leading vectors are eigenvectors and their sum is nonzero since the spaces form a direct sum.
For \(\phi\in K_j(s)\) one takes \(h=0,\ v=\phi\).

\partpf{1}
Suppose the stated index exists and \(0\ne\phi\in K_j(s)\).
The entire solution through \(\phi\) is bounded in the past since \(\rho_j\ge1\).
By \eqref{eq:twolimits}, homogeneity, periodicity and lower semicontinuity,
\[
       V(s,\phi)\le\liminf_n V(s+nT,M_s^n\phi)\le V(s,\phi).
\]
The value is finite and by nonincrease is constant on the forward trajectory.
Apply this also at every earlier point of the trajectory. By \ref{v:drop} no projection can vanish. This proves necessity.

Conversely, if \eqref{eq:spectraltest} holds for \(K_j\), compactness gives a lower bound \(2\gamma>0\) on all the projected norms on their unit spheres.
Use any \(\gamma>0\) if \(q=0\).
For a solution from \(x_s=\phi\) let \(n(s,\phi)\) be the supremum of the numbers of visits at times
\[
       t_1\ge s+r,\qquad t_{l+1}\ge t_l+r,\qquad
       \min_i|\pi_i^\eta(t_l)x_{t_l}|<\gamma\norm{x_{t_l}},
\]
including the empty sequence. Put \(V=p_0+2n\) on \(E_q(s)\) and \(V=\infty\) elsewhere, with \(E_0=\{0\}\).
The strict inequality persists at any fixed set of elapsed times under perturbation of \((s,\phi)\), and the graph of \(E_q\) is closed.
This gives lower semicontinuity. Periodicity and homogeneity are immediate.
By invariance of \(E_q\) and nonincrease of the count we have \ref{v:mono}.
At a nonzero history with an adjacent zero, prepend the current visit to any future sequence to obtain \ref{v:drop} with \(D=r\).
The lower bound follows from bounded inversion on \(E_q\).

Every backwards-bounded entire solution lies in \(E_q\).
We show that \(n\) is uniformly bounded there.
In fact, for a nonzero vector, outside a bounded number of periods the normalized trajectory stays close to the unit spheres of the ordinary groups.
The initial partial period contains at most \(1+T/r\) spaced visits. Thus we may start the estimate at phase zero.

Use complex Jordan coordinates on \(E_q(0)\).
Each coordinate of \(M_0^n\phi\) is \((\lambda')^n p(n)\) with \(p\) a polynomial of degree bounded by the dimension.
Omit identically zero coordinates.
Given \(\epsilon>0\), for all integers \(n\ge0\) farther than \(B\) from the real parts of \emph{all} roots of these polynomials one has
\[
                   \left|p(n+1)/p(n)-1\right|<\epsilon .
\]
Indeed each factor changes by a relative amount at most \(1/B\), so \(B\) can be chosen independently of \(\phi\).
The number of excluded integers is uniformly bounded, since the number and degrees of the polynomials are bounded.
At each remaining integer, on every Jordan block with matrix \(\lambda'(I+N')\), the coordinate maximum norm of \(N'\) applied to the current vector is at most \(\epsilon\) times the norm of that vector.
Consequently each nonzero group component, normalized separately, lies within \(O(\epsilon)\) of its ordinary eigenspace, by bounded inversion of \(N'\) on a complement of its kernel.
Conjugate coordinates give the same assertion in the real spaces.

Moreover, from \(n\) to \(n+1\) each nonzero group maximum in these coordinates changes by a factor between \((1-\epsilon)\rho_j\) and \((1+\epsilon)\rho_j\).
For sufficiently small \(\epsilon\), on each interval of remaining integers the ratio of two such maxima, larger modulus over smaller, increases at least geometrically.
It therefore lies in \([\epsilon,1/\epsilon]\) for a bounded number of integers.
Outside these further exceptions the largest component group dominates all the others by a factor of at least \(1/\epsilon\).
Thus the normalized history is within \(O(\epsilon)\) of a unit vector in some \(K_j(0)\).
For sufficiently small \(\epsilon\), the normalized observations throughout the following period are at least \(\gamma\), by the bound \(2\gamma\) there and bounded inversion over one period.
Each exceptional period admits at most \(1+T/r\) spaced visits.
This proves the uniform bound, including \ref{v:finite}.

\partpf{2}
We first prove the two necessity assertions, then construct a common index.

\step{1}{Local constancy}
Suppose the index in (1) also has the indicated local constancy.
For \(0\ne\phi\in G_j(s)\) use \eqref{eq:twolimits}.
The limiting vector \(v\) has a constant finite index on its whole orbit by (1).
Hence the index is locally constant at \((s,v)\).
By periodicity and homogeneity, at both \(s-nT\) and \(s+nT\) on the orbit of \(\phi\) the index equals \(V(s,v)\) for large \(n\) in this sequence.
Monotonicity gives this value on the entire orbit, so \ref{v:drop} gives \eqref{eq:spectraltest} for \(G_j\).

\step{2}{Repeating a segment under arbitrarily small perturbations}
Suppose \(\pi_i^\eta(s)\phi=0\) for \(0\ne\phi\in G_j(s)\).
Translate \(s\) to zero and let \(x\) be the entire solution through \(\phi\) in this group.
For the sequence in \eqref{eq:twolimits} put \(b=nT>2r\),
\(A=(-1)^h\rho_j^{2n}\) and \(D_n=n^h\rho_j^n\).
The two solutions \(x(t)\) and \(A x(t-2b)\) have histories at \(b\) which, after division by \(D_n\), tend to the same \(v\ne0\).
On \([b,b+2r]\) the two normalized trajectories converge in elapsed time to the solution from \(v\), including histories. The history norms of this limit are bounded below by a positive constant there by invertibility on the group.

On \([-b+r,b]\) put \(y=x\). On the next interval \([b,b+r]\) put
\[
        y(t)=(1-\chi(t-b))x(t)+\chi(t-b)A x(t-2b)
\]
with \(\chi\) smooth, zero near \(0\), one near \(r\), and \(0\le\chi\le1\).
Extend by \(y(t+2b)=A y(t)\).
Then \(y\) is continuous and locally absolutely continuous, and its residual \(e\) in \eqref{eq:incl} with \(\xi=\eta\) vanishes outside \([b,b+2r]+2b\Z\).
On \([b,b+2r]\),
\[
           \operatorname*{ess\,sup}|e|=o(D_n),\qquad
           \inf_{b\le t\le b+2r}\norm{y_t}\ge cD_n
\]
for some \(c>0\).
Indeed the two trajectories differ by \(o(D_n)\) on the required histories.
Their derivatives differ by \(o(D_n)\) almost everywhere by the equation, and the cutoff derivative contributes at most \(\norm{\chi'}_\infty\) times the same difference bound.

This residual can be realized by a linear perturbation on the history. On \([b,b+2r]\) use
\[
 \ell(t)\psi=e(t)
       \frac{\int_{-r}^0 y(t+u)\cdot\psi(u)\dif u}
            {\int_{-r}^0 y(t+u)\cdot y(t+u)\dif u},
\]
zero off this interval in one period and extended \(2b\)-periodically.
The denominator divided by \(D_n^2\) stays uniformly positive by convergence to the nonzero limiting histories. Thus \(\norm{\ell(t)}=o(1)\) uniformly up to null sets.
The equality \(\ell(t)y_t=e(t)\) holds also on every translated interval.
If the coefficients are continuous, \(\ell\) can be taken continuous, since the residual is continuous and zero at the ends.
As \(|A|\ge1\), the solution \(y\) is backwards bounded.
Its nonzero history at zero is \(\phi\), and its adjacent zero repeats every \(2b\). This contradicts \ref{v:mono}--\ref{v:drop} for the perturbed equation.

If the test for \(K_j\) holds, we can even change just \(a_i,b_i\) in the original rows.
In fact the limiting histories on the joining interval belong to \(K_j\).
Thus each pair \((u_i,v_i)=(y^i(t),\delta_i y^{i+1}(\eta_{i+1}(t)))\) has norm at least \(c'D_n\) on \([b,b+2r]\) for some \(c'>0\).
Add \(e_i(t)(u_i,v_i)/(u_i^2+v_i^2)\) to \((a_i,b_i)\) there and extend as before.
The changes are uniformly small and preserve strict positivity of \(b_i\).

\step{3}{Tests based on the spectral projections}
Assume \eqref{eq:spectraltest} for \(G_j\) and for now take \(q\ge1\).
Let \(c>0\) bound all the projected norms below on the unit spheres of \(G_j(s)\).
Choose \(0<\epsilon<1/(4q)\) so small that
\(c(1-q\epsilon)-q\epsilon>c/2\).
For \(1\le j\le q\) let \(S_j(s)\) consist of zero and all histories passing the tests
\begin{equation}\label{eq:spectralstart}
   \max_{l\le j}\norm{P_l(s)\widehat\phi}\ge\epsilon,\qquad
       \dist(\widehat\phi,\mathcal L_K)\le\theta ,
\end{equation}
where \(K\) will be large and \(\theta>0\) small.
We take \(0<\nu\le1\) in \eqref{eq:spectralpert}, so \eqref{eq:globalbound} holds.

There are \(L>2r,\ K,\theta,\nu>0\) and \(b_0>0\) such that all solutions of \eqref{eq:spectralpert} from \(0\ne x_s\in S_j(s)\) satisfy
\begin{align}
 \norm{P_{\le j}(s+h)x_{s+h}}&\ge b_0\norm{x_s}
                                       &&(0\le h\le 2L),\label{eq:spectralbridge}\\
 \norm{(I-P_{\le j}(s+h))\widehat{x_{s+h}}}&\le\epsilon,\quad
          \Lip(\widehat{x_{s+h}})\le K/2
                                       &&(L\le h\le2L).\label{eq:spectralend}
\end{align}
To prove these estimates first consider the unperturbed equation and only the first test.
There is a uniform \(c_1>0\) with \(\norm{P_{\le j}(s)x_s}\ge c_1\epsilon\norm{x_s}\), by applying one of the bounded \(P_l(s)\).
For any fixed \(L\), bounded inversion over \(2L\) on \(E_j\) gives \eqref{eq:spectralbridge} with a positive constant.
By \eqref{eq:phasesep} the ratio of the norm in \(F_j\) to that in \(E_j\) at \(s+h\) is at most \(C'\ee^{-\alpha h}/\epsilon\).
Choose \(L\) so that the first bound in \eqref{eq:spectralend} holds with \(\epsilon/2\) even for \(h\ge L-2r\).
Over the last \(2r\) before each \(s+h,\ h\ge L\), the norm is therefore at most twice the norm of the projection onto \(E_j\).
Uniform boundedness of this projection and of the inverse over \(2r\) gives a constant \(K\) large enough that
\[
       4M\sup_{s+h-2r\le u\le s+h}|x(u)|\le (K/4)\norm{x_{s+h}} .
\]
Enlarge \(K\) to bound also four times the Lipschitz constants of all unit vectors in \(E_q(s)\), using the same inverse bound and the equation.

These strict estimates imply \eqref{eq:spectralbridge}--\eqref{eq:spectralend}, halving the lower constant, for all sufficiently small \(\theta,\nu>0\).
Otherwise let both parameters tend to zero and normalize the starts.
Their phases have a convergent subsequence and the initial histories are precompact by the second test.
The solutions converge along a subsequence on the fixed time interval to unperturbed solutions. As in Lemma~\ref{lem:compact}, this follows by uniform convergence of the delayed values, here using periodicity and translation in \(L^1\) for the fixed coefficients.
The first test persists by \eqref{eq:phaseproj}, and the Lipschitz bound follows from \eqref{eq:globalbound} and the strict estimate over the preceding \(2r\).
This contradicts failure of the asserted bounds.

\step{4}{The common index}
Use Construction~\ref{con:reach} with \(S_j(s)\) in place of \(E_p^\rho(s)\), level \(p=p_0+2(j-1)\) and duration at most \(L\).
The sublevels are nested by \eqref{eq:spectralstart}.
At time \(s+L\) condition \eqref{eq:spectralend} gives a return to \(S_j\), since the maximum in \eqref{eq:spectralstart} is at least \((1-\epsilon)/q>2\epsilon\).
We can iterate in steps of \(L\).
The proof of Lemma~\ref{lem:invariant} applies with this fixed return time and \eqref{eq:spectralbridge}, using boundedness of the projections to obtain a norm bound. For passage to the closure use the same elapsed controls for the arguments and errors, and \(L^1\) continuity of translations for \(a_i,b_i,c_i\).
This gives invariance and the lower bound on every bounded interval.
Moreover the sublevel at \(p\) contains \(E_j(s)\), by \eqref{eq:spectralstart}, and misses \(F_j(s)\) except at zero by \eqref{eq:spectralbridge} and \eqref{eq:globalbound}, including after closure.
Its rank is therefore \(\dim E_j(s)\).

At time \(L\) after entry into the sublevel, \eqref{eq:spectralend} holds for a nonzero solution. Indeed before closure the elapsed time from the starting test lies in \([L,2L]\), and both estimates pass to the limit.
The history is then interior to the graph of the test \(S_j\).
If the index still equals \(p\), it is outside the previous closed sublevel.
This gives local constancy and, since the second test in \eqref{eq:spectralstart} holds, every projection \(P_l\) with \(l<j\) has normalized norm less than \(\epsilon\).
The normalized history is consequently within \(q\epsilon\) of its \(G_j\) projection.
By the choice of \(\epsilon\), each nominal observation has norm at least \(c/2\) on this normalized history. For the actual observations use the Lipschitz bound in \eqref{eq:spectralend}, decreasing \(\nu\) to ensure \(K\nu/2<c/4\).

Finally consider a nonzero backwards-bounded entire solution.
It has arbitrarily early infinite records as in \eqref{eq:record}, with the exponent \(\Lambda>0\) fixed by the decay on \(F_q\).
For all sufficiently small \(\nu\), every such record lies in \(S_q\).
Indeed a sequence of failures with \(\nu\to0\), translated to the records and normalized by the current value, has a nonzero unperturbed entire limit by compactness and the record bound.
This limit lies in \(E_q\), strictly within both tests at the record, a contradiction.
This proves finiteness.
If \(q=0\) the same record argument precludes a nonzero backwards-bounded entire solution for all sufficiently small \(\nu\). Use value \(p_0\) at zero and \(\infty\) elsewhere.
All constructions preserve the period, and for constant data the monodromy and projections are independent of phase and so are the constructed indices.
\end{proof}

The two tests in Theorem~\ref{thm:individual} can differ even with two components and constant positive gains.

\begin{example}\label{ex:triple}
Take \(d_1=d_2=1,\ \delta=-1,\ b_0=1,\ b_1=2,\ c_1=10,\ a_0=2,\ a_1=4\).
The characteristic function is
\[
       f(z)=(z-2)(z-4)-10\ee^{-z}+2\ee^{-2z}.
\]
It has a triple root at zero with \(f'''(0)=-6\), hence also a strictly positive root by its sign for large real \(z\).
For real \(y\ne0\),
\[
 |(\ii y-2)(\ii y-4)|^2=64+20y^2+y^4
       >64+40(1-\cos y)=|10\ee^{-\ii y}-2\ee^{-2\ii y}|^2 .
\]
Multiplying both delayed terms in \(f\) by a common factor in \([0,1)\) gives exactly two roots in the open right half-plane, counted with multiplicity, by Rouch\'e's theorem on a sufficiently large half-disk.
At factor one there can be at most two there, since any finite selection would persist with multiplicities on small enclosing circles.
The strictly positive root thus precludes any nonreal pair in that half-plane.
Consequently all roots in the closed right half-plane are real.

For a constant equation the eigenvectors of the time-\(T\) map for nonzero multipliers are spanned by characteristic modes with those multipliers.
Indeed on each such finite-dimensional eigenspace the commuting operators \(U(t,0)\) form a continuous matrix semigroup \(\ee^{tG}\).
Since \(\ee^{TG}\) is scalar there, \(G\) is diagonalizable. Each of its eigenvectors gives an exponential solution, as is seen by evaluating the histories at zero and recovering their past values by translation.
In this example the nonnegative real roots give distinct multipliers and each real eigenspace is a line, since row zero determines the second amplitude from the first.
Both observations are injective on each line, by their use of the current or delayed first component.
Yet \(G_j\) for modulus one contains three independent histories.
Differentiate
\[
         x^0(t)=\ee^{zt},\qquad x^1(t)=(z-2)\ee^{z(t+1)}
\]
at zero to orders \(0,1,2\). The residual in row 1 is \(\ee^{z(t+1)} f(z)\), so these derivatives are solutions and their first coordinates are \(1,t,t^2\).
Thus only the first test holds.

Even constant perturbations can destroy \ref{v:mono}--\ref{v:drop} here.
For small \(\omega>0\) choose
\[
 c_1=\frac{\omega^2+2(1-\cos 2\omega)}{1-\cos\omega},\quad
 a_0+a_1=\frac{c_1\sin\omega-2\sin 2\omega}{\omega},\quad
 a_0a_1=c_1-2.
\]
The three right sides tend to \(10,6,8\), respectively, so real diagonals can be chosen near \(2,4\).
Substitution gives roots \(0,\pm\ii\omega\).
Take \(x^0(t)=1-\cos(\omega t)\) and \(x^1(t)=(x^0)'(t+1)-a_0x^0(t+1)\).
The adjacent zero in row zero repeats every \(2\pi/\omega\).
\end{example}

%% file: all-histories.tex
\subsection{Indices finite on every history}\label{sub:all}

Even when all bounded entire solutions are zero, a rapidly decaying solution with recurrent adjacent zeros precludes finiteness everywhere.
To treat this requirement, we keep the periodic hypotheses of Section~\ref{sub:individual} and include \emph{all} nonzero multiplier moduli
\(\rho_1>\rho_2>\cdots>0\) in the definitions of \(K_j,G_j,P_j,P_{\le j},E_j,F_j\).
The list may be finite or empty.
A solution from \(x_s=\phi\) is called small if
\(\ee^{\sigma t}\norm{x_t}\to0\) as \(t\to\infty\) for every \(\sigma>0\).
We consider the extinction condition
\begin{equation}\label{eq:extinction}
    \text{every small solution is identically zero for all sufficiently large times.}
\end{equation}
For constant equations we verify \eqref{eq:extinction} in Lemma~\ref{lem:smallauto}.

The following result allows the gap between successive growth rates to tend to zero.
We ask for a \(T\)-periodic homogeneous lower semicontinuous index, finite everywhere and satisfying \ref{v:mono} and \ref{v:drop}.

\begin{theorem}\label{thm:all}
Suppose \eqref{eq:extinction} holds.
\begin{enumerate}
\item Such an index exists if and only if \eqref{eq:spectraltest} holds for \(K_j\) at all nonzero moduli.
\item Such an index, locally constant at every nonzero end of a plateau of some fixed length \(D>0\), exists if and only if the same test holds for \(G_j\) at all nonzero moduli.
\end{enumerate}
In both cases one can require, for each finite \(p\), a number \(b_p>0\) such that
\begin{equation}\label{eq:allmargin}
 \begin{gathered}
 V(s,x_s)=V(s+D,x_{s+D})\le p,\qquad x_{s+D}\ne0\\
 \Longrightarrow\quad
 \norm{x_{s+D}}\ge b_p\norm{x_s},\qquad
 \min_i|\pi_i^\eta(s+D)x_{s+D}|\ge b_p\norm{x_{s+D}} .
 \end{gathered}
\end{equation}
The spectral tests are necessary even without \eqref{eq:extinction}. If the first estimate in \eqref{eq:allmargin} is required, then \eqref{eq:extinction} is also necessary.
For constant data both indices can be taken time independent.
\end{theorem}

\begin{proof}
Necessity of the spectral tests follows from \eqref{eq:twolimits} exactly as in Theorem~\ref{thm:individual}(1) and Step~1 of its part~\textup{(2)}.
Finiteness is now given on the entire orbit even for \(\rho_j<1\).
Every solution eventually has a constant index, so iteration of the first estimate in \eqref{eq:allmargin} would prevent superexponential decay on any solution with \(x_t\ne0\) at every future time. Once \(x_t=0\), the solution is zero thereafter.

For sufficiency we first construct a common auxiliary integer using the gaps between successive moduli.
We then use ordinary or generalized eigenvectors to obtain the two indices.

\step{1}{A uniform time of extinction}
At phase \(s\) the small solutions start precisely on
\[
                  \mathcal N(s)=\bigcap_j\ker P_j(s).
\]
Indeed the spectral radius on the joint kernel is zero, and on every single \(G_j\) the inverse grows at most exponentially in elapsed time.
Use the spectral radius formula at period multiples and boundedness over one period.
The graph of \(\mathcal N\) is closed by \eqref{eq:phaseproj}.
By \eqref{eq:extinction}, \(\mathcal N(0)=\bigcup_{n\ge1}\ker M_0^n\).
By the Baire category theorem one of these closed subspaces equals \(\mathcal N(0)\).
Evolving to the next multiple of \(T\) first, we obtain \(D\ge r\) with
\begin{equation}\label{eq:nkernel}
          \ker U(s+D,s)=\mathcal N(s)\qquad(s\in\R).
\end{equation}
Outside \(\mathcal N\) every forward history stays outside \(\mathcal N\), by invertibility on the nonzero spectral groups.

\step{2}{Decreasing ratios}
For each \(j\) choose
\[
         T^{-1}\log\rho_{j+1}<\alpha_j<\beta_j<T^{-1}\log\rho_j,
         \qquad g_j=\beta_j-\alpha_j ,
\]
using \(-\infty\) for the first bound if there is no successor.
For \(f\in F_j(s),\ e\in E_j(s)\) put
\[
 \begin{aligned}
  N_j^-(s,f)&=\sup_{h\ge0}\ee^{-\alpha_j h}\norm{U(s+h,s)f},\\
  N_j^+(s,e)&=\sup_{h\ge0}\ee^{\beta_j h}\norm{U(s-h,s)e}.
 \end{aligned}
\]
The backward map in the second line is the inverse on the leading spaces.
These are continuous periodic norms, uniformly equivalent for fixed \(j\) to the initial norm.
Indeed, as in \eqref{eq:phasesep}, the spectral radius formula with rates strictly inside the gaps gives exponential bounds tending to zero for the weighted terms, uniformly on unit balls.
On bounded time intervals the terms are jointly continuous by strong continuity and, for the inverse, continuous dependence of finite bases.
For \(\phi\notin\mathcal N(s)\) define
\[
  R_j(s,\phi)=\frac{N_j^-(s,(I-P_{\le j}(s))\phi)}
                    {N_j^+(s,P_{\le j}(s)\phi)} .
\]
This ratio is continuous with value \(\infty\) at a zero denominator.
The numerator at \(s+h\) is at most \(\ee^{\alpha_j h}\) times its initial value, and the denominator is at least \(\ee^{\beta_j h}\) times its initial value, by taking backward times at least \(h\). Thus
\begin{equation}\label{eq:ratio}
       R_j(s+h,x_{s+h})\le\ee^{-g_j h}R_j(s,x_s)\qquad(h\ge0).
\end{equation}

\step{3}{An integer for each gap}
Choose \(0<\zeta_j<1/8\), to be specified for part~\textup{(2)}.
For unit histories, choose \(0<l_j<1<u_j\) so that
\begin{equation}\label{eq:cutratio}
 \begin{aligned}
       R_j\le l_j&\ \Longrightarrow\ \norm{(I-P_{\le j})\phi}<\zeta_j ,\\
       R_j>u_j&\ \Longrightarrow\ \norm{P_{\le j}\phi}<\zeta_{j+1}
                                           &&\text{if \(j+1\) exists}.
 \end{aligned}
\end{equation}
This is possible by norm equivalence and the boundedness of each projection.
For \(0<v<\infty\) define
\[
 C_j(v)=\max\left(0,\left\lceil\frac{2\log(v/l_j)}{g_jD}\right\rceil\right),
 \qquad C_j(0)=0,\quad C_j(\infty)=\infty .
\]
Set \(a_1^*=0,\ a_{j+1}^*=a_j^*+1+C_j(u_j)\) whenever there is a successor.
Off \(\mathcal N\) put
\begin{equation}\label{eq:allindex}
       I(s,\phi)=p_0+2\min_j\bigl(a_j^*+C_j(R_j(s,\phi))\bigr).
\end{equation}
On \(\mathcal N\) put \(I=p_0\). This covers the empty list.
The minimum is finite since at least one ratio is finite.
Only finitely many \(j\) can contribute to a given finite sublevel. Hence \(I\) is lower semicontinuous by the closed graph of \(\mathcal N\) and lower semicontinuity of the ceiling function.
It is periodic, homogeneous and nonincreasing by \eqref{eq:ratio}.

If \(I(s,\phi)\le p\) off \(\mathcal N\), then for some \(j\) among a fixed finite number, \(R_j\) is bounded in terms of \(p\).
By norm equivalence \(\norm{P_{\le j}(s)\phi}\ge c_p\norm{\phi}\) for some \(c_p>0\).
Invertibility on \(E_j\) and boundedness of \(P_{\le j}\) give the first estimate of \eqref{eq:allmargin}.
They also give a positive lower bound on the same projected norm of the normalized terminal history, using boundedness of \(U\) over time \(D\).

Suppose \(I\) has equal values at \(s\) and \(s+D\) and \(x_{s+D}\ne0\).
By \eqref{eq:nkernel} let \(j\) minimize \eqref{eq:allindex} at \(s\).
It still minimizes at \(s+D\) and its term is unchanged.
In particular at the end
\begin{equation}\label{eq:localratio}
                   R_j<l_j,\qquad R_k>u_k\quad(k<j).
\end{equation}
Indeed if \(R_j\ge l_j\) there, \eqref{eq:ratio} gives a drop of at least two in \(C_j\).
If \(R_k\le u_k\) for some \(k<j\), then \(a_k^*+C_k(R_k)<a_j^*\).
At the endpoint, which lies off \(\mathcal N\), we have \(I=p_0+2a_j^*\).
Since \(I\) is lower semicontinuous and integer-valued, \(I\ge p_0+2a_j^*\) in a neighbourhood of the endpoint.
On a smaller neighbourhood off \(\mathcal N\), \(R_j<l_j\) persists, so \(C_j(R_j)=0\).
The \(j\)-th term in \eqref{eq:allindex} gives the reverse inequality, proving local constancy.

\partpf{1}
Assume the test for \(K_j\).
In the product of the phase circle and the unit sphere of \(\X\), let \(\mathcal K\) consist of the unit histories in any \(K_j(s)\) or in \(\mathcal N(s)\) at the indicated phase.
This set is closed. For a convergent sequence from groups with indices tending to infinity, each fixed \(P_j\) vanishes in the limit by joint continuity.
For a fixed group use compactness of its unit spheres over the phase circle.

Set
\[
 \mathcal O=\left\{(s,\phi):\phi\ne0,\quad
    \min_i|\pi_i^\eta(s)\widehat\phi|<
              \tfrac12\dist((s\bmod T,\widehat\phi),\mathcal K)\right\}
\]
using the sum of the circle and norm distances.
Take \(V=I+2n\), where \(n\) counts visits to this open set as in Theorem~\ref{thm:individual}(1), starting at least \(D\) after initialization and spaced at least \(D\) apart.
Any adjacent zero at a nonzero endpoint after time \(D\) gives a visit, by \eqref{eq:nkernel}, forward invariance off \(\mathcal N\), and the test for \(K_j\).
The same prepending argument proves \ref{v:drop}.

There are no visits from the kernel.
Otherwise let \(j\) be the first group with nonzero projection.
By \eqref{eq:ratio} the tail after group \(j\) is negligible relative to that projection.
Within this group the normalized trajectory approaches the unit spheres of \(K_j\).
Indeed the terms of highest degree in the binomial expansion used in \eqref{eq:twolimits} lie in \(K_j\).
After division by \(n^h\rho_j^n\) their sum has norm bounded below, since the phase rotations on the direct sum of eigenspaces have bounded inverses.
Between period multiples use bounded inversion over one period.
This compact set misses the closure of the visiting set on the phase and unit sphere.
Hence \(n\) is finite. It is nonincreasing and lower semicontinuous as before.

On a plateau as in \eqref{eq:allmargin}, both \(I\) and \(n\) have equal endpoint values.
The normalized endpoints for bounded \(p\) form a precompact family by the first estimate in \eqref{eq:allmargin}, \(D\ge r\), and the equation.
They stay outside \(\mathcal O\) and their limits are outside \(\mathcal N\), by the projected lower bound in Step~3.
A vanishing limiting observation would therefore give a unit vector in some \(K_j\) with that observation zero, a contradiction.

\partpf{2}
Assume the test for \(G_j\) and take \(V=I\).
For each \(j\) let \(\gamma_j>0\) be the minimum of the observed norms on the unit spheres of \(G_j\) over all phases and rows.
Choose \(\zeta_j<\gamma_j/8\).
By \eqref{eq:cutratio} and \eqref{eq:localratio} the normalized endpoint of a plateau is within \(2\zeta_j\) of its \(P_j\) projection.
Every observed norm is thus at least \(\gamma_j(1-2\zeta_j)-2\zeta_j\ge\gamma_j/2\).
Only finitely many \(j\) occur for bounded \(p\). This proves \eqref{eq:allmargin}, hence \ref{v:drop}, with local constancy by Step~3.
For constant data the constructions are independent of phase.
\end{proof}

%% file: nonperiodic.tex
\subsection{Existence tests without periodicity}\label{sub:nonperiodic}

When the equation is nonperiodic we still have a finite-dimensional space on which to test \ref{v:mono}--\ref{v:drop}.
In this setting the index may depend on absolute time.
We give a criterion in terms of the observations on that space and show that lower semicontinuity changes the answer.

Fix an individual equation \eqref{eq:lin} with \eqref{eq:coeff} and continuous delays in \([0,r]\), without assuming strictly increasing clocks.
Write \(U(t,s)\) for its solution operators and
\[
     \mathcal B(t)=\{x_t:x\text{ is an entire solution bounded in the past}\}.
\]
Here \(\mathcal B(t)\) includes all histories admitting a backwards-bounded extension, independently of the levels used in the spaces \(\mathcal B_p(t)\) of Theorem~\ref{thm:splitting}.
These are real vector spaces, with \(U(t,s)\mathcal B(s)=\mathcal B(t)\) for \(s\le t\).
Their dimensions have a common finite bound.
Indeed the \(U(u+r,u)\) map the history unit ball into a fixed bounded Lipschitz class by \eqref{eq:globalbound}, so their images can be covered by \(Q\) balls of radius \(1/2\), uniformly in \(u\).
Iterating this covering by linearity gives a cover by \(Q^n\) balls of radius \(2^{-n}\) of the histories at \(t\) of all solutions bounded by one up to \(t\).
If \(\mathcal B(t)\) contains \(d\) independent vectors we can scale them to come from such solutions.
Their absolutely convex hull is covered and contains a ball of positive radius in their span.
Each ball meeting the span is contained in a ball of twice the radius centred at a point of the span.
By \(d\)-dimensional volume comparison and passage to \(n\)-th roots, \(2^d\le Q\).

Choose \(s\) so late that \(\dim \mathcal B(t)\) is constant for \(t\ge s\), possible by monotonicity of the dimensions.
Write \(S\) for the unit sphere in \(\mathcal B(s)\).
For \(v\in S\) let \(n_\infty(v)\) be the supremum of the cardinalities of finite sets of times \(t\ge s\) at mutual distances at least \(r\) such that
\begin{equation}\label{eq:visittest}
                   \pi_i^\eta(t)U(t,s)v=0\quad\text{for some }i .
\end{equation}
Here the tested histories are nonzero by injectivity on \(\mathcal B(s)\).
The number \(n_\infty(v)\) can be infinite. The empty set is allowed.

\begin{theorem}\label{thm:nonperiodic}
For this equation the following criteria hold.
\begin{enumerate}
\item An index satisfying \ref{v:mono}--\ref{v:drop} exists if and only if \(n_\infty(v)<\infty\) for every \(v\in S\). It can then be chosen Borel measurable.
\item A lower semicontinuous index satisfying \ref{v:mono}--\ref{v:drop} exists if and only if \(S\) is a countable union of compact sets on each of which \(n_\infty\) is bounded.
Equivalently, in every nonempty closed subset of \(S\) there is a nonempty relatively open subset on which \(n_\infty\) is bounded.
\end{enumerate}
The indices in both assertions can be chosen homogeneous and with the prescribed parity. Neither criterion assumes homogeneity of a given index.
\end{theorem}

\begin{proof}
Suppose first that \ref{v:mono}--\ref{v:drop} hold with lookback \(D\).
With \(k=\lceil D/r\rceil\), split each ordered selection in \eqref{eq:visittest} into \(k\) subsequences by the position modulo \(k\).
Their spacings are at least \(D\).
Except possibly for the first time in each subsequence, all drops can be counted from \(s\) on.
Thus
\[
                         n_\infty(v)\le k\big(1+V(s,v)\big).
\]
Thus \(n_\infty\) is finite on \(S\). If \(V\) is lower semicontinuous, its finite sublevels at time \(s\), intersected with \(S\), give the required compact cover.

\partpf{1}
For an initial pair \((t,\phi)\) count the maximum number, allowing infinity, of visits to a nonzero history with an adjacent zero at times \(\ge t+r\), spaced at least \(r\) apart on its future solution.
Use \(p_0\) plus twice this count as the index.
Nonincrease follows by restricting the future. At a nonzero event one can prepend its time to any subsequent selection starting at least \(r\) later, proving \ref{v:drop} with \(D=r\).
On a backwards-bounded entire solution the count is finite because the part up to \(s\) is finite and the rest is bounded by \(n_\infty\) at the normalized history at \(s\), or zero if that history is zero.
For measurability, existence of a given finite number of visits is a countable union of closed conditions.
Bound the elapsed times by an integer and require the norms at the visits to be at least its reciprocal.
The times now range over a compact set, and the solution and observations are jointly continuous in initial time, history and elapsed time by the integral equation and translation continuity of the coefficients in local \(L^1\).
This gives the Borel assertion.

\partpf{2}
The compact covering condition implies the relative open set condition by Baire's theorem.
Conversely let \(O\) be the union of all open subsets of \(S\) covered by countably many compact sets of bounded \(n_\infty\), with a separate bound allowed for each set.
By second countability \(O\) has such a cover.
If \(S\setminus O\ne\varnothing\), take an open set meeting this complement on which \(n_\infty\) restricted to the complement is bounded.
It can be shrunk to a smaller open neighbourhood with closure in the first one.
The intersection of this closure with the complement is compact, giving a contradiction to the definition of \(O\).

With the compact cover, take nested symmetric compact sets \(C_n\) covering \(S\) with \(n_\infty\le n\) on \(C_n\).
Indeed at step \(n\) include those of the first \(n\) sets with bound at most \(n\), and their negatives.
Define \(A(v)=\min\{n\ge1:v\in C_n\}\).
This is a finite lower semicontinuous majorant on \(S\).
Extend it by homogeneity to \(\mathcal B(s)\setminus\{0\}\), by zero at zero and by infinity off \(\mathcal B(s)\).

For \(t\ge s\), let \(M(t,v)\) be the count in \eqref{eq:visittest} restricted to \([s,t]\).
It is upper semicontinuous in \((t,v)\), by compactness of the selection times on bounded intervals.
For nonzero histories define
\[
 B(t,\phi)=
 \begin{cases}
  A(U(s,t)\phi)+\lceil(s-t)/r\rceil,&t<s,\\
  A(v)-M(t,v),&t\ge s,\ \phi\in \mathcal B(t),\\
  \infty,&t\ge s,\ \phi\notin \mathcal B(t),
 \end{cases}
\]
where \(v\) is the normalized inverse image under \(U(t,s)|_{\mathcal B(s)}\).
Put \(B(t,0)=0\).
For \(t\ge s\) the spaces \(\mathcal B(t)\) have a continuous basis obtained by transporting one at \(s\).
Their graph is closed and the inverse coordinates vary continuously there, by finite dimensionality.
Consequently \(B\) is lower semicontinuous, also from the left at \(s\) since \(M(s,v)\ge0\).

Take \(V=p_0+2B\).
This is finite on the required trajectories.
For \(t<s\) the first term defining \(B\) is unchanged along any solution up to extinction, and the ceiling decreases by one over length \(r\).
For \(t\ge s\) the past count is nondecreasing and a current event can be appended to a selection ending by \(t-r\).
If \(t-r<s\le t\), the earlier ceiling is at least one.
Zero histories have zero future and histories in \(\mathcal B\) remain in \(\mathcal B\).
These facts give \ref{v:mono} and \ref{v:drop} with \(D=r\).
\end{proof}

The difference between the two criteria can occur for smooth coefficients and two strictly positive delays.
We construct a two-dimensional family of solutions in which each direction has finitely many adjacent zeros, with unbounded counts on every open arc.

\begin{example}\label{ex:nonperiodic}
Let \(m=2,\ \delta=-1,\ d_1=d=\pi/4,\ r=2d\), with \(d_2=\epsilon>0\) constant and sufficiently small.
We choose a smooth function \(\rho\) supported on \([-d/8,d/8]\), even, nonnegative, with maximum one attained only at zero.
The successive times \(t_j>2d\), to be specified below, will be spaced by at least \(2\pi\).
Let
\[
 \begin{gathered}
 \theta(0)=0,\qquad \theta'(t)=1-\sum_{j\ge1}\rho(t-t_j),\\
 P(t)=(\cos\theta(t),\sin\theta(t)),\qquad Q(t)=P(t+d)+P'(t+d).
 \end{gathered}
\]
We use \(P,Q\) as the rows of a two-column solution matrix.
The first equation holds with \(a_0=-1,\ b_0=1\).
Since \(d/2\le\Delta=\theta(t+d)-\theta(t)\le d\),
\[
              \det(P,Q)=\sin\Delta+\theta'(t+d)\cos\Delta\ge\sin(d/2).
\]
Here determinants use the displayed row vectors at time \(t\).
In particular \(\det(P(t-\epsilon),Q(t))\) also has a uniform positive lower bound.
Choose a sufficiently large fixed \(b_1>0\) and solve
\[
             c_1 P+a_1 Q= Q'+b_1P(t-\epsilon).
\]
The coefficients are smooth and bounded with \(c_1\) bounded away from zero, by taking the determinant with \(Q\).
These choices work uniformly for small \(\epsilon\).

For \(t\le0\) identify row vectors with complex numbers.
Then \(P(t)=\ee^{\ii t}\), \(Q(t)=\sqrt2\,\ii P(t)\), and the coefficients are constant.
At \(\epsilon=0\) the characteristic function is
\[
                  z(z+1)+\sqrt2\,\ee^{-dz}.
\]
Its only roots with \(\Re z\ge0\) are the simple pair \(\pm\ii\).
Indeed the modulus implies \(|\Im z|\le1\), with equality only on the imaginary axis.
For \(0<\Im z<1\) the sum of the two arguments of \(z,z+1\) and \(d\Im z\) is strictly between zero and \(\pi\).
There is no nonnegative real root, and differentiation gives simplicity.
For small \(\epsilon>0\) all roots in this half-plane remain in a fixed disk by the coefficient bounds.
The pair persists exactly by construction, and compactness and simplicity exclude any other roots there.
Thus the histories of backwards-bounded entire solutions at zero are precisely the span of the two columns.
Indeed extend the past coefficients constantly to the future and use the spectral decomposition in Section~\ref{sub:individual} and the finite-dimensional generator argument of Example~\ref{ex:triple}.
In detail, modes of multiplier modulus less than one are excluded by propagation from the past.
A generalized vector of a unit multiplier outside the ordinary spaces has unbounded backward iterates by \eqref{eq:twolimits}.
The ordinary spaces consist of characteristic modes as in Example~\ref{ex:triple}, and the first row fixes the second amplitude uniquely.
Returning to the given future, the two columns remain independent since \(\det(P,Q)>0\).
We may take \(s=0\) in Theorem~\ref{thm:nonperiodic}.

The row \(1\) observation is nonsingular at every time.
The row \(0\) observation has rows \(P(t),P(t)+P'(t)\) and determinant \(\theta'(t)\).
Its only singular times are \(t_j\), with kernel the line perpendicular to \(P(t_j)\).
Enumerate a countable dense set of distinct lines in the real projective line and prescribe the \(n\)-th line at \(n\) successive centres.
Since \(\theta(t_j)=t_j-(j-1/2)\int\rho\), each prescription fixes \(t_j\) modulo \(\pi\), consistent with all spacing conditions.
Every tail of the enumeration is dense, so the first criterion holds and the second fails.
The same example works if the delays vary independently after time \(2d\).
We may perturb each delay by a smooth function of compact support in \((2d,\infty)\) with sufficiently small \(C^2\) norm. Both delays then stay in \((0,r)\) and both clocks remain strictly increasing.
Replace \(Q\) by \((P+P')\circ\eta_1^{-1}\) and \(P(t-\epsilon)\) by \(P(\eta_2(t))\) in the coefficient formulas.
The determinant bounds persist by uniform continuity and the smallness of the changes to \(Q,Q'\).
The past is unchanged and the row \(0\) observation still has exactly the prescribed kernels.
\end{example}

%% file: morse.tex
\section{Morse sets for independent state-dependent delays}\label{sec:morse}

For comparison with the zero solution, the delays may depend strongly on the state.
We can follow the delays of the single trajectory being tested.
We apply the spectral groups of Section~\ref{sec:linear} to determine how the levels of the index fit together at zero.

The decomposition by constant index along complete orbits goes back to Mallet-Paret \cite{MP}.
For a constant-delay cycle see Garab \cite[Theorem 3.2]{G20}.
Bal\'azs, Garab and Rauscher \cite[Theorems 3.1 and 4.1]{BGR} give an abstract construction and an application to a unidirectional threshold delay.
They identify an estimate for earlier histories at bounded variation as the issue in extending that application \cite[\S4, Possible generalizations]{BGR}.
We prove a local contraction estimate on a finite interval of constant index. This gives the decomposition directly, including for a period map and for the common index of Proposition~\ref{prop:common}.

\subsection{Single-trajectory hypotheses}

Consider a continuous evolution on histories with period \(T>0\), and let \(G\) be its period map at phase zero.
Let \(\mathcal A\) be compact with \(G\mathcal A=\mathcal A\) and containing the zero solution.
For an autonomous semiflow take a compact invariant set and any \(T>0\).
Every point lies on a complete orbit in this set, by successive choices of preimages.
All intermediate histories at phases in \([0,T]\) form a compact family together with their phases, by continuity.
We do not assume uniqueness backwards.

Suppose that on this family the equation has the form \eqref{eq:lin}, with \(a_i,b_i,c_i,d_j\) continuous functions of phase and history, satisfying \eqref{eq:coeff} and \(0\le d_j\le r\).
Thus along a single solution \(x\), \(\eta_j(t)=t-d_j(t,x_t)\).
Assume \(\max_j d_j\ge a>0\) on the family.
Use either of the following hypotheses, with the indicated index \(I(t,x_t)\).
\begin{enumerate}[label=\textup{(\Alph*)},ref=\textup{(\Alph*)}]
\item\label{m:exact} The clocks along every complete solution are strictly increasing and \eqref{eq:gate} holds.
Use the explicit count \(W(t,x_t)\) with the delays of \(x\).
\item\label{m:weak} The clocks along every complete solution satisfy \eqref{eq:bi} and the coefficients satisfy \eqref{eq:point} with \(e_i=0\) and \(\nu\) as in Proposition~\ref{prop:common}.
Use \(\mathcal V(d(t,x_t),x_t)\).
\end{enumerate}
For brevity set \(I(X)=I(0,X)\) at the sampling phase.

For example, \eqref{eq:source} admits this representation when \(f^i\) is \(C^1\) in the state arguments, vanishes at zero, is nondecreasing in the predecessor, and the signed feedback condition of \cite[(H2)]{BG} holds when predecessor and self are zero.
Indeed, for predecessor \(p\), self \(u\) and delayed value \(v\), write the two differences
\[
 f^i(t,p,u,v)-f^i(t,0,u,v),\qquad f^i(t,0,u,v)-f^i(t,0,0,v)
\]
as \(c_ip,\ a_i u\) by integrating the respective partial derivatives.
Use \(b_i=\delta_i f^i(t,0,0,v)/v\), extended continuously at \(v=0\), omitting the predecessor in row zero.
Compactness gives the bounds when the derivatives are continuous in all arguments.
One still needs \ref{m:exact} or \ref{m:weak}.
With given time-periodic delays and the derivative signs of Section~\ref{sec:app} one can equally translate a prescribed periodic solution to zero by subtraction.

We first establish the bounds and continuity facts needed for compactness near zero.

\begin{lemma}\label{lem:morsebounds}
Under \ref{m:exact} or \ref{m:weak}, the index on every nontrivial complete trajectory through \(\mathcal A\) is nonincreasing and bounded by one common \(P\in\Pset\).
The histories never vanish, and for each \(B>0\) there is \(c_B>0\) such that
\begin{equation}\label{eq:singlelower}
           \norm{x_{t+h}}\ge c_B\norm{x_t}\qquad(0\le h\le B).
\end{equation}
For complete trajectories converging on compact intervals to a nontrivial complete trajectory, the indices agree with the limiting indices at each fixed sufficiently early or sufficiently late time, eventually in the sequence.
\end{lemma}

\begin{proof}
In \ref{m:weak} this follows from Theorem~\ref{thm:robust} and Proposition~\ref{prop:common}.
Indeed the limiting trajectory has constant index on each of two half-lines, with possibly different values.
Local constancy applies at times sufficiently far along either half-line.

In \ref{m:exact} the clocks and inverses have a common modulus.
To see this, arbitrary time translates of the trajectories admit convergent subsequences on compact intervals, also taking limits of their phases. This follows by compactness of the intermediate histories and continuity of the evolution, or by passing through successive integer periods.
The limit is again a complete trajectory with the corresponding phase shift. The clock offsets converge on compact intervals by continuity.
Every limiting clock is strictly increasing. Thus increments over any fixed positive length have a uniform positive lower bound, since otherwise translation and a limit would give a constant interval. This proves equicontinuity of the inverses. The same compactness gives equicontinuity of the clocks.
Moreover \(t-H(t)\ge \max_j d_j(t,x_t)\ge a\).

Each nontrivial entire trajectory has \(A>0\) everywhere by Lemma~\ref{lem:noext} and \eqref{eq:growth}.
Apply Lemma~\ref{lem:cap} at arbitrarily early infinite records as in Theorem~\ref{thm:robust}(1), keeping the coefficients and clocks of that trajectory when normalizing it.
Proposition~\ref{prop:move} gives the common bound \(P\).
By Proposition~\ref{prop:inverse} the preceding \(2r\) of the solution are bounded in modulus by \(K_P\norm{x_t}\) at every time. Iteration gives \eqref{eq:singlelower}.
Finally apply the exact version of Lemma~\ref{lem:trim} on the two tails of the limit, where the finite count is constant.
\end{proof}

\subsection{The spectral threshold at zero}

Evaluate the coefficients and delays at the zero history at each phase.
This gives a linear periodic equation, called the frozen equation, with monodromy \(M_0\).
For \ref{m:exact} take the spaces of Corollary~\ref{cor:exact}.
Enlarge the bound \(P\) of Lemma~\ref{lem:morsebounds} if necessary to include all groups with multipliers of modulus at least one, using Corollary~\ref{cor:floquet}.
For \ref{m:weak} use the spaces of Theorem~\ref{thm:splitting} with the same common index and bound \(P\).
In both cases the spectrum after the group \(P\) lies strictly inside the unit circle.

By the strict gaps, at most one group \(\mathcal B_p(0)\) has its smallest and largest multiplier moduli bracketing \(1\) inclusively. If there is such a group set \(c=p\).
Otherwise take \(c\) halfway between the last group entirely outside the unit circle and the first group entirely inside it.
If all groups through \(P\) are inside, set \(c=p_0-1\). If all are outside, set \(c=P+1\).
Thus for \(p<c\) the frozen equation contracts on \(\mathcal B_p\) in backward time over sufficiently many periods. For \(p>c\) it contracts there in forward time.

\pagebreak[2]
\begin{lemma}\label{lem:threshold}
There are integers \(n\ge h\ge1\) and \(\epsilon>0\) such that on any complete orbit \(X_j=x_{jT}\) in \(\mathcal A\) with \(0<\norm{X_0}<\epsilon\) and \(I(X_j)=p\) for \(|j|\le n\),
\begin{equation}\label{eq:halving}
 \begin{aligned}
  \norm{X_{-h}}&\le\tfrac12\norm{X_0}&&\text{if }p<c,\\
  \norm{X_h}&\le\tfrac12\norm{X_0}&&\text{if }p>c .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Choose \(h\) so that on each of the finitely many groups \(p\ne c\) the indicated power of the restricted monodromy, inverse for \(p<c\), has operator norm less than \(1/4\).
This is possible by finite-dimensional spectral theory.
If the claim fails, take complete trajectories \(x_n\) with a common level \(p\ne c\) on the sampled windows \(|j|\le n\), and with \(b_n=\norm{(x_n)_0}\to0\), \(b_n>0\), violating \eqref{eq:halving}.
The index is constant also between the sampling times by monotonicity.
Set \(y_n=x_n/b_n\).
By \eqref{eq:singlelower} and \eqref{eq:globalbound}, the \(y_n\) and their derivatives are uniformly bounded on every compact time interval.
A subsequence converges there to an entire \(y\), with \(\norm{y_0}=1\).
The coefficients and delays evaluated along \(x_n\) converge uniformly on compact intervals to the frozen data. Passing to the integral equations shows that \(y\) solves the frozen equation.

We evaluate the indices on \(y_n\) using the delays of \(x_n\), with \(W\) in \ref{m:exact} and \(\mathcal V\) in \ref{m:weak}.
The levels are unchanged by normalization.
By lower semicontinuity the corresponding frozen index of \(y\) is at most \(p\) at every time. Each of its two tails therefore has a finite constant level.
At sufficiently early and late fixed times, the limiting values must equal \(p\), by Lemma~\ref{lem:trim} in \ref{m:exact} and local constancy in \ref{m:weak}.
Thus the frozen index is \(p\) everywhere.
By Corollary~\ref{cor:exact} or Theorem~\ref{thm:splitting}(1), \(y_0\in\mathcal E_p(0)\cap\mathcal F_{p-2}(0)=\mathcal B_p(0)\).
The same holds at negative times with the corresponding spaces, so the backward iterate is the inverse on this group.
The choice of \(h\) contradicts the limiting violation of \eqref{eq:halving}.
\end{proof}

\subsection{The ordered invariant sets}

Write \(\alpha(X_\bullet)\) and \(\omega(X_\bullet)\) for the two limit sets of a complete sampled orbit. They are taken as \(j\to-\infty\) and \(j\to+\infty\), respectively.
For each \(p\le P\) in \(\Pset\) define \(\mathcal M_p\) by the following rule.
A nonzero \(X\) belongs to \(\mathcal M_p\) if there is a complete orbit through it in \(\mathcal A\) with index \(p\) for all \(j\), and, when \(p\ne c\), with
\begin{equation}\label{eq:avoidzero}
               0\notin\alpha(X_\bullet)\cup\omega(X_\bullet).
\end{equation}
Add zero to \(\mathcal M_c\), using \(\mathcal M_c=\{0\}\) if \(c\notin\Pset\cap[0,P]\).
All other levels are omitted.

\begin{theorem}\label{thm:morse}
Under either \ref{m:exact} or \ref{m:weak}, the nonempty sets \(\mathcal M_p\) form a finite Morse decomposition of \(\mathcal A\).
They are disjoint compact isolated invariant sets relative to \(\mathcal A\).
Every complete orbit either lies in one set or has its alpha-limit set in a strictly higher set than its omega-limit set.
For an autonomous equation with time-independent data the same conclusion holds in continuous time.
\end{theorem}

\begin{proof}
Every complete nonzero orbit has constant indices \(p_-\) and \(p_+\) on its sufficiently early and late tails, respectively, and \(p_-\ge p_+\).
We first control limits of constant-index orbits, then place the two ends of a general orbit.

\step{1}{Compactness and invariance}
For \(p\ne c\) every orbit used to define \(\mathcal M_p\) has \(\norm{X_j}\ge\epsilon\) for all \(j\).
Otherwise we could iterate \eqref{eq:halving} in the indicated direction, contradicting \eqref{eq:avoidzero}.
Take a convergent sequence of points in one \(\mathcal M_p\) and choose the defining complete orbits. A subsequence converges at all integer times by compactness and hence on all compact time intervals by continuity of the evolution.
If the limit at time zero is nonzero, the limiting orbit has constant level \(p\) by Lemma~\ref{lem:morsebounds} at early and late times and monotonicity between them.
For \(p\ne c\) it also stays at distance at least \(\epsilon\) from zero.
A zero limit is possible only at level \(c\), where it is included.
Thus each set is compact. Invariance follows by shifting the defining orbit, and disjointness follows from the value at a nonzero point.

\step{2}{End limits}
Every nonzero point of \(\alpha(X_\bullet)\) has a complete orbit in that limit set of constant index \(p_-\).
Indeed we obtain such an orbit as a limit of shifts along visits to the point at integers tending to \(-\infty\), using the early and late comparison of Step~1.
For \(\omega(X_\bullet)\) use positive shifts and \(p_+\).
Thus an end limit avoiding zero is in the set with the corresponding tail label. The same inclusion holds without this exclusion if the tail label is \(c\).

Suppose \(0\in\alpha(X_\bullet)\) and \(p_-\ne c\).
If \(p_-<c\), take an early visit inside the \(\epsilon\)-ball with the whole window in Lemma~\ref{lem:threshold} on the constant tail.
Iterating \eqref{eq:halving} backwards gives convergence to zero on that arithmetic progression and hence on the full backward tail by bounded forward growth over \(h\) periods.
Thus \(\alpha(X_\bullet)=\{0\}\).
If \(p_->c\), start at visits tending to \(-\infty\) inside the ball and iterate \eqref{eq:halving} forwards until within \(h\) steps of a fixed early time, chosen so the required windows stay on the tail.
The norm at that fixed time must be zero, a contradiction.
For \(0\in\omega(X_\bullet)\) and \(p_+\ne c\) the corresponding conclusions are \(\omega(X_\bullet)=\{0\}\) if \(p_+>c\), and impossibility if \(p_+<c\). In the latter argument use \eqref{eq:singlelower} over the bounded remainder of fewer than \(h\) backward steps.

Consequently the labels \(l_-,l_+\) containing the two end limits satisfy
\[
                     l_-\ge p_-\ge p_+\ge l_+ .
\]
Equality throughout implies a constant level on the whole orbit, and \eqref{eq:avoidzero} if the level differs from \(c\). Hence the orbit belongs to that Morse set.
This proves the ordering. For isolation take disjoint closed neighbourhoods of the finitely many compact sets. Every complete orbit staying in one of these neighbourhoods has both end limits in the corresponding set and hence lies in it.

For time-independent data the index stays constant between successive sampled equal values. Also \eqref{eq:avoidzero} at sampled times is equivalent to its continuous-time version by the bounded forward and inverse estimates over one period.
Thus real time shifts preserve the defining conditions, and all sets are invariant in continuous time.
Any continuous-time end limit is a shift by a time in \([0,T]\) of a sampled end limit, proving the last assertion.
\end{proof}

\subsection{Threshold delays without constancy near zero}

The following class gives a concrete application on a compact phase space.
Each delay may use its own rate and its own sending variable.
Let \(H_j:\R\to[h_1,h_2]\) be locally Lipschitz, where \(0<h_1<h_2\), and let \(r\ge 1/h_1\).
For each link use either the constant delay zero or
\begin{equation}\label{eq:threshold}
        \int_{-\tau_j(\phi)}^0 H_j(\phi^j(s))\dif s=1
\end{equation}
with at least one delay of this form.
As always \(j=m\) uses component zero.
On the box \([-M_0,M_0]^m\), take autonomous \(C^1\) right sides in \eqref{eq:source} that point strictly inward on each face for every allowed delayed value in \([-M_0,M_0]\).
Let \(K_0\) bound their absolute values on these argument boxes.

\begin{corollary}\label{cor:threshold}
On the phase space
\[
   \mathcal H=\{\phi\in\X:\norm{\phi}\le M_0,\ \Lip(\phi)\le K_0\},
\]
these equations define a continuous semiflow with compact global attractor.
If the origin is an equilibrium and the continuous coefficient representation of this section satisfies \eqref{eq:coeff}, the Morse decomposition of Theorem~\ref{thm:morse} holds on the attractor in either of the following cases.
\begin{enumerate}
\item For every \(j\in\{1,\ldots,N\}\) with positive delay, \(c_j=0\).
\item On the links with positive delay the reverse coefficients are sufficiently small at fixed \(m,\delta,r,M,\beta,h_1,h_2\).
\end{enumerate}
In particular, for the unidirectional system of \cite[(4.1)--(4.4)]{BGR} with \(m\ge2\), their conditions (S1), (S2) and a locally Lipschitz positive bounded rate with positive lower bound suffice on this phase space. One can omit their condition (D1) that the rate be constant near zero.
\end{corollary}

\begin{proof}
The delay in \eqref{eq:threshold} is unique and lies in \([1/h_2,1/h_1]\). Its Lipschitz constant on \(\mathcal H\) is at most \(r\,\Lip(H_j|_{[-M_0,M_0]})/h_1\), by subtracting the two defining integrals.
Thus delayed evaluation is Lipschitz on \(\mathcal H\) and so is the right side.

For existence, extend an initial history by polygonal steps using the right side at the beginning of each step.
The resulting histories stay in \(\mathcal H\) for a uniformly small step size. Indeed the slopes are bounded by \(K_0\) and compactness gives a uniform inward sign in a neighbourhood of each face. Away from a face the slope bound suffices.
The histories vary at speed at most \(K_0\) in the uniform norm.
As the mesh tends to zero, compactness on each bounded time interval and the integral equation give a solution in \(\mathcal H\). Gronwall's inequality gives uniqueness and continuous dependence.
Writing \(S_t\) for the resulting semiflow, \(\bigcap_{t\ge0}S_t\mathcal H\) is compact, invariant and attracts \(\mathcal H\) by nested compactness and continuity.

Along any complete solution, subtracting the integrals at two distinct times gives
\[
   \int_{\eta_j(u)}^{\eta_j(v)} H_j(x^j(q))\dif q
               =\int_u^v H_j(x^j(q))\dif q .
\]
This yields \eqref{eq:bi} with \(L_c=h_2/h_1\) and we have \(\max_j d_j\ge 1/h_2\).

\partpf{1}
The vanishing of \(c_j\) on every link with positive delay gives \ref{m:exact}.
In particular for the cited unidirectional system (S1) gives the coefficient representation by division at self value zero, and (S2) gives the inward conditions. Only the last row has a delay, and the explicit index ignores the unused components of the history.

\partpf{2}
If \(c_j\le\nu/(rL_c)\) on every link with positive delay, then \(c_jd_j\le\nu/L_c\) on all internal links. Hence \ref{m:weak} holds.
\end{proof}

For an example with simultaneous use of all links, take
\[
 \dot x^i(t)=-x^i(t)+c_i\tanh(x^{i-1}(t))
                     +\delta_i\tanh(x^{i+1}(t-\tau_{i+1}(x_t)))
\]
with the first predecessor omitted, and
\(H_j(v)=1+(1+\sin(\omega_j v))/4\), \(\omega_j>0\), in \eqref{eq:threshold}.
The box with \(M_0=3\) is strictly inward for \(0<c_i\le1,\ i\ge1\).
The forward coefficients in the representation are \(\tanh(v)/v\), extended by one, so the uniform bounds in \eqref{eq:coeff} can be fixed independently of the frequencies and the reverse gains.
All sufficiently small positive reverse gains therefore work for arbitrary choices of the \(\omega_j\).

\input{nonuniqueness}

%% file: nonuniqueness.tex
\subsection{Nonuniqueness for a continuous threshold rate}\label{sub:nonunique}

For a given solution, continuity and positive upper and lower bounds on the rate suffice for the clock inequalities, as in \cite[\S4.1]{BG}.
The rate in \cite[(4.4) and (D1)]{BGR} is assumed continuous and constant near zero. The subsequent assertion of a Lipschitz delay and forward uniqueness on Lipschitz histories requires care.
Even on constant histories of first component \(v\), the delay \(1/H(v)\) need not be Lipschitz.
The following result concerns uniqueness itself. For a related state-dependent example of Winston see \cite[(1.24)--(1.25)]{HEW}. Here the initial history is differentiable and the delayed times are bi-Lipschitz.

\begin{proposition}\label{prop:nonunique}
Fix either sign \(\delta\) and any \(0<\alpha<2/3\).
For \(m=2\) there are smooth unidirectional rows satisfying \textup{(S1)}, \textup{(S2)} of \cite{BGR} with strict signed successor derivatives everywhere, and a threshold rate \(H:\R\to[1,2]\) of class \(C^{0,\alpha}\), constant near zero, such that a compatible \(C^1\) initial history admits two different forward solutions.
The threshold is used only in the last row.
The history can be taken in both the phase space of Corollary~\ref{cor:threshold} and, after restriction, that of \cite[\S4.1]{BGR}.
\end{proposition}

\begin{proof}
We change time by the integrated rate, as in \cite[(2.9)--(2.10)]{HEW}.
In this time variable we construct an oscillating solution of a second order equation and a second solution starting with the same data.

\step{1}{Reduction to a scalar equation of second order}
Write the two components as \(x,y\), take \(r=1\) and use
\begin{equation}\label{eq:tworows}
 \dot x=y-g_0(x),\qquad \dot y=\delta x(\eta(t))-g_1(y),\qquad
                   \int_{\eta(t)}^t H(x(u))\dif u=1 .
\end{equation}
Choose smooth \(g_0,g_1\) equal to \(2,\delta\), respectively, near \(2\) and equal to \(Lu\) at argument \(u\) outside \((1,3)\), with \(L>1\).
These rows satisfy the stated sign conditions and point strictly inward for \(|u|\ge4,\ |v|\le |u|\), where \(v\) denotes the successor value.

Let \(q:\R\to[1/2,1]\) be \(\alpha\)-Hölder continuous, equal to \(1\) for \(z\le0\) and to \(1-z^\alpha\) for all sufficiently small \(z>0\).
Define
\[
        X(z)=2+\int_0^z q(v)\dif v,\qquad H(X(z))=1/q(z).
\]
Since \(X\) is bi-Lipschitz onto \(\R\), \(H\) has the required regularity and equals one for arguments at most two.
For a small \(s_*>0\) prescribe \(x(-1+s)=1+\delta p(s)\) on \([0,s_*]\), where \(p\) is \(C^1\), \(|p|<1/2\), \(p(0)=0\), and \(p\) vanishes near \(s_*\).
On the remaining past interval join \(1\) smoothly and monotonically to \(2\) with derivative zero at both ends, and set \(y=2\) on the past.
The initial derivatives at zero agree with \eqref{eq:tworows}.
For the box of radius four choose \(L\) so large that the supremum of the absolute row values there bounds the Lipschitz constant of the initial history, including the restriction to \([-1,0]\cup\{1\}\).

For any solution near zero of
\begin{equation}\label{eq:second}
         z''(s)=p(s)q(z(s)),\qquad z(0)=z'(0)=0
\end{equation}
put
\[
       t(s)=\int_0^s q(z(v))\dif v,\quad
       x(t(s))=X(z(s)),\quad y(t(s))=2+z'(s).
\]
Then \(\eta(t(s))=-1+s\), since \(H=1\) along the past and the integrated rate from \(0\) to \(t(s)\) equals \(s\).
Differentiating gives \eqref{eq:tworows} for sufficiently small positive \(s\).
Two solutions agreeing in physical time would agree also in \(s\), since \(s=\int_0^t H(x(u))\dif u\).

\step{2}{A solution with alternating signs}
Choose \(b>1\), \(\kappa>3\) with \(b\kappa\alpha<2\), and put
\[
 L_n=n^{-b},\quad s_n=\sum_{j\ge n}L_j,\quad A_n=L_n^\kappa,\quad
 \lambda_n=(n/(n+1))^{b(\kappa-1)},\quad u_n=1/(1+\lambda_n).
\]
Take \(s_*=s_{n_0}<1\) with \(n_0\) sufficiently large.
For a smooth even nonnegative function \(g\) of integral one supported in \([-1/16,1/16]\), define \(F_n\) on \([0,1]\) by
\[
 F_n(0)=0,\qquad F_n'(0)=\lambda_n,\qquad
 F_n''(u)=-(1+\lambda_n)g(u-u_n).
\]
Integration gives \(F_n'(1)=-1\) and \(F_n(1)=0\).
For \(n\ge n_0\), \(F_n''\) is supported in the middle third and \(F_n\) is bounded below there by a uniform positive constant by concavity.

On \([s_{n+1},s_n]\) write \(u=(s-s_{n+1})/L_n\) and set
\[
 z_0(s)=(-1)^n A_n F_n(u),\qquad p(s)=z_0''(s)/q(z_0(s)).
\]
At common endpoints the slopes match by \(A_n\lambda_n/L_n=A_{n+1}/L_{n+1}\), and \(z_0''\) is zero nearby.
On the support of \(z_0''\) one has \(|z_0|\ge cA_n\).
Thus
\[
          |p|\le C A_n/L_n^2,\qquad |p'|\le C A_n/L_n^3 ,
\]
using \(|q'(z_0)|\le C A_n^{\alpha-1}\) there.
Both bounds tend to zero. Extending by zero at \(s=0\) gives \(p\in C^1\) and a solution \(z_0\) of \eqref{eq:second} with the prescribed initial data.
All the size requirements hold for \(n_0\) large.

\step{3}{A second solution}
We seek \(z=z_0+w\), with \(0\le w\le c_0 A_n\) on the \(n\)-th interval for some fixed small \(c_0>0\).
In this range set
\[
          B(s,w)=p(s)\big(q(z_0(s)+w)-q(z_0(s))\big).
\]
On the support of \(p\), both arguments of \(q\) have the same sign if \(c_0\) is sufficiently small.
For odd \(n\) the difference is zero.
For even \(n\), by the mean value theorem,
\begin{equation}\label{eq:pulse-lower}
    B(s,w)\ge c\,A_n^\alpha L_n^{-2}g(u-u_n)w\ge0 .
\end{equation}
Indeed \(p\le0\) there and \(-q'\ge c' A_n^{\alpha-1}\) between the two positive arguments.
For \(w>c_0 A_n\) extend \(B\) by the linear function of \(w\) through \((0,0)\) and \((c_0 A_n,B(s,c_0 A_n))\). Set \(B=0\) for \(w<0\).
This preserves \eqref{eq:pulse-lower} for \(w\ge0\).
The extension is continuous on \((0,s_*]\times\R\) and globally Lipschitz in \(w\) uniformly on each compact subinterval of \((0,s_*]\).

On \([s_N,s_*]\), \(N>n_0\), solve \(w''=B(s,w)\) with \(w(s_N)=h\ge0,\ w'(s_N)=0\).
The solution is convex and nondecreasing.
By continuity in \(h\) we may prescribe \(w(s_*)=\epsilon>0\), since \(h=0\) gives zero and \(h=\epsilon\) gives a final value at least \(\epsilon\).
For \(2n\le N,\ n\ge n_0\), integration gives
\begin{equation}\label{eq:pulse-dyadic}
             w(s_n)\ \ge\ (1+c_1 n^{2-b\kappa\alpha})w(s_{2n}).
\end{equation}
In fact in the integral of \((s_n-s)B(s,w(s))\) over \([s_{2n},s_n]\) retain the even intervals indexed by \(3n/2\le j<2n\).
On each, \(s_n-s\ge c_2 n^{1-b}\) and the integral of \(B\) is at least \(c_3 n^{b-b\kappa\alpha}w(s_{2n})\) by \eqref{eq:pulse-lower}.
There are at least \(c_4 n\) such intervals.

Since \(2-b\kappa\alpha>0\), iterating \eqref{eq:pulse-dyadic} from \(n_0\) along powers of two and using monotonicity between them gives
\[
        w(s_n)\le C_k\epsilon n^{-k}\qquad(n_0\le n\le N)
\]
for every \(k>0\), uniformly in \(N\). Indeed each successive factor eventually exceeds \(2^k\).
Choose \(k>b\kappa\) and then \(\epsilon\) small.
All these solutions lie in the prescribed range, so no extension of \(B\) is used.
Moreover \(|w''|\le C A_n^{1+\alpha}/L_n^2\) there.
Extending constantly to \([0,s_N]\) and taking a subsequential \(C^1\) limit gives \(w(0)=w'(0)=0,\ w(s_*)=\epsilon\).
The limit solves the unextended equation by the integral formula.
It cannot vanish on any initial interval, by uniqueness for the extended equation away from zero.
Thus the two solutions of \eqref{eq:second} give distinct solutions of \eqref{eq:tworows} on arbitrarily short initial intervals.
They can be continued globally by the polygonal existence argument of Corollary~\ref{cor:threshold}, which requires only uniform continuity on the compact phase space.
\end{proof}

For a \emph{scalar} autonomous row \(\dot x=f(x,x(\eta))\) with a locally Lipschitz \(f\), a positive bounded continuous threshold rate bounded away from zero suffices for uniqueness.
In integrated time \(s\), putting \(z=\int_0^x H(v)\dif v\) gives \(\mathrm dz/\mathrm ds=f(x(s),x(s-1))\) with \(x\) now written in that time.
The inverse from \(z\) to \(x\) is Lipschitz, so uniqueness follows by steps with the past in integrated time fixed by the initial history.

%% file: applications.tex
\section{Nonlinear comparisons and limit sets}\label{sec:app}

We now use the same functional on differences of solutions.
Its uniform finiteness gives backward uniqueness and control of earlier histories.
The additional information on plateaux will reduce every omega-limit set of an autonomous equation to two coordinates.

\subsection{Differences with a common or state-dependent delay}

In \eqref{eq:source} allow the actual delay in each row to be \(\tau_j(t,x_t)\in[0,r]\).
Consider solutions valued in a fixed compact box and with Lipschitz constant at most \(K_0\), including the histories used for comparison.
On the product of the corresponding argument intervals, assume each \(f^i\) is continuously differentiable in its state variables with
\begin{equation}\label{eq:nlslope}
  0\le \partial_-f^i\le C_i(t),\qquad
  |\partial_{\rm self} f^i|\le M,\qquad
           \beta\le\delta_i\partial_+f^i\le M.
\end{equation}
Here \(-\) indicates the predecessor for \(i\ge1\) and \(+\) the delayed input. Assume measurability of the time-dependent evaluations and
\begin{equation}\label{eq:nllag}
 \begin{aligned}
 |\tau_j(t,\phi)-d_j(t)|&\le\nu,\\
 |\tau_j(t,\phi)-\tau_j(t,\psi)|&\le k(t)\norm{\phi-\psi},
                      & M K_0 k(t)&\le E(t)
 \end{aligned}
\end{equation}
on the histories in question.
Use nominal clocks, envelopes and a size \(\nu\) satisfying Theorem~\ref{thm:robust} for some fixed \(\lambda>0\).
For the moment map in Proposition~\ref{prop:grid} we take the threshold \(\nu_0\) and sublevels of Theorem~\ref{thm:robust} as in Proposition~\ref{prop:rank}(1).
For given time-dependent delays \(\tau_j=d_j\) we may take \(k=E=0\). The comparison then requires no common Lipschitz bound on the two solutions.

For \(w=x-y\), take \(\xi_j(t)=t-\tau_j(t,x_t)\).
The difference of the two delayed arguments of \(f^{j-1}\) is
\[
 w^j(\xi_j(t))+y^j(\xi_j(t))-y^j(t-\tau_j(t,y_t))
\]
with \(j=m\) denoting component zero.
The last two terms together have modulus at most \(K_0 k(t)\norm{w_t}\).
Integration of the partial derivatives along the segment joining the argument vectors gives \eqref{eq:incl}--\eqref{eq:errors} for \(w\).
The same reasoning applies to a single trajectory if zero is a solution.

We also allow continuous perturbations \(g^i(t,x_t)\) added to the rows of \eqref{eq:source}. They may depend on the full history.
In this case require
\begin{equation}\label{eq:additive}
  |g^i(t,\phi)-g^i(t,\psi)|\le L_g(t)\norm{\phi-\psi},
    \qquad L_g(t)+M K_0 k(t)\le E(t).
\end{equation}
Indeed the difference of the two perturbations is then absorbed in the error \(e_i\) in \eqref{eq:incl}.
We include \(g^i=0\) as the case \(L_g=0\).

The smallness condition is a restriction on simultaneous use of a reverse term and a stored interval. For example, one can take independent delays
\(d_j(t)=D_j+\alpha_j\sin(\omega_j t+\theta_j)\) with
\(D_j>|\alpha_j|,\ |\alpha_j\omega_j|<1\) and \(D_j+|\alpha_j|\le r\).
After fixing these clocks and the bounds in \eqref{eq:nlslope}, one may take strictly positive constant reverse bounds \(C_j\le\nu/(D_j+|\alpha_j|)\).
With identity nominal clocks, \eqref{eq:small} imposes no restriction on \(C_j\) beyond \(C_j\le M\), and \eqref{eq:nllag} includes multiple small state-dependent delays.

In this and the next section suppose the equation and delays are continuous, either autonomous with constant nominal delays and envelopes, or periodic in time with a common period \(T>0\) for all data. Assume the state derivatives in \eqref{eq:nlslope} are continuous as well.
For a bounded forward solution it suffices to have the indicated bounds on a box and Lipschitz class containing a tail and its limit trajectories. We include \eqref{eq:additive} whenever perturbations are present.
Bounded right sides give a common Lipschitz bound after the initial history has passed.

\subsection{An embedding for bounded entire solutions}

For two bounded entire solutions in this class, Theorem~\ref{thm:robust} and \eqref{eq:globalbound} give, for every \(B>0\),
\begin{equation}\label{eq:two-sided}
       \gamma_B\norm{w_s}\le\norm{w_{s+h}}\le
                    \ee^{4Mh}\norm{w_s}\qquad(0\le h\le B).
\end{equation}
Hence two such solutions agreeing on a history agree for all time.
Before using recurrence, we can already obtain a finite-dimensional model using the highest sublevel.
To obtain the moment estimate \eqref{eq:momentbound} under \eqref{eq:gap}, we enlarge \(K\) before choosing the tolerances.
Under either clock hypothesis we fix \(\rho\) sufficiently small and then reduce \(\nu_0\) if necessary.

\begin{proposition}\label{prop:grid}
Let \(\mathcal A\subset\X\) be a compact invariant set of histories of bounded entire solutions of the autonomous equation under \eqref{eq:nlslope}--\eqref{eq:additive}.
The moment map \(Q_P\) embeds \(\mathcal A\) bi-Lipschitzly into \(\R^{k_P}\). Evaluation on any sufficiently fine uniform grid gives another bi-Lipschitz embedding. On the image the flow is the restriction of a globally Lipschitz ordinary differential equation.
\end{proposition}

\begin{proof}
Every difference of histories in \(\mathcal A\) lies in \(\mathcal R_P\) by Theorem~\ref{thm:robust}(1).
Thus \eqref{eq:momentbound} and boundedness give both inequalities for \(Q_P\).
By \eqref{eq:globalbound} and \eqref{eq:two-sided},
\[
        \Lip(w_t)\le4M\gamma_r^{-1}\norm{w_t}.
\]
A grid containing both endpoints with spacing at most \(\gamma_r/(8M)\) therefore gives a maximum coordinate difference at least \(\norm{w_t}/2\).
The derivative along a trajectory of either linear projection is Lipschitz as a function on its image, since
\(|\dot w(t+\theta)|\le4M\gamma_r^{-1}\norm{w_t}\) for \(-r\le\theta\le0\).
Continuity gives this bound at every time, and entire solutions are continuously differentiable as curves of histories.
Extend each scalar coordinate \(g\) of the resulting vector field with Lipschitz constant \(K\) by \(\inf_z(g(z)+K|\,\cdot-z|)\), the infimum over the compact image.
Uniqueness for this ordinary differential equation gives the assertion.
\end{proof}

\subsection{Constancy under simultaneous iteration}

To obtain a two-coordinate embedding we must exclude drops on pairs of limit points.
Tere\v{s}\v{c}\'ak \cite[Definition 2.1 and Theorem A, p.~5, Propositions 3.1--3.3, p.~13]{Ter} considers a discrete Lyapunov functional for a continuous injective map of a compact metric space.
He proves that its value on two distinct points in the same omega-limit set is constant under simultaneous iteration.
We give the argument in a form allowing the value infinity off the limit set and requiring invertibility only on that set. These two features matter for delay equations.

\begin{lemma}\label{lem:recurrence}
Let \(Z\) be a compact metric space, \(G:Z\to Z\) continuous and \(Z\) the closure of a forward orbit \(z_j=G^jz_0\). Let \(\Omega=\omega(z_0)\) be its set of subsequential limits as \(j\to\infty\), and assume \(G|_\Omega\) is a homeomorphism onto \(\Omega\).
Let \(\Theta:Z^2\to S\) be symmetric with values in a finite totally ordered set, possibly including a largest value \(\infty\), and suppose
\(\Theta(Gx,Gy)\le\Theta(x,y)\).
Assume distinct pairs in \(\Omega\) have finite values. Suppose for some \(d\ge1\) and all distinct \(x,y\in\Omega\) we have
\begin{equation}\label{eq:local-condition}
 \Theta(G^{-d}x,G^{-d}y)=\Theta(x,y)
 \ \Longrightarrow\
 \Theta\ \text{is locally constant at }(x,y)\text{ in }Z^2 .
\end{equation}
Then \(\Theta(Gx,Gy)=\Theta(x,y)\) for all \(x,y\in\Omega\) with \(x\ne y\).
\end{lemma}

\begin{proof}
By the finite range, every distinct pair in \(\Omega\) satisfies the hypothesis of \eqref{eq:local-condition} at all sufficiently early and late shifts.
We first compare points on one orbit closure, then treat a hypothetical drop according to backward recurrence.

\step{1}{One orbit closure}
Let \(\Gamma_U=\cl{\{G^nU:n\in\Z\}}\) for \(U\in\Omega\).
For an integer \(h\ge0\), the sequence \(\Theta(z_j,z_{j+h})\) is eventually constant.
Every pair \((G^nU,G^{n+h}U)\) is a limit of such pairs as \(j\to\infty\).
If the pair is distinct, local constancy at sufficiently early and late shifts gives the same value there. Monotonicity then gives that value at every shift.
For any distinct pair in \(\Gamma_U\) approximate by pairs of iterates of \(U\).
At two sufficiently early and late shifts the limiting values agree, since the approximating pairs have constant value under simultaneous iteration, using symmetry if necessary. Thus every distinct pair in \(\Gamma_U\) has constant value along its joint orbit.
By \eqref{eq:local-condition} these pairs are all points of local constancy in \(Z^2\).

\step{2}{A point outside its backward limit set}
If there is a drop, shift the pair far enough back to obtain \(U,V\) and \(l>0\) with
\[
       \Theta(U,V)>\Theta(G^l U,G^l V)
\]
and local constancy at both pairs.
Suppose \(U\notin\alpha(U)\), where \(\alpha(U)\) is the set of its limits under iterates tending to \(-\infty\).
Take \(j_k,n_k\to\infty\) with \(z_{j_k}\to U,\ z_{j_k+n_k}\to V\), by choosing the second visit after the first with arbitrarily large gap.
Pass to \(G^{-n_k}U\to W\in\alpha(U)\).
Then \(W\ne U\). By Step~1 and \eqref{eq:local-condition}, \(\Theta\) is locally constant at \((W,U)\).
For all large \(k\),
\begin{align*}
 \Theta(U,V)&=\Theta(U,z_{j_k+n_k})\\
 &\le\Theta(G^{-n_k}U,z_{j_k})
  =\Theta(G^{-n_k}U,U)=\Theta(U,G^{n_k}U).
\end{align*}
Fix such a \(k\). The last pair is distinct and satisfies \eqref{eq:local-condition}.
Taking arbitrarily late visits \(z_j\to U\) with \(j>j_k+l\), we get
\[
 \Theta(U,G^{n_k}U)\le\Theta(z_{j_k+l},z_{j_k+n_k+l})
                 =\Theta(G^lU,G^lV),
\]
a contradiction. Symmetry gives the same conclusion for \(V\).

\step{3}{Two backward recurrent points}
Both points must therefore be backward recurrent, a property unchanged by shifting.
On \(\Omega\) let \(F=G^{-1}\), reversing also the order on the finite values of \(\Theta\), denoting the new function by \(\Psi\) on distinct pairs.
It is nonincreasing under \(F\).
Starting at the formerly lower pair, relabelled \(U,V\), there are \(l>0\) and values \(H_*>L_*\) such that
\[
        \Psi(U,V)=H_*,\qquad \Psi(F^lU,F^lV)=L_*,
\]
with local constancy at the two pairs.
By Step~1, \(U\notin\Gamma_V\).
There are a neighbourhood \(U'\) of \(U\) disjoint from \(\Gamma_V\) and an integer \(n_0\) such that
\begin{equation}\label{eq:reset}
      \Psi(x,y)\ge\Psi(F^n U,F^n y)
          \quad(x\in U',\ y\in\Gamma_V,\ n\ge n_0).
\end{equation}
Indeed for each \(y\in\Gamma_V\) some positive iterate of \((U,y)\) is a point of local constancy.
At this iterate the values for \((x,y')\) and \((U,y')\) agree for all \(x,y'\) close enough to \(U,y\).
Monotonicity before and after the iterate, and a finite cover of \(\Gamma_V\), give \eqref{eq:reset}.

Choose \(n\ge\max\{n_0,l\}\) with \(F^nU\in U'\) so close to \(U\) that \(\Psi(F^nU,y)=H_*\) for all \(y\) sufficiently close to \(V\).
By monotonicity \(\Psi(F^n U,F^n V)\le L_*\).
Applying \eqref{eq:reset} with \(x=F^nU,\ y=F^{kn}V\) successively gives
\(\Psi(F^nU,F^{kn}V)\le L_*\) for every \(k\ge1\).
Yet \(V\) is recurrent for \(F^n\).
To see this, take return times for \(F\) tending to infinity in a single residue class modulo \(n\), with images tending to \(V\).
For any neighbourhood of \(V\), choose one such time with image in it.
Once a partial sum of times has this property, continuity of the corresponding iterate at \(V\) allows the addition of another sufficiently late time of that class while preserving the property.
A sum of \(n\) such times is a multiple of \(n\).
This contradicts the preceding inequality and finishes the proof.
\end{proof}

\subsection{Two coordinates on the limit set}

We apply Lemma~\ref{lem:recurrence} to a bounded forward solution \(x\).
In the periodic case use the limit set of the sequence \(x_{t_0+nT}\) at a fixed phase \(t_0\).
In the autonomous case take the full omega-limit set \(\Omega\) of \(x_t\), consisting of its limits as \(t\to\infty\).
The choice of a sampling period in this case will be part of the proof.

\begin{theorem}\label{thm:embedding}
Under the assumptions of \eqref{eq:nlslope}--\eqref{eq:additive} and Theorem~\ref{thm:robust}, every nominal projection \(\pi_i^\eta(t_0)\) embeds the periodic section limit set bi-Lipschitzly into \(\R^2\).
In the autonomous case every \(\pi_i^\eta\) embeds \(\Omega\) bi-Lipschitzly and carries its flow to the restriction of a globally Lipschitz planar vector field.
The value \(V(t_0,\phi-\psi)\) on distinct pairs in the section is constant under simultaneous period shifts. In the autonomous case it has one common value for all distinct pairs in \(\Omega\), provided such pairs exist.
\end{theorem}

\begin{proof}
We first verify the hypotheses of the recurrence lemma, then pass from simultaneous iteration to the projections.

\step{1}{Maps on the orbit closure}
Discard a finite initial interval so that all histories in question are in the bounded Lipschitz class. The tail is precompact by Arzel\`a--Ascoli.
Limits of translates, using integer periods in the periodic case, give solutions by passing to the integral equation. The delayed evaluations converge by continuity on the compact set of histories and phases.
Through each limit point there is an entire solution, by taking a subsequence converging on every compact time interval.
Forward uniqueness on the closure and continuity in initial histories follow from the difference estimate \eqref{eq:globalbound}.
On the limit set, preimages under each time step (period step for periodic data) exist by the entire solutions and are unique by \eqref{eq:two-sided}.
Thus the time step is a homeomorphism on the limit set.
The autonomous case gives a continuous flow there, denoted by \(\Phi_s\) for \(s\in\R\).

In the autonomous case we choose a step \(T>0\) for which the sampled orbit has limit set exactly \(\Omega\). Translate the initial time to zero.
For each member \(O\) of a countable base of the orbit closure meeting \(\Omega\), and each integer \(j_0\), the set
\[
        \bigcup_{j\ge j_0,\ j\ge1}\{T>0:x_{jT}\in O\}
\]
is open and dense. Indeed there are arbitrarily large \(t_k\) with \(x_{t_k}\in O\), and any open subinterval of \((0,\infty)\) contains \(t_k/j\) for some large \(k,j\), by choosing \(j\) near \(t_k\) divided by an interior point.
Baire's theorem gives a step in all these sets.

\step{2}{Projection estimates}
In both cases write \(G\) for the step map, \(Z\) for the sampled orbit closure and
\(\Theta(\phi,\psi)=V(t_0,\phi-\psi)\), using \(t_0=0\) for the autonomous flow.
The estimates for differences give symmetry, nonincrease and finiteness on all limit pairs. The range is finite including the possible value \(\infty\).
With \(dT\ge D\), equality across \(d\) steps implies equality on the full intervening interval.
Theorem~\ref{thm:robust}(3) gives \eqref{eq:local-condition}, including local constancy relative to \(Z^2\).
Lemma~\ref{lem:recurrence} now gives equality under all simultaneous steps.
Thus for every distinct pair of limit points,
\begin{equation}\label{eq:inj}
   |\pi_i^\eta(t_0)(\phi-\psi)|\ge\gamma\norm{\phi-\psi}.
\end{equation}
The reverse bound with constant one is immediate.
For the autonomous equation, the argument of Proposition~\ref{prop:grid} applies with these two evaluations as the projection. In particular the delayed coordinate has a Lipschitz derivative as a function of the projected history by \eqref{eq:two-sided} over length \(r\).
This gives the claimed planar vector field.

\step{3}{One value in continuous time}
In the autonomous case simultaneous shifts by any real time preserve the index on distinct pairs, by monotonicity between consecutive steps.
The compact space \(\Omega\) is connected as a nested intersection of closed connected tails.
On its distinct pairs \(\Theta\) is symmetric and locally constant.
For fixed \(u\) suppose \(\Omega\setminus\{u\}\) splits into the nonempty open and closed subsets \(U,V\) where \(\Theta(u,\cdot)\) has one particular value and where it has the other values.
Both \(U\cup\{u\}\) and \(V\cup\{u\}\) are connected. Otherwise a separated part missing \(u\) would be open and closed in \(\Omega\).
For \(y\in U,z\in V\), constancy along these two connected sets gives
\(\Theta(y,z)=\Theta(y,u)=\Theta(u,z)\), a contradiction.
Symmetry proves the assertion.
\end{proof}

For state-dependent delays, \eqref{eq:inj} also gives a bi-Lipschitz embedding by the actual nonlinear evaluations
\[
                 \phi\longmapsto
          (\phi^i(0),\phi^{i+1}(-\tau_{i+1}(t_0,\phi)))
\]
if \(K_0 k(t_0)<\gamma\).
Indeed \eqref{eq:separation} holds for the actual argument selected by the first solution. The error when evaluating the other solution at its own delay is at most \(K_0 k(t_0)\norm{\phi-\psi}\).
For the vector field assertion we use the fixed nominal evaluations.

\subsection{The closure of recurrent points}

A point is recurrent if some positive times tending to infinity return it arbitrarily close to itself.
For a period map the times are integers. The closure of the recurrent points is the Birkhoff center.

Cheng, Zhang and Zhou \cite[(H1)--(H2), p.~7]{CZZ} study eventually compact semiflows on Banach spaces.
They assume the existence of a global attractor and uniform eventual strong monotonicity with respect to nested invariant cones \(C^j\).
Their limit-set dichotomy for pairs of recurrent points \cite[Theorem 4.1, pp.~9--10]{CZZ} leads to a description of the connected components of the center.
For each component one can choose \(j\) so that \(x-y\in\operatorname{int} C^j\setminus C^{j-1}\) for all distinct \(x,y\) in that component \cite[Theorem A, p.~8]{CZZ}.

Under their additional transversality hypothesis, projection along a fixed closed subspace of codimension \(d\) embeds each component homeomorphically in \(\R^d\) \cite[(H3), p.~7, Theorem B, p.~8]{CZZ}.
The proof of that theorem \cite[p.~20]{CZZ} checks injectivity for pairs in the same component.
The application to dissipative bidirectional cyclic ordinary differential equations has \(d=2\) \cite[(6.1) and Theorem 6.1, pp.~21--22]{CZZ}.

Under our comparison hypotheses, the lower bound \eqref{eq:inj} for each fixed nominal projection holds on the entire center, including pairs in different components.

\begin{corollary}\label{cor:center}
On any compact invariant set of bounded entire solutions as in Theorem~\ref{thm:embedding}, each fixed nominal projection embeds the Birkhoff center bi-Lipschitzly into \(\R^2\).
Here we use the flow for autonomous equations and the period map at a fixed phase for periodic forcing.
Distinct pairs within each connected component of the center have a common index.
In the autonomous case the projected flow on the center is the restriction of a globally Lipschitz planar vector field.
\end{corollary}

\begin{proof}
First take two distinct recurrent points \(U,V\).
For a continuous flow, choose a common sampling step for which both points are recurrent, using the Baire argument of Theorem~\ref{thm:embedding} for the two orbits at once.
Write \(G\) for this step or the period map.
The index \(\Theta\) of a difference is finite, nonincreasing and satisfies \eqref{eq:local-condition} on the compact invariant set by the comparison theorem.
For a recurrent point the full orbit closure equals its forward limit set. In fact, applying any fixed negative iterate to a sequence returning to the point approximates that negative iterate by forward ones.
If one point lies in the orbit closure of the other, the argument of Step~1 of Lemma~\ref{lem:recurrence} gives constancy under simultaneous iteration.
Otherwise a drop would contradict Step~3 of that proof with \(F=G\) and \(\Psi=\Theta\). The two points are recurrent for \(F\) and the first is outside the orbit closure of the second, exactly the hypotheses used in \eqref{eq:reset} and the return argument.
In continuous time monotonicity fills in all intermediate shifts.

Approximate a distinct pair in the center by such recurrent pairs. The index at sufficiently early and late simultaneous shifts of the limiting pair is locally constant, so the values at these shifts agree.
There can be no intervening drop. Hence \eqref{eq:inj} holds on the center, and the connectedness argument and vector field construction of Theorem~\ref{thm:embedding} apply.
\end{proof}

%% file: planar.tex
\section{The Poincar\'e--Bendixson alternative}\label{sec:plane}

The planar flow in Theorem~\ref{thm:embedding} describes trajectories \emph{in} the limit set.
The original projected trajectory need not follow its vector field.
Following the geometric approach of Mallet-Paret and Sell \cite[\S\S5--6]{MPS2}, we use the index once more to exclude intersections of the late projected trajectory with certain arcs of the limit set.

Fix the autonomous assumptions of Theorem~\ref{thm:embedding}, a nominal projection \(\pi=\pi_i^\eta\), the planar image \(K=\pi\Omega\), and the extended Lipschitz vector field \(g\) from that theorem.
Write \(u(t)=\pi x_t\).
Then
\begin{equation}\label{eq:asymp}
                      |u'(t)-g(u(t))|\longrightarrow0 .
\end{equation}
Indeed, along any sequence \(t_n\to\infty\) we can pass to translates converging on compact intervals to an entire limit trajectory. The state derivatives also converge on compact intervals by continuity of the equation.
The two derivatives sampled at fixed offsets therefore converge to \(g(\pi\phi)\) when the limiting history at time zero is \(\phi\).
This proves \eqref{eq:asymp} by subsequences.

At any nonstationary point of \(K\) take a short straight closed segment through the point, with the point in its relative interior, and choose coordinates so that the segment is horizontal and the vertical component of \(g\) is strictly positive throughout it.
By \eqref{eq:asymp} all intersections of the late tail \(u\) with this segment cross upwards.
We record the planar observations we need.

\begin{lemma}\label{lem:hits}
An injective complete orbit of \(g\) meets such a segment in strictly monotone order of horizontal coordinates. No point on it is in its own alpha- or omega-limit set.
A nonstationary periodic orbit meets the segment in at most one point.
\end{lemma}

\begin{proof}
Take two consecutive distinct hits \(p,q\) of an injective orbit. They are isolated in time by transversality.
The arc between them and the chord \([p,q]\) form a Jordan curve.
The two components of its complement are the upper and lower sides locally along the open chord, by the Jordan curve theorem.
Just before \(p\) the orbit lies on the lower side. Indeed near \(p\) the arc departs upwards and the lower half-disc is free of the curve.
The part of the horizontal segment extending beyond \(p\) away from \(q\), if present, lies on this same side, since the arc has no other intersection with the segment.
At \(q\) the arc arrives from below, so just after \(q\) the orbit is on the upper side, as is the extension beyond \(q\) away from \(p\).

The later orbit cannot intersect the arc and can cross the open chord only from the lower to the upper side.
Thus all its later hits are beyond \(q\). The earlier orbit is confined to the lower side by the same reasoning in reverse time.
This proves the ordering.
At a putative return to a point on the orbit, use a short transversal through that point. Returns arbitrarily close give hits arbitrarily close by continuous dependence, since the orbit crosses the segment at the point. The order just proved excludes this in either time direction.
For a periodic orbit use a single least period, on which the curve is simple apart from its endpoints by uniqueness. If there were two distinct consecutive hits, the complementary arc from \(q\) back to \(p\) would have to pass from the upper to the lower side without intersecting the first arc. This is impossible.
\end{proof}

In particular, in \(\Omega\) a nonstationary point not on a periodic orbit is distinct from every point of its own two limit sets. We use this distinction to bracket an alleged intersection by comparisons at two widely separated times.

\begin{lemma}\label{lem:avoid}
The tail \(u(t)\) eventually avoids the projection of each of the following sets, with the starting time allowed to depend on the set.
\begin{enumerate}
\item A proper compact invariant subset of \(\Omega\).
\item A compact arc \(\{\Phi_s X:s\in[a,b]\}\) of a nonstationary nonperiodic orbit in \(\Omega\).
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose \(u(t_n)=\pi Y_n\) at unbounded times with \(Y_n\) in the specified set.
In (1) choose \(X\) outside that subset in \(\Omega\). In (2) use the point \(X\) defining the arc.
In both cases, by passing to a subsequence we can find
\[
 a_n<t_n<b_n,\qquad a_n,\ t_n-a_n,\ b_n-t_n\to\infty,\qquad
                     x_{a_n},x_{b_n}\to X .
\]
Indeed, since \(X\in\Omega\), we can choose a late visit near \(X\), a much later intersection from the given sequence and then another visit near \(X\).
We compare \(x_v\) with \(\Phi_{v-t_n}Y_n\) for \(a_n\le v\le b_n\).

\partpf{1}
The comparator at either endpoint stays in the given compact invariant subset. Along a subsequence both endpoint comparators converge to points different from \(X\).

\partpf{2}
Write \(Y_n=\Phi_{s_n}X\) with \(s_n\in[a,b]\).
The two endpoint comparators have subsequential limits in \(\alpha(X)\) and \(\omega(X)\), respectively.
These limits differ from \(X\) by Lemma~\ref{lem:hits} and the embedding.

In both cases Theorem~\ref{thm:embedding} gives the same finite value on the two limiting pairs.
This value persists for the actual endpoint pairs for large \(n\), by ambient local constancy from Theorem~\ref{thm:robust}(3) on the limiting pairs.
The index of the difference is therefore constant on \([a_n,b_n]\).
The difference is nonzero at \(a_n\) and hence also at \(t_n\) by Theorem~\ref{thm:robust}(2), applied over the finite intervening length.
Now \eqref{eq:separation} at \(t_n\) contradicts \(u(t_n)=\pi Y_n\).
\end{proof}

We can now classify the limit set, including the possibility of a continuum of equilibria.

\begin{theorem}\label{thm:PB}
For the autonomous equation under the assumptions of Theorem~\ref{thm:embedding}, exactly one of the following holds.
\begin{enumerate}
\item \(\Omega\) is one nonstationary periodic orbit.
\item For every \(X\in\Omega\), both \(\alpha(X)\) and \(\omega(X)\) consist entirely of equilibria.
\end{enumerate}
In particular, an omega-limit set without equilibria is a periodic orbit. In the second case, if the equilibria in \(\Omega\) are isolated, every nonstationary orbit there converges to an equilibrium in each time direction.
\end{theorem}

\begin{proof}
We first exclude multiple hits by a nonperiodic orbit, then exclude a periodic orbit as a proper subset.

\step{1}{Nonperiodic orbits}
Suppose the projection of a nonstationary nonperiodic orbit in \(\Omega\) has two consecutive hits \(p,q\) on a transversal as in Lemma~\ref{lem:hits}.
Use the same Jordan curve.
The points on the orbit just before \(p\) and just after \(q\) belong to \(K\) and lie in opposite components of the complement.
Since \(K\) is the set of limit points of \(u(t)\), the tail must visit both components arbitrarily late.
But it eventually misses the compact orbit arc by Lemma~\ref{lem:avoid}(2), and it can cross the chord only upwards by \eqref{eq:asymp}.
It cannot pass from the upper side to the lower side, a contradiction.
If either limit set of this orbit contained a nonstationary point, a transversal through that point would be crossed infinitely often. Indeed the orbit through that point crosses the transversal, so nearby initial points also give crossings in a fixed short interval around time zero by continuity of the flow.
Thus both limit sets consist of equilibria.

\step{2}{Periodic orbits}
Suppose a periodic orbit \(P\) is a proper subset of \(\Omega\).
By connectedness, points outside \(P\) accumulate at some point of \(P\).
Take a short transversal through its projection.
Trajectories from sufficiently near points have two hits near that crossing one period apart, by continuous dependence and transversality. Hence by Step~1 these nearby points lie on periodic orbits.
By Lemma~\ref{lem:hits}, each such orbit has only one intersection point on the segment.
There are infinitely many distinct periodic orbits meeting the segment, since finitely many compact orbits disjoint from \(P\) cannot accumulate on \(P\).
Choose three of the intersection points in order. The middle periodic curve separates the other two points by the Jordan curve theorem and transversality, as it meets the segment only once.
By Lemma~\ref{lem:avoid}(1) the tail eventually misses that curve.
It cannot accumulate on both sides, a contradiction.

The alternatives are disjoint. Each alpha- and omega-limit set in the compact flow is nonempty and connected. If it consists of isolated equilibria it is therefore a singleton, which gives convergence.
\end{proof}

\subsection{A local consequence of the spectral test}

In the proofs of Theorem~\ref{thm:embedding}, Corollary~\ref{cor:center} and Theorem~\ref{thm:PB}, the comparison of differences uses only nonincrease, finiteness with a common finite range on bounded entire differences, the two bounds \eqref{eq:two-sided}, and local constancy and separation after a plateau.
All these properties are available also from Theorem~\ref{thm:individual}(2).
This gives a local result in which the reverse derivatives need not be small.

\begin{corollary}\label{cor:local}
Let the equation \eqref{eq:source} be autonomous or \(T\)-periodic, with continuous right sides and state derivatives, and with zero a solution.
Take continuous delays \(\tau_j(t,\phi)\in[0,r]\) of the same time dependence, uniformly Lipschitz in \(\phi\) near zero.
Evaluate the partial derivatives of the rows at zero and use the nominal delays \(d_j(t)=\tau_j(t,0)\).
Suppose the resulting periodic linear equation satisfies \eqref{eq:coeff} and \eqref{eq:spectraltest} for its generalized eigenspaces.
Then for every forward solution eventually confined to a sufficiently small box about zero, the conclusions of Theorem~\ref{thm:embedding} and, in the autonomous case, Theorem~\ref{thm:PB} hold.
Corollary~\ref{cor:center} holds on compact invariant sets of entire solutions in the same box.
\end{corollary}

\begin{proof}
If the box has radius \(h\), the derivative bound on a sufficiently late tail is \(O(h)\) by the mean value theorem and the zero solution.
For two such solutions take the actual arguments from the first as in Section~\ref{sec:app}.
They differ from the nominal arguments by \(O(h)\).
The error due to the two solutions having different arguments is bounded by \(O(h)\norm{x_t-y_t}\) by the Lipschitz assumption and the derivative bound on the second solution.
In the mean value formula the state derivatives differ from their values at zero by \(o(1)\), uniformly in the phase.
Thus the differences satisfy \eqref{eq:spectralpert} for arbitrarily small \(\nu\) by taking \(h\) small.
Now apply Theorem~\ref{thm:individual}(2) throughout the comparison and planar arguments. In particular \eqref{eq:globalbound} and the inverse bound give the projected vector field as in Step~2 of Theorem~\ref{thm:embedding}.
\end{proof}

\subsection{Perturbations of a scalar feedback equation}

For small \(C^1\) perturbations of the nonlinearities in monotone scalar delay equations, Tere\v{s}\v{c}\'ak \cite[\S8, p.~66, before (8.2)]{Ter} suggested planar embeddings of period-map limit sets in the periodically forced case and a Poincar\'e--Bendixson theorem in the autonomous case.
Under the comparison bounds below, the argument for several components gives both conclusions. The two scalar observations are the ends of the same interval.

\begin{corollary}\label{cor:scalar}
Theorems~\ref{thm:robust} and~\ref{thm:splitting} hold for \(m=1\) with \(a\le t-\eta_1(t)\le r\), the common modulus assumption on \(\eta_1,\eta_1^{-1}\), and no predecessor.
In particular consider
\[
 \dot x(t)=f(t,x(t),x(t-\tau(t,x_t)))+g(t,x_t)
\]
with the autonomous or periodic assumptions of Section~\ref{sec:app},
\(|\partial_2 f|\le M,\ \beta\le\delta\partial_3 f\le M\) and \eqref{eq:nllag}--\eqref{eq:additive}.
For sufficiently small \(\nu\) in \eqref{eq:small}, the conclusions of Theorems~\ref{thm:embedding} and~\ref{thm:PB} and Corollary~\ref{cor:center} hold in their respective settings with
\(\pi^\eta(t)\phi=(\phi(0),\phi(-d_1(t)))\).
\end{corollary}

\begin{proof}
Put \(h=\eta_1\).
For the exact equation
\(\dot x=a_0x+\delta b_0(x\circ h)\)
use the count on \([h(t),t]\).
In Proposition~\ref{prop:move} the new endpoint is a nonnegative combination of the old endpoint and the signed first value of the next copy, precisely the update in \eqref{eq:euler}.
Lemma~\ref{lem:noext} applies since a zero interval \([h(t),t]\) extends to its left by the scalar equation near \(t\).

We verify Theorem~\ref{thm:regular} in this setting.
Suppose the active interval \([h(s),s]\) is nonzero, has finite count and both its endpoints are zeros.
Take a longest sequence of \(k\) nonzero alternating samples there, of signs \(\sigma_1,\ldots,\sigma_k\).
Then \(W(s)\) is either \(k-1\) or \(k\).
After removing the diagonal by an integrating factor, use increments from \(h(s)\) through these samples to \(s\).
The signs of the corresponding integrals give \(k+1\) alternating samples in \((h^2(s),h(s))\) with signs
\[
                 \delta\sigma_1,\ldots,\delta\sigma_k,-\delta\sigma_k.
\]
If \(x(h^2(s))=0\), a second application gives \(k+2\) alternating samples on the preceding interval, hence \(W(h^2(s))>W(s)\).
Otherwise \(x\) crosses at \(h(s)\) and has sign \(\sigma_1\) immediately to its right by maximality.
If \(W(h(s))=W(s)\), we must have \(W(s)=k\), hence \(\sigma_k=-\delta\sigma_1\).
The last of the \(k+1\) samples then has sign \(\sigma_1\), whereas \(x\) has sign \(-\sigma_1\) immediately to the left of \(h(s)\).
This gives another sample, a contradiction.

The strict drop within \(2r\) excludes such endpoint zeros for \(s\in[t-r,t]\) on the plateau of Theorem~\ref{thm:regular}.
Each zero on \([h(t),t]\) thus has a nonzero input and crosses in its direction.
If \(x(h(t))=0\), the sign immediately to its right must be opposite to that of \(\delta x(t)\), since otherwise the left sign at a slightly earlier cut would add two changes.
This proves both regularity assertions.

Lemma~\ref{lem:LU} now uses only the scalar integrating factor.
The arguments of Theorem~\ref{thm:finite} and Proposition~\ref{prop:inverse} use \(F_0=\mathrm{id},\ H=h\) and one integration per circuit.
In Section~\ref{sec:robust} the predecessor estimate disappears from \eqref{eq:adverse}, and the remaining arguments are unchanged.
In Section~\ref{sec:linear} one interval of length at least \(a\) suffices for the \(p+1\) independent functions and moments.
This gives both linear and comparison results, so the proofs in Sections~\ref{sec:app} and~\ref{sec:plane} apply to the stated pair of observations.
\end{proof}

%% file: boundary.tex
\section{A sharp delay bound for constant equations}\label{sec:boundary}

The planar result used finitely many levels of the index on differences of bounded trajectories.
A different question is whether small reverse coefficients preserve the whole infinite sequence of spectral gaps in \eqref{eq:float}.
For constant linear equations we can answer this question and at the same time decide when a functional can be guaranteed to be finite on \emph{all} histories.

Fix \(m,\delta,r,M,\beta\) as in \eqref{eq:coeff} with \(\beta\le M\), and fix the constant delays \(0\le d_j\le r\), with at least one positive delay.
Let \(J\subset\{1,\ldots,N\}\) be the allowed reverse links as in Theorem~\ref{thm:graph}.
Write \(D_0=\sum_{j=1}^m d_j\).
The condition on these links is
\begin{equation}\label{eq:mean}
  \frac{d_j}{D_0}\in [0,1/m]\cup S_{m,\delta}\quad(j\in J),\qquad
  S_{m,\delta}=
   \begin{cases}
      \{1\},&m=2\ \text{or }(m,\delta)=(3,-1),\\
      \{1/2\},&(m,\delta)=(4,-1),\\
      \varnothing,&\text{otherwise}.
   \end{cases}
\end{equation}
We keep the forward and diagonal bounds fixed as the reverse coefficients tend to zero.

\begin{mainthm}\label{thm:mean}
If \eqref{eq:mean} holds, there exists \(\epsilon>0\) such that every constant equation \eqref{eq:lin} of this pattern satisfying \eqref{eq:coeff} and \(c_j\le\epsilon\) has both properties below.
\begin{enumerate}
\item For every \(T>0\), the time-\(T\) map has infinitely many nonzero multipliers and all the strict gaps \eqref{eq:float}.
\item The equation admits a time-independent lower semicontinuous \(V:\X\to\Pset\) satisfying \ref{v:mono} and \ref{v:drop}. It is homogeneous and finite on every history.
It is locally constant at nonzero ends of plateaux of a fixed length and satisfies \eqref{eq:allmargin}.
\end{enumerate}
If \eqref{eq:mean} fails, there is a sequence of constant equations with the same delays and bounds, with \(c_j>0\) on \(J\) tending to zero, for which both assertions fail.
Each equation has at least three distinct characteristic roots with a common real part, which tends to \(-\infty\) along the sequence.
If \(d_m>0\) we obtain two nonreal conjugate pairs.
Each equation also has a real analytic, exponentially decaying solution on \([0,\infty)\) with recurrent adjacent zeros, extending analytically to \(\R\).
Consequently even a time-dependent index satisfying \ref{v:mono} and \ref{v:drop} must be infinite on this solution.
\end{mainthm}

This distinguishes two finiteness requirements.
Theorem~\ref{thm:robust} applies for all sufficiently small reverse coefficients for \emph{every} fixed delay vector considered here, with a prescribed bound on the rate of growth in the past.
The stronger finiteness assertion in Theorem~\ref{thm:mean}(2) uses a functional depending on the individual equation.

\subsection{The characteristic determinant and the high frequencies}

Use \(D_0\) as the unit of time throughout the proof, so \(\sum d_j=1\).
The coefficient bounds acquire the factor \(D_0\), which we absorb in the notation, enlarging the upper bound to at least one if necessary.
For the characteristic matrix \(\Delta(z)\) obtained by substituting \(w\ee^{zt}\) put
\[
     \chi(z)=\det\Delta(z),\qquad P(z)=\prod_{i=0}^N(z-a_i),\qquad
     B=\prod_{i=0}^N b_i .
\]
For \(z\ne a_i\) we have
\begin{equation}\label{eq:matching}
\begin{aligned}
 \chi(z)&=P(z)F(z)-\delta B\ee^{-z},\\
 F(z)&=\sum_S\ \prod_{j\in S}
     \frac{-c_j b_{j-1}\ee^{-d_j z}}{(z-a_{j-1})(z-a_j)} .
\end{aligned}
\end{equation}
Here \(S\subset J\) ranges over sets with no two indices consecutive, including the empty set with product one.
Indeed a nonidentity permutation contributing to the determinant either uses the full directed circuit or consists of disjoint adjacent transpositions. For \(m=2\) expanding the two terms in the common entry gives the same formula.

Localization of large zeros of exponential polynomials in logarithmic strips is classical, see \cite[\S2]{VdP}.
Here we need to distinguish roots \emph{within} a strip.
The real parts of successive high roots of the unidirectional equation differ by order \(1/|\Im z|\).
The bound \(d_j\le 1/m\) will keep the correction from a small reverse coefficient within this scale.

\begin{lemma}\label{lem:high}
Suppose \eqref{eq:mean} holds. For all sufficiently small \(\epsilon>0\), the roots outside a fixed disk occur in simple nonreal conjugate pairs, with distinct real parts for different pairs outside the disk.
On each corresponding real two-dimensional space of modes all the projections \(\pi_i^\eta\) are injective.
The disk and the smallness bound can be chosen uniformly.
\end{lemma}

\begin{proof}
In this proof all estimates are uniform in the coefficient bounds and the fixed delays, for \(0\le c_j\le\epsilon\le1\).
We first treat the delays at most \(1/m\) and the exceptional half delays in dimension four. For these cases we locate the large roots in one strip, separate them and check the projections. The case of a single allowed link carrying the full delay is treated in Step~5.

\step{1}{A logarithmic strip}
When \(m=4,\ \delta=-1\) and both 1 and 3 are allowed links of delay \(1/2\), write
\[
              B_*=B+c_1 b_0 c_3 b_2 .
\]
In this case combine the term for the matching \(\{1,3\}\) in \eqref{eq:matching} with the closing term and denote the remaining sum by \(F_*\).
In all other cases put \(B_*=B,\ F_*=F\).
Thus \(\chi=PF_*-\delta B_*\ee^{-z}\).
Put \(s=|z|\) and \(X=\ee^{-\Re z}/s^m\).
At a large root,
\[
             B_* X\le C(1+X^{3/4}) .
\]
Indeed the \(j\)-th factor in \eqref{eq:matching} has modulus at most
\(C\epsilon s^{m d_j-2}X^{d_j}\).
For the terms with \(d_j\le1/m\) the exponent of \(s\) is at most \(-1\) and the total lag in any product of these terms is at most \(1/2\).
In dimension four, any product remaining in \(F_*\) contains at most one half-delay factor. Its exponent of \(s\) is zero and the total lag in any remaining product is at most \(3/4\).
Since \(|P(z)|/s^m\) is bounded, this proves the inequality.
As \(B_*\) is bounded away from zero, \(X\) is bounded. Now \(F_*(z)=1+O(\epsilon)\), so \(X\) is bounded below by a positive constant for small \(\epsilon\).
Thus \(\Re z=-m\log s+O(1)\). By conjugacy it suffices to work in the upper half-plane.

\step{2}{All allowed delays at most \(1/m\)}
Take \(\varphi=0\) for \(\delta=1\), \(\varphi=\pi\) for \(\delta=-1\).
On the strip of Step 1, \(F=1+O(\epsilon/s)\).
Taking principal logarithms term by term gives
\begin{equation}\label{eq:logroot}
       z+\sum_i\log(z-a_i)+\log F(z)=\log B+\ii(\varphi+2\pi n).
\end{equation}
Write \(y_n=\varphi+2\pi n-m\pi/2\).
Every large upper root satisfies, with \(y=y_n\),
\begin{equation}\label{eq:highexp}
 \Im z=y+O(\log y/y),\qquad
 \Re z=\log B-m\log y+
              O\big(\epsilon/y+(\log y)^2/y^2\big).
\end{equation}
Indeed \(\arg(z-a_i)=\pi/2+O(\log s/s)\), giving the first estimate with \(y\sim s\).
Then \(\log|z-a_i|=\log y+O((\log y)^2/y^2)\), giving the second.

There is exactly one root, counted with multiplicity, in the disk of radius \(1/2\) about \(z_n^*=\log B-m\log y_n+\ii y_n\) for every sufficiently large \(n\).
On this disk \(X\) is bounded and the left side of \eqref{eq:logroot} minus its right side is \(z-z_n^*+o(1)\) uniformly.
Rouch\'e's theorem applies, and \eqref{eq:highexp} excludes any other large roots.
The main terms of successive real parts differ by \(m\log(1+2\pi/y)\).
Choosing \(\epsilon\) sufficiently small and the lower frequency cutoff sufficiently large gives strict decrease.

\step{3}{The half delay in dimension four}
Let \(m=4,\ \delta=-1\), and suppose \(J_*=\{j\in J:d_j=1/2\}\ne\varnothing\).
Put \(K_j=c_j b_{j-1},\ K=\sum_{j\in J_*} K_j\) and \(Y=z^2\ee^{z/2}\).
After multiplication by \(\ee^z\), the equation \(\chi(z)=0\) becomes
\begin{equation}\label{eq:quad}
                Y^2 R_0(z)-K Y R_1(z)+B_*=0 .
\end{equation}
Group the products in \(F_*\) according to whether they contain a half delay.
Those without one give \(R_0\) after multiplication by \(P(z)/z^4\).
In the others, factor out \(-K_j\ee^{-z/2}\) symbolically for the unique \(j\in J_*\) present and multiply the remaining expression by \(P(z)/z^2\).
Sum these expressions with weights \(\theta_j=K_j/K\) to obtain \(R_1\), using any probability weights if \(K=0\).
Since all remaining delays on allowed links are at most \(1/4\), on the strip of Step~1 we have
\[
 R_0=\prod_i(1-a_i/z)+O(\epsilon/s),\qquad
 R_1=\sum_{j\in J_*}\theta_j
       \prod_{i\notin\{j-1,j\}}(1-a_i/z)+O(\epsilon/s).
\]
These estimates also hold on bounded-radius disks about any of the approximate roots below, by the same bound on \(X\).

The two branches \(Y=\rho_\pm(z)\) are holomorphic there near
\[
        \rho_\pm^0=(K\pm\ii\sqrt{4B_*-K^2})/2=\sqrt{B_*}\,\ee^{\pm\ii\theta}.
\]
They satisfy
\begin{equation}\label{eq:branch}
 \log\rho_\pm(z)=\log\rho_\pm^0
          -\frac12\sum_i\log(1-a_i/z)+O(\epsilon/s).
\end{equation}
To verify this, view the logarithm of the quadratic root as a smooth function of \(R_0,R_1,K\) near \(1,1,0\).
The bounds on \(B_*\) allow uniform derivative bounds there.
At \(K=0\) the difference of its values at \((R_0,R_1)\) and \((1,1)\) is \(-\frac12\log R_0\).
Changing \(K\) changes that difference by \(O(K(|R_0-1|+|R_1-1|))\), by bounded mixed derivatives. This gives \eqref{eq:branch}.

Use the equations
\[
              z/2+2\log z=\log \rho_\pm(z)+2\pi\ii n .
\]
The real part of each \(\log(1-a_i/z)\) is \(O(\log s/s^2)\).
As in Step~2 we obtain \eqref{eq:highexp} with \(B_*\) in place of \(B\) and \(y=4\pi n-2\pi\pm2\theta\).
For each such large \(y\) there is one simple root. Indeed on the circle of radius \(1/2\) about \(z^*=\log B_*-4\log y+\ii y\) the logarithmic equation has difference \((z-z^*)/2+o(1)\).
The two progressions of \(y\)'s together have consecutive spacings at least \(\pi\) for small \(K\), since \(\theta\) is close to \(\pi/2\).
The real parts therefore decrease strictly in their combined order.

\step{4}{The two evaluations}
Normalize the mode by \(w^0=1\).
In order of increasing \(i\), define
\[
 r_i=\frac{\delta_i b_i\ee^{-zd_{i+1}}w^{i+1}}{w^i}.
\]
The rows give \(r_0=z-a_0\) and
\begin{equation}\label{eq:quotient}
       r_i=z-a_i-\frac{c_i b_{i-1}\ee^{-zd_i}}{r_{i-1}}
                        \qquad(1\le i\le N).
\end{equation}
For the upper roots under consideration, \(\Im z\sim s\) and \(|c_i b_{i-1}\ee^{-zd_i}|\le C\epsilon s^2\) by Step 1.
Inductively \(\Im r_i\ge s/2\) for sufficiently small \(\epsilon\) and large \(s\), and each successive \(w^{i+1}\ne0\).
Consequently the two complex entries of each projection are independent over \(\R\).

\step{5}{All delay on one allowed link}
Suppose \(d_j=1\) for \(j\in J\).
For \(m=2\), replacing \(b_1\) by \(b_1+\delta c_1\) and \(c_1\) by zero gives the same equations with a positive forward coefficient for small \(\epsilon\). Steps~1, 2 and~4 apply.
The only other case in \eqref{eq:mean} is \(m=3,\ \delta=-1\).

Let \(k\) be the unique index outside \(\{j-1,j\}\) in \(\{0,1,2\}\) and \(K=c_j b_{j-1}\).
By \eqref{eq:matching} the equation is
\begin{equation}\label{eq:onefull}
 P_0(z)\ee^z=q(z),\qquad q(z)=K(z-a_k)-B ,
\end{equation}
where \(P_0\) is a monic cubic with uniformly bounded real coefficients, obtained by omitting all delayed terms from the characteristic matrix.
For a large root \(z=x+\ii y\) we have \(x<0\), since \(|q|=O(1+|z|)\).
There \(|q|\ge c(1+K|z|)\) with uniform \(c>0\) for small \(\epsilon\), since \(B+K a_k\ge B/2\).
Thus
\[
          -3\log|z|-C\le x\le -2\log|z|+C .
\]
It suffices to consider \(y>0\) large and \(-4\log y\le x\le-\log y\).
On this strip write \(A=x+\log|P_0|-\log|q|\).
Uniformly there,
\[
 A_x=1+O(1/y),\qquad A_y\ge (3-o(1))/y-1/y>0 .
\]
Indeed \(P_0'/P_0=3/z+O(1/|z|^2)\), while \(q'/q=0\) for \(K=0\) and \(q'/q=1/(z-a_k-B/K)\) otherwise.
The values of \(A\) at the two boundaries have opposite signs, negative at the left.
Hence \(A=0\) defines a unique strictly decreasing \(x(y)\) for large \(y\).
Along this curve a continuous argument of \(P_0(z)\ee^z/q(z)\) has derivative \(A_x+A_y^2/A_x\) by the Cauchy--Riemann equations.
The derivative is at least \(1/2\) for large \(y\), so the crossings of \(2\pi\Z\) give infinitely many simple conjugate pairs in strictly decreasing order of real part.

For \(i\ne j\), \eqref{eq:quotient} preserves the upper half-plane, starting from \(r_0=z-a_0\).
For \(i=j\), substitution of \eqref{eq:onefull} in \eqref{eq:quotient} gives
\[
 r_1=\frac{-B(z-a_1)+K c_2 b_1}{K(z-a_2)-B}\quad(j=1),\qquad
 r_2=\frac{-B(z-a_2)}{K(z-a_0)-B}\quad(j=2).
\]
For example when \(j=1\), \(P_0(z)=(z-a_0)((z-a_1)(z-a_2)-c_2 b_1)\).
Both real fractional linear transformations have determinant \(B^2+O(K)>0\).
Thus every quotient has positive imaginary part and the projections are injective also in this case.
\end{proof}

\subsection{Extinction and the spectral tests for constant equations}

To apply Theorem~\ref{thm:all} to an individual constant equation we need \eqref{eq:extinction}.
The general theory of small solutions gives extinction times in terms of exponential types of characteristic determinants and cofactors, see \cite[Theorem 3.1 and Corollary 3.4]{VL}.
Here the sum of the row delays gives a direct bound on continuous histories, even when terms of maximal delay cancel.
We write \(U(t)\) for the autonomous evolution and continue to use time units with \(D_0=1\).

\begin{lemma}\label{lem:smallauto}
For every constant equation \eqref{eq:lin} satisfying \eqref{eq:coeff}, every small solution from \(x_0=\phi\) has \(U(1+r)\phi=0\).
If \(d_m>0\) or \eqref{eq:mean} holds with sufficiently small reverse coefficients, smallness is equivalent to \(A(0,\phi)=0\).
\end{lemma}

\begin{proof}
The Laplace transform \(X(z)=\int_0^\infty\ee^{-zt}x(t)\dif t\) of the solution is entire and satisfies
\[
 \Delta(z)X(z)=f(z),\quad
 f_i(z)=\phi^i(0)+\delta_i b_i\ee^{-zd_{i+1}}
          \int_{-d_{i+1}}^0 \ee^{-zs}\phi^{i+1}(s)\dif s .
\]
Every entry of row \(i\), including the right side, is bounded by
\(C(1+|z|)\exp(d_{i+1}\max(0,-\Re z))\).
Hence \(\chi\) and the numerators \(g_i\) in Cramer's rule are bounded by
\(C'(1+|z|)^m\exp(\max(0,-\Re z))\) in the chosen time unit.
Combine terms of the same lag in \(\chi\) and let \(\sigma\in[0,1]\) be the largest lag with nonzero polynomial coefficient \(Q\).
The coefficient of lag zero is monic of degree \(m\), so such a lag exists.
Along the negative real axis \(\chi(z)\sim Q(z)\ee^{-\sigma z}\).
Under the extra hypotheses in the lemma, \(\sigma=1\).
If \(d_m>0\), every other determinant term misses at least \(d_m\) of the total delay, so \(Q=-\delta B\).
Under \eqref{eq:mean}, in Steps~1--4 of Lemma~\ref{lem:high} we have \(Q=-\delta B_*\).
In Step~5 the combined forward coefficient is nonzero for \(m=2\), and \(Q=-q\) in \eqref{eq:onefull} for \(m=3\).
In general \(X_i(z)\ee^{(1-\sigma)z}\) has at most polynomial growth of degree \(m\) on this axis.

For completeness \(X_i=g_i/\chi\) has at most exponential growth on the whole plane.
Center disks at a point where \(\chi\ne0\).
On a circle of radius \(2R'\), the mean of \(\log^-|\chi|\) is at most the mean of \(\log^+|\chi|\) minus the log modulus at the center, by subharmonicity.
Here \(\log^\pm\) are the positive and negative parts of the logarithm.
The mean of \(\log^+|X_i|\) is therefore \(O(1+R')\), using the bound on \(g_i\).
The Poisson bound for this subharmonic function on the disk of radius \(R'\) is at most three times that mean.

The integral for \(X_i\) is bounded on the closed right half-plane.
Apply the Phragm\'en--Lindel\"of principle to \(X_i(z)\ee^{(1-\sigma)z}/(1-z)^m\) in each left quadrant.
This function grows at most exponentially and is bounded on the two bounding rays. Thus
\[
         |X_i(z)|\le C|1-z|^m\ee^{-(1-\sigma)\Re z}\qquad(\Re z\le0).
\]
For \(t>0\), Fourier inversion on the imaginary axis gives
\[
 \frac{1}{2\pi\ii}\int_{-\ii\infty}^{\ii\infty}
       \frac{\ee^{zt}X_i(z)}{(1-z)^{m+2}}\dif z
   =\int_t^\infty\ee^{t-u}\frac{(u-t)^{m+1}}{(m+1)!}x^i(u)\dif u .
\]
Indeed the right side is the convolution of \(x^i\) extended by zero on the negative half-line with the kernel
\(\ee^t(-t)^{m+1}/(m+1)!\) on \(t\le0\), zero elsewhere.
Shift the contour to \(\Re z=-R'\).
The horizontal integrals tend to zero by the factor \(|1-z|^{-2}\) in the bound for the integrand.
The shifted integral is \(O(\exp(-R'(t-1+\sigma)))\), so the convolution vanishes for \(t>1-\sigma\).
Applying \((1-\mathrm d/\mathrm dt)^{m+2}\) there and using continuity gives \(x(t)=0\) for \(t\ge1-\sigma\).
This proves the extinction assertion.

If \(\sigma=1\), the solution is zero for \(t\ge0\).
Each row now gives zero on the whole stored interval of its input by \(b_i>0\).
Conversely a zero active history gives the zero solution for \(t\ge0\) by \eqref{eq:growth}.
\end{proof}

Consequently the two tests of Theorem~\ref{thm:all} characterize the indicated indices for every constant equation with positive total delay, without bounds on the size of the reverse terms beyond \eqref{eq:coeff}.
We now combine the tests with the finite set of gaps from Theorem~\ref{thm:splitting}.

\begin{proof}[Proof of Theorem~\ref{thm:mean} under \eqref{eq:mean}]
\partpf{1}
Fix \(T>0\). A power of \(U(T)\) is compact, so each nonzero spectral value has a finite-dimensional generalized eigenspace.
This space is invariant under every \(U(t)\) by commutation. The restrictions are a continuous matrix semigroup \(\ee^{tG}\).
For each eigenvector \(\phi\) of \(G\) with eigenvalue \(z\), the formula
\(U(t)\phi=\ee^{tz}\phi\) at the point \(-t\) for \(0\le t\le r\) gives
\(\phi(-t)=\ee^{-tz}\phi(0)\). Thus \(\Delta(z)\phi(0)=0\).
Conversely each characteristic mode gives the multiplier \(\ee^{zT}\).
A simple root contributes exactly one complex dimension, since its kernel is one-dimensional and a generalized eigenvector of \(G\) of order two would give a solution \(\ee^{zt}(v+tw)\) with \(0\ne w\in\ker\Delta(z)\).
Substitution gives \(\Delta(z)v+\Delta'(z)w=0\), contradicting \(\chi'(z)\ne0\) by the determinant derivative formula with the adjugate.

Choose \(\lambda\) larger than the radius of the disk in Lemma~\ref{lem:high}.
With the fixed delays as nominal delays, Theorems~\ref{thm:robust} and~\ref{thm:splitting} apply after reducing \(\epsilon\), since \(\int_{t-d_j}^t c_j\le\epsilon d_j\).
Corollary~\ref{cor:floquet} gives all gaps through \(k_P\), independently of \(T\), and every remaining multiplier has modulus at most \(\ee^{-(\lambda+1)T}\).
Thus the remaining roots all lie outside the disk. By Lemma~\ref{lem:high} each successive modulus occurs exactly twice, even if the two conjugate exponentials have the same multiplier.

\partpf{2}
Take \(T=1\).
Each real generalized spectral space \(G_j\) for one modulus among the leading \(k_P\) dimensions is contained in some \(\mathcal B_p\), \(p\le P\), by the invariant direct sums and strict gaps of Corollary~\ref{cor:floquet}.
Every \(\pi_i^\eta\) is injective on this space by Theorem~\ref{thm:splitting}(3).
For the remaining moduli, part~\textup{(1)} and Lemma~\ref{lem:high} give the same injectivity, since the roots are simple and the real spaces are single conjugate pairs of modes.
Now apply Lemma~\ref{lem:smallauto} and Theorem~\ref{thm:all}(2).
\end{proof}

\subsection{High roots with equal real parts}

Suppose now that \eqref{eq:mean} fails at \(j\in J\), and write \(d=d_j\) in the normalized time unit.
First assume \(1/m<d<1\).
We will bring two high roots to the same real part with a reverse coefficient tending to zero.
To get recurrent zeros of a real solution we also need a rational ratio of their imaginary parts.
For this purpose we vary the diagonal coefficients while maintaining equality of the real parts.

Fix any admissible positive forward coefficients and initially set all reverse coefficients other than \(c_j\) to zero.
Use \(K=c_j b_{j-1}\) and \(a_i=\tau h_i\), with a real parameter \(\tau\) and positive weights of sum one.
Choose
\[
    H_0=h_{j-1}+h_j=
       \begin{cases}d,&m\ge3,\\ 1,&m=2.\end{cases}
\]
At \(\tau=0\) the characteristic equation becomes
\begin{equation}\label{eq:tie}
              z^m-K z^{m-2}\ee^{-dz}-\delta B\ee^{-z}=0 .
\end{equation}
For a simple nonzero root write \(V_z=K\ee^{-dz}/z^2\) and
\[
        D_z=1-(1-d)V_z+\frac{m-(m-2)V_z}{z}.
\]
Then at \(\tau=0\), holding \(K\) fixed,
\begin{equation}\label{eq:tdiff}
               \partial_\tau z=\frac{1-(1-H_0)V_z}{z D_z}.
\end{equation}
Indeed differentiating \(\ee^z P(z)F(z)-\delta B\) in \(z\) gives \(\ee^z z^m D_z\) there.
The two products of diagonal factors in \(P F\) have \(\tau\)-derivatives \(-z^{m-1}\) and \(-(1-H_0)z^{m-3}\) before their respective multipliers.
If \(K\) is proportional to another parameter \(\kappa>0\), then
\begin{equation}\label{eq:kdiff}
                   \partial_\kappa z=V_z/(\kappa D_z).
\end{equation}

\begin{lemma}\label{lem:resonance}
There is a sequence \(K\downarrow0\) with simple roots \(z_0,z_1\) of \eqref{eq:tie} satisfying
\[
  0<\Im z_0<\Im z_1,\qquad \Re z_0=\Re z_1\longrightarrow-\infty .
\]
At these choices \(\partial_K\Re(z_1-z_0)\ne0\).
If \(K\) is varied with \(\tau\) to keep the real parts equal, then
\(\Im z_1/\Im z_0\) has nonzero derivative at \(\tau=0\).
\end{lemma}

\begin{proof}
We use consecutive frequencies except in one arithmetic case where the first change in their real parts vanishes.

\casepf{1}{The cosine sequence is nonconstant}
Let \(y=\varphi+2\pi n-m\pi/2\) with \(\ee^{\ii\varphi}=\delta\), and put
\[
       y_l=y+2\pi l,\qquad \theta_l=\ee^{-\ii d y_l}\quad(l=0,1),
       \qquad Z=\theta_0-\theta_1,\quad a=\Re Z,\quad b=\Im Z .
\]
If the sequence \(\cos(d y)\) is nonconstant, there is a subsequence \(n\to\infty\) with \(a\) bounded below by a positive constant.
This follows by periodicity for rational \(d\) and by density for irrational \(d\).
When \(m=2\) choose it also so that
\begin{equation}\label{eq:phasechoice}
                            a^2/|Z|^2>1-d
\end{equation}
by a fixed margin. Indeed \(a/|Z|=\sin(d y+\pi d)\) and \(d>1/2\).
For a reduced denominator \(l'\ge4\) its maximum is at least \(\cos(\pi/l')\ge1/\sqrt 2\).
For denominator three we have \(d=2/3\) and maximum \(\sqrt3/2\) for either sign.
The irrational case again follows by density.

Set
\[
                   K=B^d\kappa y^{1-md}.
\]
For \(\kappa\) in a fixed bounded nonnegative interval and \(\tau=0\), consider the two disks of radius \(1/2\) about
\(z_l^*=\log B-m\log y_l+\ii y_l\).
On each disk \(V_z=O(1/y)\).
As in \eqref{eq:logroot}, use \(z+m\log z+\log(1-V_z)\) on the left, with the corresponding integer \(n+l\) on the right.
Rouch\'e's theorem gives one simple root \(z_l\) per disk and \(z_l=z_l^*+O(\log y/y)\).
In particular, uniformly on the parameter interval,
\begin{align}
 V_{z_l}&=-\kappa\theta_l/y+O(\log y/y^2),\label{eq:vcorr}\\
 \Re z_l&=\log B-m\log y_l-\kappa\Re\theta_l/y
                          +O((\log y)^2/y^2).\label{eq:rcorr}
\end{align}
For the second formula use \(\log|z_l|=\log y_l+O((\log y)^2/y^2)\) and
\(-\log|1-V_{z_l}|=\Re V_{z_l}+O(1/y^2)\).
Thus
\begin{equation}\label{eq:cross}
       y\,\Re(z_1-z_0)=-2\pi m+\kappa a+O((\log y)^2/y).
\end{equation}
Since \(a\) has a positive lower bound we can choose the parameter interval large enough that the two endpoint signs differ.
At an equality of real parts we have \(\kappa=2\pi m/a+o(1)\).
By \eqref{eq:kdiff},
\[
 \partial_\kappa z_l=-\theta_l/y+O(\log y/y^2),\qquad
 \partial_\kappa (z_1-z_0)=Z/y+O(\log y/y^2).
\]
This proves the nonvanishing real derivative.

We check that the frequency ratio varies on this curve of equal real parts.
Set \(\alpha=H_0-d\).
By \eqref{eq:tdiff} and \eqref{eq:vcorr},
\begin{align*}
  \partial_\tau z_l
    &=1/z_l-m/z_l^2+\ii\alpha\kappa\theta_l/y^2
                          +O(\log y/y^3),\\
  \partial_\tau(z_1-z_0)
    &=(2\pi\ii-\ii\alpha\kappa Z)/y^2+O(\log y/y^3).
\end{align*}
Here \(1/z_1-1/z_0=(z_0-z_1)/(z_0 z_1)=2\pi\ii/y^2+O(\log y/y^3)\).
Write primes for total derivatives on the curve.
The equation \(\Re(z_1'-z_0')=0\) gives
\[
                 \kappa'=-\alpha\kappa b/(ay)+o(1/y).
\]
For \(R_*=\Im z_1/\Im z_0=1+2\pi/y+O(\log y/y^2)\), use
\(z'_0=-\ii/y+O(\log y/y^2)\) to obtain
\begin{align}
 y^2\Im(z_1'-R_* z_0')
 &=4\pi-\alpha\kappa a-\alpha\kappa b^2/a+o(1)\notag\\
 &=4\pi-2\pi m\alpha |Z|^2/a^2+o(1).\label{eq:nonflat}
\end{align}
For \(m\ge3\) we have \(\alpha=0\).
For \(m=2\) the main term is bounded away from zero by \eqref{eq:phasechoice}.
This proves \(R_*'\ne0\).

\casepf{2}{The cosine sequence is constant}
Since \(0<d<1\), constancy is possible only for \(d=1/2\) with all cosines zero. Indeed rotation by \(2\pi d\) then has an orbit on a vertical line in the unit circle, hence of order two.
Substitution gives \(m\) even and \(\delta=(-1)^{m/2+1}\).
As \(d>1/m\) and the exception in \eqref{eq:mean} was excluded, \(m\ge6\).

Put \(k=m/2-2>0,\ y=(4n+2)\pi,\ K=\sqrt B\,\kappa y^{-k}\).
This time use frequencies near \(y\) and \(3y\).
In terms of \(Y=z^{m/2}\ee^{z/2}\), equation \eqref{eq:tie} is
\[
                  Y^2-Kz^kY-\delta B=0 .
\]
For \(Q=1,3\), put \(z=\log B-m\log(Qy)+\ii Qy+w\).
Since \(\ee^{\ii Qy/2}=-1\), we have
\(Y/(\sqrt B\,\ii^k)\to\ee^{w/2}\).
After division by \(B\ii^m\) the equation tends to
\begin{equation}\label{eq:halflimit}
                 \ee^w-\kappa Q^k\ee^{w/2}+1=0 ,
\end{equation}
locally uniformly with derivatives in \(w,\kappa\).
In fact, after the indicated phase substitution the coefficients depend smoothly on \(1/y\) and \((\log y)/y\) near zero.

For \(\kappa>2\) choose the simple roots
\[
  w_1=-2\operatorname{arcosh}(\kappa/2),\qquad
  w_3= 2\operatorname{arcosh}(3^k\kappa/2).
\]
The limiting difference of real parts \(-m\log 3+w_3-w_1\) has positive derivative and tends to infinity with \(\kappa\).
At \(\kappa=2\) its continuous extension is negative, since
\(2\operatorname{arcosh}(3^k)<2\log(2\cdot3^k)<m\log 3\).
Thus the limiting equality occurs at a simple zero with \(\kappa>2\).
The implicit function theorem, first for the complex roots and then for the real difference, gives simple roots \(z_0,z_1\) near these two translated roots, respectively, with equal real parts for large \(y\).
The \(\kappa\)-derivatives of these roots are bounded and the real difference has \(\kappa\)-derivative bounded away from zero.

At the root corresponding to \(Q\), we have
\[
           V_z\longrightarrow\kappa Q^k\ee^{-w_Q/2}=1+\ee^{-w_Q}\ne2 ,
\]
where the right side uses the limiting \(\kappa\).
Since \(H_0=d=1/2\), \eqref{eq:tdiff} gives
\(\partial_\tau z=-\ii/(Qy)+O(\log y/y^2)\).
On the curve of equal real parts we get \(\kappa'=O(\log y/y^2)\).
Hence \(y\Im(z_1'-R_*z_0')\to3-1/3\), proving the last assertion.
\end{proof}

\input{concentrated}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:mean}]
For each sufficiently large frequency use the two roots in Lemma~\ref{lem:resonance} when \(d<1\) and in Lemma~\ref{lem:singlelink} when \(d=1\).
They continue smoothly as simple roots of the full determinant when we restore the other reverse terms.
Since \(\partial_K\Re(z_1-z_0)\ne0\), we may solve for \(K\) as a function of \(\tau\) and the other reverse coefficients, keeping the real parts equal.
If \(z_0\) is real, it remains real by conjugacy.
Otherwise the ratio \(\Im z_0/\Im z_1\) still has nonzero derivative in \(\tau\) on this surface for small changes.
We can therefore choose all other allowed reverse coefficients strictly positive and then \(\tau<0\) so that the ratio is rational, including zero in the real case.
Indeed in the nonreal case the ratio varies over an interval even for \(\tau\) restricted to an arbitrarily short open interval immediately below zero.
All changes can be made small enough at each frequency that the reverse coefficients remain positive on \(J\) and tend to zero, \(|a_i|\to0\) and the common real parts tend to \(-\infty\).

For every time step we obtain at least three independent eigenvectors on complex histories with the same multiplier modulus, using both roots and their conjugates.
Independence follows from that of distinct exponential functions on an interval.
Thus some gap in \eqref{eq:float} fails, since the ranks there are spaced by two.
Normalize the two modes at \(z_0,z_1\) by \(w^0=1\), and take the difference of their real parts.
Its first component is \(\ee^{\Re z_0\,t}(\cos(t\Im z_0)-\cos(t\Im z_1))\).
At all integer multiples of a common period of the two cosines, both the component and its derivative vanish.
Row zero gives a simultaneous zero in \eqref{eq:proj}.
Since the history is never zero, finiteness of the index at any time would lead to infinitely many strict decreases from a finite value.
\end{proof}

%% file: concentrated.tex
\subsection{When a single internal link carries all the delay}

It remains to produce the high-frequency obstruction when \(d_j=1\), so every other delay is zero.
The case \(m=2\) and the case \(m=3,\ \delta=-1\) were covered by Step~5 of Lemma~\ref{lem:high}.
In the other cases the first term of \eqref{eq:cross} can no longer be balanced by \(\kappa a\), since the two phases agree. We use roots on different frequency scales, with a separate calculation for \(m=4,\ \delta=1\).

\begin{lemma}\label{lem:singlelink}
Let \(d_j=1,\ j\in J\), and suppose \eqref{eq:mean} fails.
With all other reverse coefficients zero, there are \(K\downarrow0\) and diagonal coefficients \(a_i=\tau h_i\) for fixed \(0\le h_i\le1\) such that at \(\tau=0\) the characteristic equation has two simple roots \(z_0,z_1\) satisfying
\[
  0\le\Im z_0<\Im z_1,\qquad \Re z_0=\Re z_1\longrightarrow-\infty .
\]
At each such choice \(\partial_K\Re(z_1-z_0)\ne0\).
If \(\Im z_0>0\), then \(\Im z_0/\Im z_1\) has nonzero derivative at \(\tau=0\) with \(K\) adjusted to keep the real parts equal.
\end{lemma}

\begin{proof}
Write \(l=m-2\ge1\). We distinguish the cases by the location of the roots of \(\rho^l=-\delta\).

\casepf{1}{A root \(\rho=-a+\ii b\) with \(a>0,\ b\ge0\)}
We can use \(-1\) if \((-1)^l=-\delta\), and \(\exp(\ii(\pi-\pi/l))\) otherwise when \(l\ge3\).
Set \(h_i=1\) outside the pair \(j-1,j\), and \(h_{j-1}=h_j=0\).
For \(K=B u^{-l}\) with \(u>0\), the equation is
\begin{equation}\label{eq:pole}
               (z-\tau)^l(z^2\ee^z-K)=\delta B .
\end{equation}
There is a simple root \(z_0\) satisfying, as \(u\to\infty\),
\begin{equation}\label{eq:slowfrequency}
 z_0=\tau+u\rho+o(1),\qquad
 \partial_u z_0=\rho+o(1),\qquad \partial_\tau z_0=1+o(1)
\end{equation}
uniformly for \(|\tau|\le1\).
Indeed, substitute \(z=\tau+u\rho+w\) in \eqref{eq:pole} and multiply the difference of the two sides by \(u\).
For \(|w|\le1\) this gives
\[
 -B u\big((\rho+w/u)^l-\rho^l\big)+O(u^{l+3}\ee^{-au})
       \longrightarrow -lB\rho^{l-1}w .
\]
The convergence holds with the \(w\)-derivative, and the \(u,\tau\) derivatives at fixed \(w\) tend to zero by the same expansion.
Rouch\'e's theorem and implicit differentiation give \eqref{eq:slowfrequency}.
If \(b=0\) the root is real by conjugacy and uniqueness.

Let \(y=(2n+1)\pi\) with \(n\to\infty\). For \(a^{-1}\log y\le u\le 3a^{-1}\log y\), there is a second simple root \(z_1\) with
\begin{equation}\label{eq:fastfrequency}
 z_1=\log K-2\log y+\ii y+o(1),\qquad
               \partial_u z_1=o(1),\qquad\partial_\tau z_1=o(1).
\end{equation}
Indeed, set \(z=\log K-2\log y+\ii y+w\).
The left side of
\[
            z^2\ee^z/K-1-\delta\big(u/(z-\tau)\big)^l=0
\]
converges to \(\ee^w-1\) on \(|w|\le1\), with its \(w\)-derivative. Its \(u,\tau\) derivatives tend uniformly to zero, and \(\partial_u\log K=-l/u\to0\).
The same argument gives \eqref{eq:fastfrequency}.

Choose \(u_*\sim(2/a)\log y\) solving \(au_*=2\log y+l\log u_*-\log B\).
Such a root exists by strict increase of \(au-l\log u\) for \(u>l/a\) and the leading linear term.
At \(\tau=0\), \(\Re(z_1-z_0)\) has opposite signs at \(u_*\pm1\), with derivative \(a+o(1)\) throughout this interval.
This gives equality and the required nonzero \(K\)-derivative.
On the curve of equality \(u'(0)=1/a+o(1)\).
If \(b>0\), then by \eqref{eq:slowfrequency}--\eqref{eq:fastfrequency},
\[
              y\,\frac{\dif}{\dif\tau}
                \frac{\Im z_0}{\Im z_1}\longrightarrow b/a>0
                  \qquad\text{at }\tau=0 .
\]

\casepf{2}{\(m=4,\ \delta=1\)}
This is the remaining case, since \(m=3,\ \delta=-1\) is excluded.
Now set \(h_{j-1}=h_j=1/2\) and the other \(h_i=0\).
Take \(y=2\pi n,\ y_1=y,\ y_2=2y+\pi,\ K=B\kappa y^{-2}\).
For \(Q=1,2\) write \(z=\log B-4\log y+\ii y_Q+w\).
At \(\tau=0\) the characteristic equation, multiplied by \(\ee^z/B\), has left side
\[
     (z^4\ee^z-K z^2-B)/B
        \longrightarrow (-1)^{Q-1}Q^4\ee^w+\kappa Q^2-1 .
\]
The convergence is locally uniform with derivatives in \(w,\kappa\).
For \(1/4<\kappa<1\) the limiting equations have simple real roots
\(\log(1-\kappa)\) and \(\log((4\kappa-1)/16)\).
Their difference vanishes with nonzero derivative at \(\kappa=17/20\).
As in \eqref{eq:halflimit}, the implicit function theorem gives simple roots \(z_0,z_1\) with equal real parts for large \(y\), near the two indicated frequencies.
Their \(\kappa\)-derivatives are bounded and \(\partial_\kappa\Re(z_1-z_0)\) stays bounded away from zero.

Here \eqref{eq:tdiff} applies with \(d=H_0=1\).
At these roots \(V_z=O(1)\), so \(D_z=1+O(1/y)\) and
\(\partial_\tau z=-\ii/(Qy)+O(\log y/y^2)\).
On the equality curve \(\kappa'(0)=O(\log y/y^2)\).
Consequently, writing \(R_*=\Im z_1/\Im z_0\),
\[
        y\Im(z_1'-R_* z_0')\longrightarrow 2-1/2 .
\]
It follows that \(R_*'\ne0\), and the same holds for its reciprocal.
\end{proof}

%% file: closing.tex
\section{Range of the recovery condition}\label{sec:range}

The condition in \eqref{eq:small} allows the delay and the reverse coefficient to vary on different time scales.
We give a sufficient bound and construct oscillatory solutions with all reverse links present, first for constant delays and then for independently varying delays.

Suppose \(\omega\) is a common increasing modulus for the inverse clocks, taken strictly increasing and unbounded by enlargement if needed.
If
\(\int_{t-r}^t C_j(s)d_j(s)\dif s\le\varepsilon\) at every \(t\), then for \(0<h\le r\),
\begin{equation}\label{eq:average}
       \int_{\eta_j(t)}^t C_j(s)\dif s
        \le Mh+\frac{\varepsilon}{\min\{h/2,\omega^{-1}(h/2)\}} .
\end{equation}
For \(d_j(t)<h\) use the first term. Otherwise \(d_j(s)\ge h/2\) when \(t-s\le h/2\) on this interval.
For \(t-s>h/2\) we have \(s\ge\eta_j(t)\) and
\(s-\eta_j(s)\ge\eta_j(t)-\eta_j(s)\ge\omega^{-1}(h/2)\).
This proves \eqref{eq:average}. One can first choose \(h\) and then \(\varepsilon\) to meet \eqref{eq:small}.
In particular small pointwise products \(C_jd_j\) suffice uniformly for the given modulus.

Even with strictly positive reverse gains, oscillatory bounded solutions occur within the range of Theorem~\ref{thm:robust}.

\begin{example}\label{ex:positive}
Take the constant coefficient system of Lemma~\ref{lem:modes}, initially with no reverse terms and \(B=1\).
Choose \(D_*>0\) large with \(\ii^m=\delta\ee^{-\ii D_*}\), and split it into \(m\) unequal positive delays.
In the characteristic determinant at \(z=\ii\), the two derivatives with respect to \(B\) and \(d_m\) are nonzero and independent over \(\R\), since at zero reverse gains the determinant is
\(\ii^m-\delta B\ee^{-\ii\sum d_j}\).
Thus we can turn on all reverse gains, independently and sufficiently small, while adjusting \(B,d_m\) to keep \(\ii\) as a root.
The real part of a mode with first amplitude one is a nonconstant periodic solution.
The coefficient bounds, \(r\), a positive lower bound for the total lag and the nominal modulus can all be fixed before choosing the small gains, so \eqref{eq:small} holds for sufficiently small gains.

For a state-dependent version take \(r>2\pi\) with room above every delay, and replace each \(d_j\) by
\[
       \tau_j(\phi)=d_j+\epsilon_j
          \frac{(\phi^0(0)-\phi^0(-2\pi))^2}
               {1+(\phi^0(0)-\phi^0(-2\pi))^2}.
\]
These delays agree with the original ones on the periodic orbit.
Their Lipschitz constants are \(O(\max_j|\epsilon_j|)\).
On any fixed bounded Lipschitz class containing the orbit, small enough \(\epsilon_j\) therefore satisfy \eqref{eq:nllag} and \eqref{eq:small}.
\end{example}

The next example has delays that vary along the oscillation itself.
The same prescribed clocks admit both the obstruction in Theorem~\ref{thm:graph} and, for other coefficients, the conclusion of Theorem~\ref{thm:robust}.

\begin{example}\label{ex:varying}
Put \(\alpha=\pi/m\) for \(\delta=-1\) and \(\alpha=2\pi/m\) for \(\delta=1\).
For \(1\le j\le m\) take \(n_j\in\N_0\) and choose
\[
 D_j=2\pi n_j+\alpha/2,\qquad
 d_j(t)=D_j+v_j\sin(\omega_jt),\qquad
 0<v_j<\alpha/4,\quad 0<v_j\omega_j<1/2 ,
\]
where \(\omega_j/\omega_k\) is irrational for \(j\ne k\).
Take \(r>\max_j(D_j+\alpha/4)\).
The clocks are bi-Lipschitz and pairwise noncommuting.
Indeed, \(\eta_j\circ\eta_k-\eta_k\circ\eta_j\) is a continuous function of the phases \((\omega_jt,\omega_kt)\) modulo \(2\pi\), which are dense in the two-torus.
Its values at \((0,y)\) and \((\pi,y)\) differ by
\(2v_j\sin(\omega_j(D_k+v_k\sin y))\), nonzero for some \(y\).

Choose constants \(c_i>0\) for \(i\ge1\) and put \(c_0=0\).
In row \(i\) use the coefficients
\begin{equation}\label{eq:rotating}
 b_i=\frac{1+c_i\sin\alpha}{\sin(\alpha-d)},\qquad
 a_i=-c_i\cos\alpha-b_i\cos(\alpha-d),\qquad d=d_{i+1}(t).
\end{equation}
Then \(x^i(t)=\cos(t+i\alpha+\psi)\) solves \eqref{eq:lin} for every phase \(\psi\).
In fact, for \(s=t+i\alpha+\psi\) the signed successor is \(\cos(s+\alpha-d)\), since \(\ee^{\ii m\alpha}=\delta\).
The predecessor, when present, is \(\cos(s-\alpha)\).
The coefficients of \(\cos s,\sin s\) on the right are \(0,-1\), respectively.
Thus we have a two-dimensional space of periodic solutions.
For \(c_i\le1\) the coefficient bounds can be fixed independently of \(c_i\) since \(\sin(\alpha-d)\ge\sin(\alpha/4)\).
The total circuit delay is at least \(\sum_j(D_j-v_j)>0\).
Hence Theorem~\ref{thm:robust} applies for all sufficiently small \(c_i>0\), using \(C_i=c_i\) and \(E=0\).

If \(\alpha<\pi\), we may instead fix arbitrary positive reverse gains and take all actual delays sufficiently short.
Indeed, \(\sin(\alpha-d)\ge\frac12\sin\alpha\) for small \(d\ge0\), so we may first fix the coefficient bounds in \eqref{eq:rotating} and then apply Theorem~\ref{thm:robust} with identity nominal clocks.

For an autonomous version let the delay of row \(i\) be \(d=D_{i+1}+\epsilon_{i+1}\tanh u\), where \(u\) is the current value in that row.
Use \eqref{eq:rotating} with this \(d\), so \(a_i,b_i\) are functions of \(u\).
The same substitution gives a periodic orbit on which every delay varies when the \(\epsilon_j\) are positive.
When all arguments lie in \([-2,2]\), the self derivative of the row is uniformly bounded for \(c_i\le1\) and \(0<\epsilon_j\le\alpha/4\), and the other derivatives are \(c_i\) and \(\delta_i b_i\) where present.
Fix \(M,\beta\) in \eqref{eq:nlslope} accordingly.
With nominal delays \(D_j\), \(K_0=2\) and \(E=2M\max_j\epsilon_j\), conditions \eqref{eq:small} and \eqref{eq:nllag} hold for sufficiently small \(c_i,\epsilon_j>0\).
Thus this orbit realizes the periodic alternative in Theorem~\ref{thm:PB}.
\end{example}

The thresholds in Theorem~\ref{thm:robust} are existential. The construction distinguishes finite levels by reachability and does not compute a sharp boundary in the space of coefficients.
Theorem~\ref{thm:graph} concerns a universal assertion over feedback strengths.
For individual periodic linear equations, Theorems~\ref{thm:individual} and~\ref{thm:all} give spectral tests under specific regularity requirements on the index.
Without periodicity Theorem~\ref{thm:nonperiodic} gives tests on the observations of complete solutions.
Finding conditions on the coefficients alone for these tests, or characterizing persistence and local constancy in the nonperiodic setting, remains open.
A further question is which other patterns of zeros might support strict drops when the delayed adjacent test fails.

\par\noindent\textbf{Computational examples.}
The companion guide \texttt{evidence/README.md} explains how Newton iteration yields candidate centres for the spectral examples and how interval arithmetic certifies a zero in each reported box by a contraction estimate.

\section*{Use of artificial intelligence}
OpenAI Codex contributed substantially to the mathematical research, including the proposed proofs and counterexamples, the literature search, preparation of the manuscript and the accompanying computational checks.